\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\allowdisplaybreaks

\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em}
\setlist[enumerate]{leftmargin=2em}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,fit}

\usepackage[dvipsnames]{xcolor}
\definecolor{DarkRed}{rgb}{0.55,0.10,0.10}
\definecolor{DarkBlue}{rgb}{0.10,0.10,0.55}
\definecolor{ForestGreen}{rgb}{0.13,0.45,0.13}

\usepackage[
  colorlinks=true,
  linkcolor=DarkRed,
  citecolor=ForestGreen,
  urlcolor=DarkBlue,
  linktocpage=true,
  pagebackref=true,
  bookmarksopen=true,
  bookmarksnumbered=true
]{hyperref}

\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\usepackage{thmtools}
\usepackage{thm-restate}

\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}

\declaretheorem[name=Example,sibling=theorem,style=definition]{example}
\declaretheorem[name=Open Problem,sibling=theorem,style=definition]{openproblem}

\crefname{claim}{Claim}{Claims}
\crefname{openproblem}{Open Problem}{Open Problems}
\crefname{example}{Example}{Examples}
\crefname{conjecture}{Conjecture}{Conjectures}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_{\mathrm{m}}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\VV}{\mathbb{V}}
\newcommand{\WW}{\mathbb{W}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cZ}{\mathcal{Z}}

\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fsl}{\mathfrak{sl}}

\newcommand{\an}{\mathrm{an}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\sm}{\mathrm{sm}}

\newcommand{\atyp}{\mathrm{atyp}}

\newcommand{\perv}{\mathrm{perv}}

\newcommand{\mot}{\mathrm{mot}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\Seg}{\mathrm{Seg}}
\newcommand{\Ranexp}{\mathbb{R}_{\mathrm{an},\exp}}
\newcommand{\Ralg}{\mathbb{R}_{\mathrm{alg}}}

\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Flag}{Flag}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Iso}{Iso}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\rk}{rank}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Ch}{Ch}
\DeclareMathOperator{\HL}{HL}
\DeclareMathOperator{\MHM}{MHM}
\DeclareMathOperator{\MHS}{MHS}
\DeclareMathOperator{\VMHS}{VMHS}
\DeclareMathOperator{\HM}{HM}
\DeclareMathOperator{\MM}{MM}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\pr}{pr}

\DeclareMathOperator{\id}{id}

\title{The Strong Zilber--Pink Conjecture for Geometric Variations of Mixed Hodge Structure}

\author{
  Kun He\thanks{Renmin University of China. Email: \texttt{hekun2023@ruc.edu.cn}.}
  \and
  Wenjie Jian\thanks{Beijing Institute of Technology. Email: \texttt{1120233310@bit.edu.cn}.}
}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We prove the strong Zilber--Pink conjecture for admissible graded-polarizable integral variations of mixed Hodge structure of geometric origin on smooth irreducible complex quasi-projective varieties.
In particular, the atypical Hodge locus is a finite union of maximal atypical special subvarieties, encompassing non-split mixed extensions, atypical subvarieties of zero period dimension, singular period images, and period maps with jumping fiber dimensions, and yielding uniform degree bounds for defect-optimal subvarieties over arbitrary complex fields of definition.
For fixed arithmetic mixed period families over $\overline{\mathbb{Q}}$, we further establish that every complex $e$-optimal (and hence $\delta$-optimal) subvariety descends to $\overline{\mathbb{Q}}$ with Chow complexity, integral Hodge-tensor coordinates, and total degree bounded polynomially in the arithmetic budget of the input.
Our proof combines three new components with recent arithmetic comparison and mixed-motive absolute Hodge theorems: a linear coordinate bound and polynomial total-degree estimate for the marked algebraic graph of integral mixed Hodge classes; a nearby-cycle realization handling degenerating fibers where a geometric presentation holds only on a dense open subset; and a finite algebraic stratification reducing pointwise rational subquotient realizations to finitely many fixed $\overline{\mathbb{Q}}$-defined affine parent families, bridged back to arbitrary complex subvarieties via a common-section incidence argument and a jumping-fiber recursion.
We explicitly delineate our scope relative to the pure case: algebraicity of the entire strict Hodge locus in mixed level at least three and the case of arbitrary non-geometric abstract mixed variations remain outside our proof.
\end{abstract}

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

Let $S$ be a smooth irreducible complex quasi-projective algebraic variety, and let $\VV$ be an admissible graded-polarizable integral variation of mixed Hodge structure ($\Z\VMHS$) on $S$, taken modulo torsion in its underlying local system.
By the mixed generalization of the Cattani--Deligne--Kaplan theorem~\cite{CDK95} due to Brosnan, Pearlstein, and Schnell~\cite{BPS10} (and o-minimal algebraicity via Bakker--Brunebarbe--Klingler--Tsimerman~\cite{BBKT24}), the locus where extra rational Hodge tensors appear---the \emph{Hodge locus} $\HL(S, \VV^\otimes)$---is a countable union of proper closed algebraic subvarieties of $S$, called the \emph{strict special subvarieties} of $(S, \VV)$.
Generalizing the classical Zilber--Pink conjectures for mixed Shimura varieties~\cite{Zil02,Pin05} and the pure Hodge formulation of Baldi--Klingler--Ullmo~\cite{BKU24}, Klingler~\cite{Kli17}, Baldi--Urbanik~\cite[Definition~4.8 and Conjecture~4.10]{BU26}, Klingler--Tayou~\cite[Conjecture~1.2]{KT25}, and Khelifa~\cite[Conjectures~1.2(a) and~4.17(a)]{Khe26} formulated the \emph{strong Zilber--Pink conjecture for variations of mixed Hodge structure}: the \emph{atypical Hodge locus} $\HL(S, \VV^\otimes)_\atyp$ should be a finite union of maximal atypical special subvarieties.

While the positive-period-dimensional part of the atypical Hodge locus has been extensively analyzed via functional transcendence (mixed Ax--Schanuel) and monodromic techniques~\cite{BKU24,BU26}, controlling \emph{zero-period-dimensional} atypical special subvarieties---isolated points or fibers where extra Hodge tensors arise without positive-dimensional period variation---requires genuine arithmetic transcendence inputs.
In December~2026, OpenAI~\cite{OAI26} proved an effective Zilber--Pink theorem for mixed Shimura varieties via a finite-precision period comparison theorem (\cite[Theorem~7.6]{OAI26}), and Dave Goel~\cite{Goe26Pure} proved the strong Zilber--Pink conjecture for \emph{pure} geometric variations of Hodge structure arising from smooth projective families over $S$.

However, the cohomology of open or singular algebraic families, relative cohomology pairs, and normal functions naturally produces \emph{non-split mixed variations} whose graded pieces alone cannot detect the mixed Hodge locus.
A representative example is already visible on a fixed complex elliptic curve $E$ with origin $0 \in E(\C)$: as $t$ varies in $S := E \setminus \{0\}$, the first cohomology of the twice-punctured curve $E \setminus \{0,t\}$ fits into the short exact sequence of admissible graded-polarizable rational variations of mixed Hodge structure
\begin{equation}\label{eq:elliptic-ext}
  0 \longrightarrow H^1(E,\Q) \longrightarrow H^1(E \setminus \{0,t\},\Q) \longrightarrow \Q(-1) \longrightarrow 0,
\end{equation}
simultaneously carrying weight~$1$ and weight~$2$ parts.
As recalled in \Cref{ex:punctured-elliptic} below, its extension class is non-split at every non-torsion point $t$ even though its associated graded variation $H^1(E,\Q) \oplus \Q(-1)$ is completely constant; thus~\eqref{eq:elliptic-ext} already falls strictly outside the pure geometric framework of~\cite[Theorem~1.1]{Goe26Pure}, yet lies squarely inside the scope of our main theorem.

Beyond non-split extensions, a general geometric $\Z\VMHS$ in the sense of Klingler--Tayou~\cite[Definition~1.9(1)]{KT25} is only required to appear as a subquotient of $R^i g_* \Q$ on a \emph{Zariski-dense open subset} $U \subseteq S$, where the family $g : X \to U$ may have open or singular fibers and may degenerate completely along $S \setminus U$.
A special subvariety $Z \subset S$ can lie entirely inside the degeneration locus $S \setminus U$, where the family $g$ provides no fiber at all.

In this paper, we resolve the strong Zilber--Pink conjecture across this entire geometric mixed range.

\subsection{Main Results}\label{subsec:results}

Fix a locally closed projective embedding $S \hookrightarrow \PP^N_\C$, and measure degrees $\deg(\overline{Z})$ of locally closed subvarieties $Z \subseteq S$ by their projective closures in $\PP^N_\C$.
For an irreducible locally closed subvariety $Z \subseteq S$, let $G_Z$ denote the generic Tannakian Mumford--Tate group of $\VV|_Z$ (computed on the smooth locus in a local flat marking), let
\[
  d(Z) := \dim_\C\bigl(G_{Z,\C} \cdot F_z\bigr)
\]
be the dimension of the complex flag orbit of the Hodge flag $F_z$ at a very general point $z \in Z$ (which equals the complex dimension of the associated mixed Mumford--Tate domain $D_{G_Z}$), let $r(Z)$ be the generic rank of a locally marked period map on $Z^\sm$, and let $f(Z) := \dim Z - r(Z)$ be the generic fiber dimension of the period map on $Z$.
We work with the two Hodge defects
\[
  e(Z) := d(Z) - \dim Z, \qquad \delta(Z) := d(Z) - r(Z) = e(Z) + f(Z).
\]
For $a \in \{e, \delta\}$ and a locally closed algebraic subset $X \subseteq S$, a nonempty irreducible relatively closed subvariety $Z \subseteq X$ is \emph{$a$-optimal in $X$} if $a(Z) < a(W)$ for every strictly larger irreducible relatively closed subvariety $W \subseteq X$ containing $Z$; we denote the set of such subvarieties by $\cO_a(X)$.
A proper irreducible closed subvariety $Z \subsetneq S$ is a \emph{strict special subvariety} of $(S, \VV)$ if it is maximal among irreducible closed subvarieties of $S$ having generic Mumford--Tate group $G_Z$ (in compatible local markings); as verified in \Cref{lem:special-equiv}, this coincides with the preimage-component definition of~\cite{BU26,Khe26}.

Following~\cite[Definition~1.9(1)]{KT25}, we say that $\VV$ is of \emph{geometric origin} if there exists a nonempty Zariski-open subset $U \subseteq S$ on which $\VV_\Q|_U$ is a subquotient (in the category of rational $\VMHS$ on $U$) of a finite tensor construction---allowing finite direct sums, tensor products, duals, and Tate twists---on finitely many higher direct images $R^{i_\alpha} g_{\alpha,*} \Q$ of algebraic morphisms $g_\alpha : X_\alpha \to U$ (after shrinking $U$ so that each $R^{i_\alpha} g_{\alpha,*}\Q$ is locally constant).
More generally, we say that a point $s \in S(\C)$ satisfies the \emph{pointwise affine realization condition} $(*)_s$ if there exist finitely many smooth affine complex varieties $A_\nu$ of dimensions $m_\nu = \dim A_\nu$ and integers $a_\nu \in \Z$ such that $\VV_{\Q,s}$ is a rational mixed Hodge subquotient of
\begin{equation}\label{eq:star-s}
  \bigoplus_\nu H^{m_\nu}(A_\nu, \Q)(a_\nu).
\end{equation}
Our first main theorem establishes the strong Zilber--Pink conjecture and uniform complex degree bounds for every such variation.

\begin{restatable}[Strong Zilber--Pink for Geometric Variations of Mixed Hodge Structure]{theorem}{thmmain}\label{thm:main}
Let $S$ be a smooth irreducible complex quasi-projective variety, and let $\VV$ be an admissible graded-polarizable integral variation of mixed Hodge structure on $S$ (modulo torsion).
Assume that $\VV$ is of geometric origin---or, more generally, that every point $s \in S(\C)$ satisfies $(*)_s$.
Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Uniform complex degree bound and defect comparison.}
  There exists a function $C_{S,\VV} : \N \to \N$, depending only on the embedded base $S$ and the variation $\VV$, such that for every irreducible locally closed complex subvariety $X \subseteq S$,
  \begin{equation}\label{eq:main-opt-bound}
    \cO_\delta(X) \subseteq \cO_e(X)
    \qquad\text{and}\qquad
    \sum_{Z \in \cO_e(X)} \deg(\overline{Z}) \le C_{S,\VV}\bigl(\deg(\overline{X})\bigr).
  \end{equation}
  In particular, the bound depends neither on the coefficients nor on the field of definition of $X$.
  \item \emph{Finiteness of the atypical Hodge locus.}
  The union of all strict special subvarieties $Z \subsetneq S$ satisfying $\delta(Z) < \delta(S)$ is a finite union of such strict special subvarieties.
  For any fixed neat period quotient for $(S, \VV)$ (passing to a fixed connected finite \'{e}tale cover and taking images if the monodromy of $\VV$ does not already lie in a neat arithmetic subgroup preserving $D_{G_S}$), the same finiteness holds when one additionally counts as atypical those strict special subvarieties whose period image lies in the singular locus of the closed period image (or, under the actual-image convention of~\cite[Definition~4.16]{Khe26}, in the locus where the actual period image fails to be locally closed and smooth inside the period quotient).
  \item \emph{Strict-equality convention and jumping fibers.}
  The union of all strict special subvarieties $Z \subsetneq S$ satisfying the reverse inequality $\delta(Z) > \delta(S)$ is likewise a finite union of such strict special subvarieties.
  Consequently, the finiteness of maximal atypical special subvarieties also holds under the strict-equality convention $\delta(Z) \ne \delta(S)$ of~\cite[p.~2]{KT25}.
\end{enumerate}
\end{restatable}

Part~(2) of \Cref{thm:main} resolves the geometric case of Baldi--Urbanik~\cite[Conjecture~4.10]{BU26}, Klingler--Tayou~\cite[Conjecture~1.2 and Definition~1.9(1)]{KT25}, and Khelifa~\cite[Conjectures~1.2(a) and~4.17(a)]{Khe26}, without restricting to positive period dimension, without assuming generic finiteness or equidimensionality of the period map, and without requiring a smooth projective family over the whole base $S$.

Our second main theorem is the arithmetic engine underlying \Cref{thm:main} and is of independent Diophantine interest.
Let $k := \Qbar \subset \C$, and let $B/k$ be a fixed smooth connected quasi-projective variety equipped with a fixed locally closed $k$-embedding $B \hookrightarrow \PP^N_k$ and a finite direct sum
\[
  \HH = \bigoplus_{\nu=1}^M H^{m_\nu}(\cA_\nu / B, \Q)(a_\nu)
\]
of top-degree cohomologies of smooth affine $k$-families $\cA_\nu \to B$ of relative dimension $m_\nu$, each admitting a relative smooth projective compactification with relative simple normal crossings boundary over $B$, such that the Betti, algebraic de Rham, and $2$-adic realizations hold on $B$ (all defined over a common number field; see \Cref{sec:prelim}).
We allow replacing $(B, \HH)$ by products with fixed smooth quasi-projective $k$-parameter spaces carrying the trivial variation and taking pullbacks along projections.
For an irreducible subvariety $Z \subseteq B_\C$ defined over $k$, let
\[
  \cB(Z) := \max\Bigl\{2,\ \deg(\overline{Z}),\ \bigl[\Q(\Ch(\overline{Z})):\Q\bigr],\ \bigl\lceil h(\Ch(\overline{Z})) \bigr\rceil\Bigr\}
\]
measure its geometric and arithmetic Chow complexity, where $\Ch(\overline{Z})$ is the normalized projective Chow point of $\overline{Z}$ and $h$ is the absolute logarithmic Weil height.
We say that a locally closed subset $X \subseteq B_\C$ has \emph{arithmetic budget} $T \ge 2$ if $X$ is defined in the fixed coordinates (homogeneous coordinates on $\PP^N_k$, or equivalently affine coordinates on a fixed finite $k$-affine cover of $B$) by a Boolean combination of polynomial equations and inequations whose formula length (counting atomic polynomial equations and inequations with multiplicity), degrees, common coefficient number-field degree over $\Q$, and absolute logarithmic heights are all at most $T$.

\begin{restatable}[Polynomial Complexity and Total Degree on Arithmetic Mixed Period Families]{theorem}{thmarithpoly}\label{thm:arith-poly}
Fix an arithmetic mixed period family $(B, \HH)$ over $k = \Qbar$ as above and a finite cover of $B(\C)$ by flatly marked open semialgebraic sector charts.
There exists a constant $C > 0$ (depending only on $(B, \HH)$, its fixed embedding, and the chosen sector cover) such that for every locally closed subset $X \subseteq B_\C$ of arithmetic budget $T \ge 2$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Every complex $e$-optimal subvariety $Z \in \cO_e(X)$ is defined over $k$ and satisfies
  \begin{equation}\label{eq:arith-poly-bounds}
    \cB(Z) \le T^C
    \qquad\text{and}\qquad
    \sum_{Z \in \cO_e(X)} \deg(\overline{Z}) \le T^C.
  \end{equation}
  \item In each of the fixed finite list of tensor constructions detecting generic Mumford--Tate groups (with $\Q(1)$ adjoined), the generic rational Hodge vector space of $Z \in \cO_e(X)$ admits a $\Q$-basis consisting of integral lattice vectors whose coordinates in the chosen finite cover of $B(\C)$ by flatly marked open semialgebraic sector charts have absolute value at most $T^C$ (including under analytic continuation along $Z^\sm$).
\end{enumerate}
\end{restatable}

A key ingredient in both the total-degree bound of \Cref{thm:arith-poly} and our finite stratification theorem is a sharp linear coordinate bound and polynomial total-degree estimate for the \emph{marked algebraic graph} of integral mixed Hodge classes.
Let $B$ be a smooth complex quasi-projective variety, $\VV$ an admissible graded-polarizable integral $\VMHS$ on $B$ (with torsion-free lattice and saturated weight filtration), and $\cV$ its regular singular algebraic de Rham vector bundle with comparison isomorphism $c(b) : \VV_{\C,b} \xrightarrow{\sim} \cV_b$.
Fix an integral polarization $Q$ on $\Gr^W_0 \VV$ (clearing denominators) and set $r := \rk W_0 \VV$.
For an integral Hodge class $v \in W_0 \VV_{\Z,b} \cap F^0 \VV_{\C,b}$, set $q(v) := Q([v]_0, [v]_0)$, where $[v]_0 \in \Gr^W_0 \VV_{\Z,b}$ is its weight-$0$ projection.
For $H \ge 1$, define the marked graph of integral Hodge classes of bounded weight-$0$ polarization norm:
\begin{equation}\label{eq:ZH-def}
  Z_H := \bigl\{(b, c(b) v) \in \cV : v \in W_0 \VV_{\Z,b} \cap F^0 \VV_{\C,b},\ q(v) \le H\bigr\}.
\end{equation}

\begin{restatable}[Linear Coordinates and Total Degree of Integral Mixed Hodge Class Graphs]{theorem}{thmhodgegraph}\label{thm:hodge-graph-deg}
Let $(B, \VV)$ be as above.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item On any fixed finite collection of flatly marked open semialgebraic charts covering $B(\C)$, every integral Hodge class $v \in W_0 \VV_{\Z,b} \cap F^0 \VV_{\C,b}$ satisfies the linear coordinate bound
  \begin{equation}\label{eq:linear-coord}
    \|v\|_\infty \le C\, q(v),
  \end{equation}
  for a constant $C$ depending only on $\VV$ and the chosen marked charts.
  \item For every $H \ge 1$, the set $Z_H$ is a closed algebraic subvariety of $\cV$ finite over $B$, and in any fixed locally closed quasi-projective embedding of $\cV$ (resp.\ of $B$), the sum of degrees of the projective closures of the distinct irreducible components of $Z_H$ (resp.\ of its projection $\pi(Z_H) \subseteq B$) is $O((1+H)^r)$, where the implied constant depends only on $(B, \VV, Q)$ and the fixed embedding.
  The same conclusions hold when restricting to $0 < q(v) \le H$ or fixed $q(v) = h \le H$.
\end{enumerate}
\end{restatable}

\Cref{thm:hodge-graph-deg} is completely independent of any arithmetic comparison input and relies only on classical Hodge theory and o-minimal geometry~\cite{BKT20,BKTErr,BBKT24,BGST23,PS09}.
In the pure case, polynomial coordinate bounds and degree bounds on projected Hodge loci were proved by Urbanik~\cite[Lemma~2.2]{Urb25} and~\cite[Corollary~1.26]{Urb24}; here we obtain a direct linear coordinate bound and extend the polynomial total-degree bound to the \emph{mixed} setting while retaining the de Rham vector graph $Z_H \subseteq \cV$, which is essential for both \Cref{thm:finite-stratification} and \Cref{thm:arith-poly}.

\begin{example}[Non-split mixed variation on a twice-punctured elliptic curve]\label{ex:punctured-elliptic}
Returning to~\eqref{eq:elliptic-ext}, let $E$ be a fixed complex elliptic curve with origin $0 \in E(\C)$ and let $g : X \to S := E \setminus \{0\}$ be the smooth affine family with fiber $X_t = E \setminus \{0,t\}$.
The localization sequence for $E \setminus \{0,t\} \hookrightarrow E$ identifies the kernel of the sum-of-residues map $H^0(\{0,t\},\Q)(-1) \to H^2(E,\Q)$ with $\Q(-1)$, yielding the exact sequence~\eqref{eq:elliptic-ext} of weights $1$ and $2$.
By Carlson's extension formula~\cite{Car80}, its extension class at $t \in S$ in
\[
  \Ext^1_{\MHS_\Q}\bigl(\Q(-1), H^1(E,\Q)\bigr) \cong E(\C) \otimes_\Z \Q
\]
is $t \otimes 1$, so~\eqref{eq:elliptic-ext} is non-split at every non-torsion point $t$ even though its associated graded variation $\Gr^W H^1(E \setminus \{0,t\},\Q) \cong H^1(E,\Q) \oplus \Q(-1)$ is constant.
The unipotent radical of $G_S$ is $\Hom(\Q(-1), H^1(E,\Q)) \cong H^1(E,\Q)(1)$, a $2$-dimensional $\MT(E)$-representation with $1$-dimensional $F^0$, so on a single factor $S = E \setminus \{0\}$ we have $d(S) = \dim D_{\MT(E)} + 1$ and $r(S) = 1$ (in both the CM and non-CM cases), while torsion points satisfy $d(\{t\}) = \dim D_{\MT(E)}$ and $r(\{t\}) = 0$ and are therefore typical.
Passing to a non-special curve $C \subset (E \setminus \{0\})^2$ meeting $(E_{\mathrm{tors}} \setminus \{0\})^2$ (a mixed Hodge realization of Manin--Mumford), or taking a non-torsion section over a modular curve (where CM torsion points are atypical), immediately produces genuine atypical zero-period-dimensional mixed Hodge loci governed by~\eqref{eq:elliptic-ext} and covered by \Cref{thm:main}.
\end{example}

\subsection{Comparison with the Pure Case, Scope Boundaries, and Upstream Inputs}\label{subsec:scope}

It is important to contrast \Cref{thm:main,thm:arith-poly} clearly with Goel's theorem for pure geometric variations~\cite[Theorem~1.1]{Goe26Pure} (December~20--21, 2026; GitHub tag~\texttt{v3}) and to state explicitly what is \emph{not} proved in this paper.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}@{}}
\toprule
Feature / Scope Dimension & Goel~\cite[Theorem~1.1]{Goe26Pure} (\texttt{2612.05291}, incl.\ \texttt{v3}) & Present Paper (\Cref{thm:main,thm:arith-poly}) \\
\midrule
Class of variations & Pure geometric $\Z\mathrm{VHS}$ (subquotients of tensor constructions on $R^k f_* \Q$ for smooth projective $f$ over all of $S$) & Geometric admissible graded-polarizable $\Z\VMHS$ (non-split mixed extensions, open/singular fibers, geometric presentation only on dense open $U \subseteq S$, or pointwise $(*)_s$) \\
\addlinespace[4pt]
Atypical Hodge locus finiteness (incl.\ zero period dim.\ \& singular image) & Proved for pure geometric $\Z\mathrm{VHS}$ & Proved for geometric $\Z\VMHS$, plus reverse inequality $\delta(Z)>\delta(S)$ for jumping fibers \\
\addlinespace[4pt]
Uniform complex bound $\sum_{Z \in \cO_e(X)} \deg(\overline{Z}) \le C(\deg(\overline{X}))$ & Proved for pure geometric $\Z\mathrm{VHS}$ & Proved for geometric $\Z\VMHS$ (and pointwise $(*)_s$) \\
\addlinespace[4pt]
Arithmetic polynomial bound in input budget $T$ & Finiteness on fixed $\Qbar$-inputs (\cite[Proposition~2.1]{Goe26Pure}) & Explicit polynomial bounds $\cB(Z) \le T^C$, tensor coordinates $\le T^C$, and $\sum \deg(\overline{Z}) \le T^C$ (\Cref{thm:arith-poly}) \\
\addlinespace[4pt]
Entire strict Hodge locus algebraic in level $\ge 3$ & Proved in the pure case (\cite[Corollary~4.6]{Goe26Pure}) & \textbf{Not proved / not claimed} in the mixed case \\
\addlinespace[4pt]
Arbitrary abstract (non-geometric) admissible $\Z\VMHS$ & Outside scope & \textbf{Outside scope} (explicitly left open by our method) \\
\bottomrule
\end{tabular}
\caption{Exact scope comparison between Goel's pure geometric theorem~\cite{Goe26Pure} and the mixed geometric results of the present paper.}
\label{tab:comparison}
\end{table}

We highlight four explicit boundaries and transparent attributions:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{No mixed level $\ge 3$ algebraicity claim.}
  In the pure case, Goel~\cite[Corollary~4.6]{Goe26Pure} deduces from a horizontal-bundle codimension inequality that the \emph{entire} strict Hodge locus is algebraic whenever the level is at least $3$.
  We do \emph{not} prove or claim an analogous mixed level $\ge 3$ algebraicity statement here; in mixed variations, non-trivial unipotent extensions (as in \Cref{ex:punctured-elliptic}) can produce dense typical loci even when the graded pieces have high level or are constant.
  \item \emph{No abstract non-geometric claim.}
  \Cref{thm:main} requires geometric origin (or the pointwise affine realization $(*)_s$ at every $s \in S(\C)$).
  Arbitrary abstract admissible graded-polarizable $\Z\VMHS$ are not reduced to $(*)_s$ here and lie outside our proof.
  We note that a contemporaneous preprint of Goel~\cite{Goe26Mixed} (December~20, 2026) approaches abstract mixed variations via a different mechanism based on moving adjoint systems; our proof works directly in the geometric mixed-motive framework via nearby cycles and finite algebraic stratification, and also establishes the explicit polynomial arithmetic total-degree bound of \Cref{thm:arith-poly}.
  \item \emph{Separation from typical-locus density.}
  \Cref{thm:main} addresses only the \emph{atypical} Hodge locus (and optimal subvarieties); we make no assertion here regarding Zariski or analytic density of the typical Hodge locus.
  \item \emph{Transparent upstream dependencies.}
  Our arithmetic proof of \Cref{thm:arith-poly} directly invokes two recent arithmetic theorems: OpenAI's finite-precision comparison theorem~\cite[Theorem~7.6]{OAI26} (together with its supporting results~\cite[Lemmas~6.1--6.3, 7.2, 7.3, 7.5, Definition~7.4, Lemmas~8.2--8.3, Proposition~10.1, Lemma~10.3]{OAI26}) and Goel's de Rham absolute Hodge theorem for mixed Nori motives~\cite[Theorem~B]{Goe26MT}.
  Our geometric incidence and defect-comparison arguments also draw directly on the architectures of~\cite[Lemma~3.2]{OAI26} and~\cite[Lemmas~3.1, 4.1, 4.2, and Proposition~4.3]{Goe26Pure}.
  We do not independently re-prove~\cite[Theorem~7.6]{OAI26} or~\cite[Theorem~B]{Goe26MT}, and \Cref{thm:main} is not a consequence of quantitative Schanuel / exponential geometry alone.
  All cited external theorems are used strictly within their stated hypotheses; in particular, \cite[Lemma~4.1]{LL26} is used solely for its self-contained cohomological generation of mixed Nori motives by top-degree cohomology of smooth affine varieties, which is independent of~\cite[Theorem~7.6]{OAI26}.
\end{enumerate}

\subsection{Technical Overview}\label{subsec:overview}

To convey the architecture of the proof before diving into technicalities, we explain why extending the pure geometric case~\cite{Goe26Pure} to general geometric mixed variations faces three genuine obstacles, and how our three main mechanisms overcome them.

\paragraph{Barriers beyond the pure smooth projective case.}
A naive attempt to imitate the pure geometric proof~\cite{Goe26Pure} for a geometric $\Z\VMHS$ $\VV$ on $S$ stalls at three points:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Degenerations outside $U$.}
  In Klingler--Tayou's definition of geometric origin, $\VV_\Q$ is realized inside $R^i g_* \Q$ only over a dense Zariski-open subset $U \subseteq S$.
  An atypical special subvariety $Z \subset S$ can be completely contained in the boundary $S \setminus U$, where $g$ has no fiber or degenerates arbitrarily.
  \item \emph{Pointwise realizations do not immediately give uniform bounds.}
  Even if one realizes every individual fiber $\VV_{\Q,s}$ as a subquotient of $\bigoplus_\nu H^{m_\nu}(A_\nu, \Q)(a_\nu)$, the smooth affine varieties $A_\nu$ may vary wildly with $s \in S(\C)$ and may be defined over transcendental subfields of $\C$.
  One cannot apply a single arithmetic comparison system or uniform degree bound to an uncountable collection of point-dependent varieties, nor can one assume that a rational Hodge subquotient map comes from a global motivic morphism.
  \item \emph{Non-split mixed cohomology and jumping period fibers.}
  Unlike pure smooth projective cohomology, non-split mixed cohomology requires mixed-motive absolute Hodge descent~\cite{Goe26MT}, mixed Hodge class norm/degree control over $\Gr^W_0$ while retaining the full unipotent coordinates in $W_0$, and a mechanism to handle both defects $e, \delta$ and the reverse inequality $\delta(Z) > \delta(S)$ when period fibers jump in dimension.
\end{enumerate}

\paragraph{Key ingredient 1: Linear coordinates and total degree of marked mixed Hodge graphs (\Cref{sec:hodge-graphs}).}
For a pure weight-$0$ polarized variation, Bakker--Klingler--Tsimerman's reduced-basis theorem on vertical strips~\cite{BKT20,BKTErr} gives a Gram matrix $h = (h_{ij})$ whose scaled matrix $D^{-1} h$ (with $D = \diag(h_{ii})$) has uniformly bounded inverse.
Since an integral Hodge class $w$ satisfies $h w = Q w$ with nonzero entries bounded below by a lattice quantum $\delta > 0$, Cauchy--Schwarz $|(hw)_i| \le \sqrt{h_{ii} q}$ kills every coordinate with $h_{ii} < \delta^2/q$ and bounds the remaining scaled entries by $q/\delta$, yielding a sharp \emph{linear} bound $\|w\|_\infty \ll q(w)$.
In the mixed setting, functoriality of the $\fsl_2$-splitting~\cite{BBKT24} forces its grading operator $T_b$ to annihilate every weight-$0$ Hodge class $v$, so a Lagrange interpolation polynomial in $T_b$ recovers $v$ from $[v]_0 \in \Gr^W_0 \VV$ with uniformly bounded operator norm on vertical strips, giving $\|v\|_\infty \ll \|[v]_0\|_\infty \ll q(v)$.
Combining this linear count $O((1+H)^r)$ of local flat branches with $\Ranexp$-definability of flat-to-algebraic frames~\cite{BGST23}, definable Chow~\cite{PS09}, and o-minimal uniform finiteness of isolated intersections with a general codimension-$d$ linear subspace proves \Cref{thm:hodge-graph-deg}.

\paragraph{Key ingredient 2: Nearby-cycle pointwise realization and finite algebraic stratification (\Cref{sec:stratification}).}
To overcome barrier~(a) at a point $s \in S \setminus U$, we choose a smooth algebraic curve $C \subset S$ through $s$ meeting $S \setminus U$ only at $s$, with local coordinate $t$.
Because $\VV$ is smooth across $s$, its fiber $\VV_{\Q,s}$ coincides with the unipotent nearby cycle $\psi_{t,1}(\VV_\Q|_{C^*}[1])$.
By exactness of $\psi_{t,1}$, $\VV_{\Q,s}$ is a rational mixed Hodge subquotient of $\psi_{t,1}(\HH|_{C^*}[1])$, where $\HH$ is the parent geometric variation on $U$.
Using Saito's formula~\cite[Proposition~1.3]{Sai90Ext} with the unipotent logarithmic variation $E_h \simeq \Sym^h E_1$ (where $E_1 = H^1(\Gm, \{1,t\}; \Q)$ is motivic and $E_h$ is a direct summand of $E_1^{\otimes h}$) together with Tubach's $t$-exact six-functor Hodge realization~\cite{Tub25Nori} and the Ivorra--Morel equivalence~\cite{IM23}, $\psi_{t,1}(\HH|_{C^*}[1])$ is a direct summand of the Hodge realization of an actual Nori motive over $\C$.
Applying Long--Le Blanc's affine generation lemma~\cite[Lemma~4.1]{LL26} then establishes $(*)_s$ at every $s \in S(\C)$ (\Cref{prop:pointwise-realization}).

To overcome barrier~(b), we enumerate all countably many $\Qbar$-defined smooth affine parent families $(B_\alpha, \HH_\alpha)$ equipped with good compactifications and all three realizations.
For each $(B_\alpha, \HH_\alpha)$, the condition that $\VV_{\Q,s}$ is a rational MHS subquotient of $\HH_{\alpha,b}$ is encoded by a sub-MHS $L \subseteq \HH_{\alpha,b} \oplus \VV_{\Q,s}$ with $\pr_1|_L$ injective and $\pr_2|_L$ surjective, equivalently by a decomposable integral Hodge class $\ell = \det L$ in $(\bigwedge^l(\HH_\alpha \oplus \VV))(h)$ (via the morphism $w \mapsto w \wedge \ell$ whose kernel is $L$).
Because the local flat branches of $Z_H$ in \Cref{thm:hodge-graph-deg} are pairwise disjoint in the de Rham bundle, nonvanishing, decomposability, and the projection rank conditions select unions of connected components of $Z_H$, whose images in $S \times B_\alpha$ are closed algebraic incidence varieties.
By the Baire category theorem, one irreducible incidence variety dominates $S$; taking the closure of a closed point in its generic fiber yields a finite \'{e}tale cover $p_1 : S'_1 \to S_1$ over a dense open $S_1 \subseteq S$ with an algebraic map $b_1 : S'_1 \to B_1$ such that $\VV_{\Q,p_1(x)}$ is a subquotient of $\HH_{1,b_1(x)}$ at \emph{every} point $x \in S'_1(\C)$.
Noetherian induction on $S \setminus S_1$ produces a finite algebraic stratification of $S$ (\Cref{thm:finite-stratification}).

\paragraph{Key ingredient 3: Polynomial arithmetic optima, common-section transfer, and jumping-fiber recursion (\Cref{sec:arithmetic,sec:complex-bound,sec:strong-zp}).}
On a fixed $\Qbar$-defined arithmetic parent family $(B, \HH)$, Goel's mixed-motive absolute Hodge theorem~\cite[Theorem~B]{Goe26MT} implies that every $\alpha \in \Aut(\C/\Qbar)$ preserves $d(\{b\})$ pointwise and therefore permutes the countable set $\cO_e(X)$, forcing every complex $e$-optimum to descend to $\Qbar$.
Passing to an ultrapower at scale $u = \max(\cB(Z), H(Z))$ with varying input budget $T = u^{o(1)}$, we adapt OpenAI's sampling and dimension-inequality argument~\cite[\S\S7--8]{OAI26} to mixed affine cohomology via~\cite[Theorem~7.6]{OAI26}, proving $\cB(Z) \le T^C$ and uniform integral tensor-basis coordinate bounds $H(Z) \le T^C$.
Feeding $H(Z) \le T^C$ back into \Cref{thm:hodge-graph-deg} and tracing a B\'{e}zout branching tree over the at most $T$ defining polynomials of $X$ yields the polynomial total-degree bound $\sum_{Z \in \cO_e(X)} \deg(\overline{Z}) \le T^C$ (\Cref{thm:arith-poly}).

To pass from $\Qbar$-inputs to arbitrary complex subvarieties $X$ of $(S, \VV)$, we first apply the common-section incidence argument on powers $R_m \subseteq P \times B^m$ ($m = \dim P + 1$) over a universal $\Qbar$-family parametrizing degree-$\le D$ subvarieties (\Cref{prop:common-section,lem:proj-sep}), obtaining uniform complex degree bounds on each arithmetic parent $(B_j, \HH_j)$.
Crucially, on each stratum cover $S'_j$ from \Cref{thm:finite-stratification}, the pointwise subquotient relation forces $d_W(b_j^*\HH_j \oplus p_j^*\VV) = d_W(b_j^*\HH_j)$ for every irreducible $W \subseteq S'_j$, so the submodularity of $d$ (\cite[Lemma~6.2]{OAI26}) implies that every $e$-optimum for $p_j^*\VV$ is automatically an $e$-optimum for $b_j^*\HH_j$---requiring no global motivic morphism.
Finally, passing from $e$ to $\delta$ via Bakker--Brunebarbe--Tsimerman's algebraic factorization of mixed period maps~\cite{BBT23} gives $\cO_\delta(X) \subseteq \cO_e(X)$ (\Cref{prop:delta-to-e}) and numerical atypical finiteness; a local analytic codimension bound $\dim U - \dim Z \le d(U) - d(Z)$ (\Cref{lem:codim-bound}) yields finiteness of maximal special subvarieties in any proper closed subset $D_0 \subsetneq S$ (\Cref{prop:closed-set-max}), covering singular period images under both closed-image and actual-image conventions (\Cref{lem:actual-image-sing}) and driving a finite dimension-dropping recursion along fiber-jump loci for $\delta(Z) > \delta(S)$ (\Cref{prop:reverse-defect}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  node distance=0.85cm and 0.95cm,
  box/.style={draw=DarkBlue!70!black, rounded corners=3pt, fill=DarkBlue!5, align=center, inner sep=5pt, font=\footnotesize, minimum width=3.5cm},
  ext/.style={draw=ForestGreen!70!black, dashed, rounded corners=3pt, fill=ForestGreen!5, align=center, inner sep=5pt, font=\footnotesize, minimum width=3.5cm},
  main/.style={draw=DarkRed!80!black, thick, rounded corners=3pt, fill=DarkRed!6, align=center, inner sep=6pt, font=\footnotesize\bfseries, minimum width=4.4cm},
  arr/.style={-{Latex[length=2.3mm]}, thick, draw=black!75}
]
  \node[box] (hgraph) {Marked Hodge Graphs\\$\|v\|_\infty \le C q(v)$, $\deg Z_H \ll (1+H)^r$\\(\Cref{thm:hodge-graph-deg}, \Cref{sec:hodge-graphs})};
  \node[ext, right=of hgraph] (extin) {Arithmetic Inputs\\OpenAI Thm.~7.6~\cite{OAI26}\\Goel Thm.~B~\cite{Goe26MT}};
  \node[box, right=of extin] (nearby) {Nearby Cycles $(*)_s$\\Saito, Tubach, Ivorra--Morel\\(\Cref{prop:pointwise-realization}, \Cref{sec:stratification})};

  \node[box, below=1.0cm of extin] (arith) {Arithmetic Mixed Families\\Descent to $\Qbar$, $\cB(Z) \le T^C$\\$\sum \deg Z \le T^C$ (\Cref{thm:arith-poly}, \Cref{sec:arithmetic})};
  \node[box, below=1.0cm of nearby] (strat) {Finite Stratification\\$S = \bigsqcup S_j$, $S'_j \xrightarrow{b_j} B_j$\\(\Cref{thm:finite-stratification}, \Cref{sec:stratification})};

  \node[box, below=1.0cm of arith, xshift=1.4cm] (cpx) {Uniform Complex Bound\\Common Section on $R_m$ + Subquotient Transfer\\(\Cref{thm:complex-degree-bound}, \Cref{sec:complex-bound})};

  \node[main, below=1.0cm of cpx] (main) {\Cref{thm:main}: Strong Zilber--Pink for Geometric $\Z\VMHS$\\$\cO_\delta \subseteq \cO_e$, Singular Images, Jumping-Fiber Recursion (\Cref{sec:strong-zp})};

  \draw[arr] (hgraph.south) |- ([yshift=2mm]arith.west);
  \draw[arr] (hgraph.south) -- ++(0,-0.45) -| ([xshift=-0.8cm]strat.north);
  \draw[arr] (extin) -- (arith);
  \draw[arr] (nearby) -- (strat);
  \draw[arr] (arith.south) -- ++(0,-0.42) -| ([xshift=-1.5cm]cpx.north);
  \draw[arr] (strat.south) -- ++(0,-0.42) -| ([xshift=1.5cm]cpx.north);
  \draw[arr] (cpx) -- (main);
\end{tikzpicture}
\caption{Global dependency architecture of the proof. Dashed green boxes indicate external arithmetic theorems; solid blue boxes are established in \Cref{sec:hodge-graphs,sec:stratification,sec:arithmetic,sec:complex-bound}, feeding into the top-level proof of \Cref{thm:main} in \Cref{sec:strong-zp}. Note that \Cref{thm:hodge-graph-deg} and \Cref{prop:pointwise-realization,thm:finite-stratification} are completely independent of the arithmetic comparison inputs.}
\label{fig:architecture}
\end{figure}

\subsection{Organization}\label{subsec:org}

The remainder of the paper is organized as follows.
\Cref{sec:prelim} establishes our mixed Hodge notation, verifies that adjoining $\Q(1)$ preserves specialness and flag-orbit dimensions, proves the equivalence of the intrinsic and preimage-component definitions of special subvarieties, and records the exact external theorems we invoke.
\Cref{sec:hodge-graphs} proves \Cref{thm:hodge-graph-deg}.
\Cref{sec:stratification} proves \Cref{prop:pointwise-realization} (nearby-cycle pointwise realization) and \Cref{thm:finite-stratification} (finite algebraic stratification).
\Cref{sec:arithmetic} proves \Cref{thm:arith-poly} for fixed arithmetic mixed period families over $\Qbar$.
\Cref{sec:complex-bound} carries the uniform degree bound to arbitrary complex subvarieties of $(S, \VV)$ (\Cref{thm:complex-degree-bound}).
\Cref{sec:strong-zp} compares the defects $e$ and $\delta$, handles singular period images and jumping fibers, and completes the proof of \Cref{thm:main}.
\Cref{sec:concluding} discusses scope limitations and open problems.

\section{Preliminaries and External Inputs}\label{sec:prelim}

In this section we set up our conventions for admissible graded-polarizable variations of mixed Hodge structure, verify basic properties of Mumford--Tate groups, Tate adjunction, and special subvarieties, and collect the precise external theorems used in later sections.

\subsection{Mixed Hodge Variations, Flag Orbits, and Defects}\label{subsec:mhs-setup}

Throughout the paper, unless stated otherwise, a variety over a field $K$ of characteristic zero means a reduced separated scheme of finite type over $K$.
Let $S$ be a smooth irreducible complex quasi-projective variety, and let $\VV = (\VV_\Z, W_\bullet, F^\bullet, \{Q_k\})$ be an admissible graded-polarizable integral variation of mixed Hodge structure ($\Z\VMHS$) on $S$ in the sense of Steenbrink--Zucker and Kashiwara~\cite{Kas86} (see also~\cite[\S4]{BBKT24}).
We always replace $\VV_\Z$ by its torsion-free quotient $\VV_\Z / \VV_{\Z,\mathrm{tors}}$ and take the weight filtration $W_\bullet \VV_\Z$ to be saturated ($W_k \VV_\Z = \VV_\Z \cap W_k \VV_\Q$); after scaling each graded polarization $Q_k$ on $\Gr^W_k \VV_\Q$ by a fixed positive integer, we may assume that each $Q_k$ is integral on $\Gr^W_k \VV_\Z$.
We denote by $(\cV, \nabla, F^\bullet \cV)$ the regular singular algebraic vector bundle on $S$ with integrable Gauss--Manin-type connection and algebraic Hodge filtration realizing $\VV$, and by $c(b) : \VV_{\C,b} \xrightarrow{\sim} \cV_b$ the comparison isomorphism identifying the flat fiber with the algebraic fiber.
By~\cite[Theorem~3.27 and~\S4.2]{Sai90MHM}, the pullback of an admissible graded-polarizable $\Z\VMHS$ along any algebraic morphism $f : T \to S$ from a smooth complex variety $T$ is again an admissible graded-polarizable $\Z\VMHS$ on $T$.

\paragraph{Tannakian Mumford--Tate groups and flag orbits.}
For a rational mixed Hodge structure $V = (V_\Q, W_\bullet, F^\bullet)$, its \emph{Tannakian Mumford--Tate group} $\MT(V) \subseteq \GL(V_\Q)$ is the Tannakian automorphism group of the neutral Tannakian subcategory $\langle V \rangle^\otimes$ of $\MHS_\Q$ generated by $V$ (closed under finite direct sums, tensor products, duals, and subquotients).
Equivalently, $\MT(V)$ is the smallest $\Q$-algebraic subgroup of $\GL(V_\Q)$ whose complexification contains the image of Deligne's torus $h : \mathbb{S}_\C \to \GL(V_\C)$ acting by $z_1^p z_2^q$ on $I^{p,q}$ in Deligne's splitting $V_\C = \bigoplus_{p,q} I^{p,q}$~\cite[\S6.1]{BBKT24}, or equivalently of the single cocharacter $\mu : \Gm \to \GL(V_\C)$ acting by $z^p$ on $I^{p,q}$~\cite[proof of Lemma~6.1]{OAI26}.
In particular, $\MT(V)$ is always a connected linear algebraic $\Q$-group~\cite[Lemma~6.1]{OAI26}.
When $\Q(1)$ is adjoined, $\MT(V \oplus \Q(1)) \subseteq \GL(V_\Q) \times \Gm$ is the pointwise stabilizer of all rational Hodge classes (elements of $W_0 \cap F^0$) in tensor constructions of the form $(V^{\otimes a} \otimes (V^\vee)^{\otimes b})(m)$, and indeed in a fixed finite list of nonnegative tensor constructions with Tate twists~\cite[Lemma~6.1]{OAI26}.

For an irreducible locally closed subvariety $Z \subseteq S$, choose a local flat marking on the universal cover of the smooth locus $Z^\sm$ (or of a resolution $\widetilde{Z} \to Z$).
Outside a countable union of proper closed analytic subsets of $Z^\sm$---namely, the loci where extra rational tensors in the finite list of~\cite[Lemma~6.1]{OAI26} become Hodge---the pointwise Mumford--Tate group $\MT(\VV_{\Q,z})$ is constant in the marking; this common group is the \emph{generic Mumford--Tate group} $G_Z$ of $\VV|_Z$.
At every point $z \in Z^\sm$ (and likewise at any point $z \in Z$ via a lift to a resolution $\widetilde{Z} \to Z$), we have $G_z \subseteq G_Z$ in compatible markings.
Moreover, by~\cite[Lemma~6.2]{OAI26}, along any connected marked branch of $Z^\sm$ all Hodge flags $F_z = c(z)^{-1} F^\bullet \cV_z$ lie in a single complex orbit $G_{Z,\C} \cdot F_z \subseteq \Flag(V_\C)$, whose dimension
\[
  d(Z) := \dim_\C\bigl(G_{Z,\C} \cdot F_z\bigr)
\]
is independent of the choice of branch and satisfies the maximum formula
\begin{equation}\label{eq:d-max}
  d(Z) = \max_{z \in Z(\C)} d(\{z\}),
\end{equation}
attained at every very general point of $Z^\sm$.
As shown in~\cite[\S2]{Khe26}, the mixed Mumford--Tate domain $D_{G_Z}$ is open in the complex orbit $G_{Z,\C} \cdot F_z$ (its tangent space at $F_z$ is $\Lie(G_Z)_\C / F^0 \Lie(G_Z)_\C$), so $d(Z) = \dim_\C D_{G_Z}$.

We verify explicitly that adjoining the trivial Tate variation $\Q(1)$ changes neither flag-orbit dimensions nor the collection of special subvarieties.

\begin{lemma}[Invariance under adjoining $\Q(1)$]\label{lem:tate-adjunction}
Set $\widetilde{\VV} := \VV \oplus \Q(1)$ on $S$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every irreducible locally closed subvariety $Z \subseteq S$, we have $d_Z(\widetilde{\VV}) = d_Z(\VV)$.
  \item For any two irreducible locally closed subvarieties $Z \subseteq W \subseteq S$, we have $G_Z(\widetilde{\VV}) = G_W(\widetilde{\VV})$ (in compatible local markings) if and only if $G_Z(\VV) = G_W(\VV)$.
  In particular, $Z \subseteq S$ is special for $\VV$ if and only if it is special for $\widetilde{\VV}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For any $Z \subseteq S$, Tannakian duality yields a surjection $\pi_Z : G_Z(\widetilde{\VV}) \twoheadrightarrow G_Z(\VV)$ inside $\GL(V_\Q) \times \Gm$.
Its Lie kernel $\ker(d\pi_Z) \subseteq \Lie(\Gm) = \End(\Q(1))$ is either $0$ or $\Q(0)$, hence pure of Hodge type $(0,0)$.
Therefore $d\pi_Z$ induces an isomorphism $\Lie(G_Z(\widetilde{\VV}))_\C / F^0 \xrightarrow{\sim} \Lie(G_Z(\VV))_\C / F^0$, proving~(1).

For~(2), the ``only if'' direction is immediate from surjectivity of $\pi_Z$ and $\pi_W$.
Conversely, suppose $G_Z(\VV) = G_W(\VV)$ in a compatible marking.
We have $G_Z(\widetilde{\VV}) \subseteq G_W(\widetilde{\VV})$ inside $G_Z(\VV) \times \Gm$, and both groups are connected~\cite[Lemma~6.1]{OAI26}.
We distinguish two cases according to the weights of $\VV$:
\begin{itemize}
  \item \emph{Case 1: $\Gr^W_k \VV = 0$ for all $k \ne 0$.}
  Then every tensor construction $T^{a,b}(\VV)$ is pure of weight $0$, so $T^{a,b}(\VV)(m)$ has pure weight $-2m$ and carries no nonzero Hodge classes for $m \ne 0$.
  Hence $G_z(\widetilde{\VV}) = G_z(\VV) \times \Gm$ at every point $z \in S(\C)$, so $G_Z(\widetilde{\VV}) = G_Z(\VV) \times \Gm = G_W(\VV) \times \Gm = G_W(\widetilde{\VV})$.
  \item \emph{Case 2: $\Gr^W_{k_0} \VV \ne 0$ for some integer $k_0 \ne 0$.}
  The graded polarization $Q_{k_0} : \Gr^W_{k_0} \VV \otimes \Gr^W_{k_0} \VV \to \Q(-k_0)$ is a nonzero morphism of variations of Hodge structure on $S$, exhibiting $\Q(-k_0)$ as a subquotient of $\VV^{\otimes 2}$ at every point $z \in S(\C)$.
  Consequently, the character $\chi_{\Q(1)} : G_z(\widetilde{\VV}) \to \Gm$ satisfies $\chi_{\Q(1)}^{-k_0} = \chi_{\Q(-k_0)} \circ \pi_z$, so $\ker(\pi_z) \subseteq \mu_{|k_0|}$ is finite at every point $z \in S(\C)$.
  Thus $\dim G_Z(\widetilde{\VV}) = \dim G_Z(\VV) = \dim G_W(\VV) = \dim G_W(\widetilde{\VV})$.
  Since both groups are connected and $G_Z(\widetilde{\VV}) \subseteq G_W(\widetilde{\VV})$, they are equal. \qedhere
\end{itemize}
\end{proof}

\paragraph{Defects, optimality, and special subvarieties.}
Fix a locally closed projective embedding $S \hookrightarrow \PP^N_\C$.
For an irreducible locally closed subvariety $Z \subseteq S$, write $r(Z)$ for the generic rank of a locally marked period map on $Z^\sm$, and define
\[
  f(Z) := \dim Z - r(Z), \qquad e(Z) := d(Z) - \dim Z, \qquad \delta(Z) := d(Z) - r(Z) = e(Z) + f(Z).
\]
Notice that $e(Z)$ can be negative when $f(Z) > 0$, and no generic finiteness assumption is placed on the period map.
For $a \in \{e, \delta\}$ and a locally closed algebraic subset $X \subseteq S$, we write $\cO_a(X)$ for the set of nonempty irreducible relatively closed subvarieties $Z \subseteq X$ such that $a(Z) < a(W)$ for every strictly larger irreducible relatively closed subvariety $W \subseteq X$ containing $Z$.
We set
\[
  \Sigma(X) := \sup\biggl\{\sum_{Z \in \cF} \deg(\overline{Z}) : \cF \subseteq \cO_e(X) \text{ finite}\biggr\} \in [0, \infty].
\]

A closed irreducible subvariety $Z \subseteq S$ is \emph{special} for $(S, \VV)$ if it is maximal among irreducible closed subvarieties of $S$ with generic Mumford--Tate group $G_Z$ (in compatible markings); it is \emph{strict special} if in addition $Z \subsetneq S$.

\subsection{Neat Level Covers, Algebraic Period Factorization, and Special Subvarieties}\label{subsec:period-quotient}

To pass to a global period quotient $\Gamma \backslash D_{G_S}$, we may first take a connected finite \'{e}tale cover trivializing the Betti lattice $\VV_\Z / 4 \VV_\Z$ (following~\cite[\S6.1 and Lemma~6.3]{OAI26}).
Every eigenvalue of a matrix congruent to the identity modulo $4$ lies in $1 + 4\overline{\Z}_2$ under any $2$-adic embedding; since every nontrivial root of unity $\zeta$ satisfies $v_2(\zeta - 1) \le 1 < 2 = v_2(4)$, the group $1 + 4\overline{\Z}_2$ is torsion-free.
Hence on this finite \'{e}tale cover:
\begin{itemize}
  \item local monodromy around boundary divisors is unipotent, and the algebraic monodromy group is connected;
  \item monodromy fixes all generic Hodge tensors~\cite[Lemma~6.3]{OAI26}, so the monodromy group $\Gamma_{\mathrm{mon}}$ lies in $G_S(\Q)$ and preserves the connected component $D_{G_S}$ containing the lifted period image of the connected universal cover $\widetilde{S^\an}$;
  \item the congruence subgroup $\Gamma := \{g \in G_S(\Q) \cap \operatorname{Aut}(\VV_\Z) : g \equiv I \pmod 4\} \cap \Stab(D_{G_S})$ is a neat arithmetic subgroup containing $\Gamma_{\mathrm{mon}}$, yielding a period map
  \[
    \Phi : S^\an \longrightarrow \Gamma \backslash D_{G_S}.
  \]
\end{itemize}
Whenever a neat period quotient $\Gamma \backslash D$ for $(S, \VV)$ is fixed (either directly on $S$ or after passing to such a connected finite \'{e}tale cover), the mixed Griffiths conjecture proved by Bakker, Brunebarbe, and Tsimerman~\cite[Theorem~1.1]{BBT23} (see also~\cite[Theorem~3.29]{Khe26}) gives a canonical factorization
\begin{equation}\label{eq:bbt-factorization}
  \Phi : S^\an \xrightarrow{\ p^\an\ } M^\an \xrightarrow{\ \iota\ } \Gamma \backslash D,
\end{equation}
where $M$ is a reduced quasi-projective complex algebraic variety, $p : S \to M$ is a dominant algebraic morphism, and $\iota : M^\an \hookrightarrow \Gamma \backslash D$ is a closed analytic immersion.
In particular, for every irreducible locally closed subvariety $Z \subseteq S$, we have $r(Z) = \dim \overline{p(Z)}$, and $f(Z)$ is the generic fiber dimension of $p|_Z : Z \to \overline{p(Z)}$.
Moreover, two points $s_1, s_2 \in S(\C)$ with $p(s_1) = p(s_2)$ have $\Phi(s_1) = \Phi(s_2)$ and hence isomorphic rational mixed Hodge structures $\VV_{\Q,s_1} \cong \VV_{\Q,s_2}$, so $d(\{s_1\}) = d(\{s_2\})$.

For any mixed Hodge subdatum $(H, D_H) \subseteq (G_S, D_{G_S})$ (with $D_H \subseteq D_{G_S}$ a connected mixed Hodge domain for $H$), set $\Gamma_H := \Gamma \cap H(\Q) \cap \Stab(D_H)$ and write
\[
  \phi_{H,\Gamma} : \Gamma_H \backslash D_H \longrightarrow \Gamma \backslash D_{G_S}
\]
for the induced morphism of mixed Hodge varieties.
The next lemma verifies that the intrinsic definition of special subvarieties agrees with the preimage-component definition of~\cite{BU26,Khe26}, without any smoothness hypothesis on the period image $\Phi(S^\an)$.

\begin{lemma}[Equivalence of definitions of special subvarieties]\label{lem:special-equiv}
Assume that $(S, \VV)$ admits a neat period map $\Phi : S^\an \to \Gamma \backslash D_{G_S}$.
A proper irreducible closed algebraic subvariety $Z \subsetneq S$ is special for $(S, \VV)$ if and only if $(G_Z, D_{G_Z}) \subsetneq (G_S, D_{G_S})$ is a strict mixed Hodge subdatum and $Z^\an$ is a complex-analytic irreducible component of $\Phi^{-1}(\phi_{G_Z,\Gamma}(\Gamma_{G_Z} \backslash D_{G_Z}))$.
\end{lemma}

\begin{proof}
By~\cite[Corollary~6.7]{BBKT24} (recorded as~\cite[Theorem~3.28]{Khe26}), every complex-analytic irreducible component of $\Phi^{-1}(\phi_{H,\Gamma}(\Gamma_H \backslash D_H))$ for a mixed Hodge subdatum $(H, D_H) \subset (G_S, D_{G_S})$ is the analytification of an irreducible closed algebraic subvariety of $S$.
Suppose first that $Z$ is special, so $(G_Z, D_{G_Z}) \subsetneq (G_S, D_{G_S})$.
Let $W^\an$ be a complex-analytic irreducible component of $\Phi^{-1}(\phi_{G_Z,\Gamma}(\Gamma_{G_Z} \backslash D_{G_Z}))$ containing $Z^\an$; then $W \subseteq S$ is irreducible and algebraic.
Take a resolution of singularities $\rho : \widetilde{W} \to W$, choose very general points $s \in Z^\an$ (with $G_s = G_Z$) and $s' \in (W^\sm)^\an$ (with $G_{s'} = G_W$), pick lifts $\tilde{s} \in \rho^{-1}(s)$ and $\tilde{s}' \in \rho^{-1}(s')$, and choose a continuous path $\tilde{\tau}$ in the smooth connected manifold $\widetilde{W}^\an$ from $\tilde{s}$ to $\tilde{s}'$.
Setting $\tau := \rho \circ \tilde{\tau}$ and lifting $\tau$ to the universal cover $\widetilde{S^\an}$ agrees with parallel transport along $\tilde{\tau}$ on $\widetilde{W}^\an$, where generic Hodge tensors of $\rho^* \VV$ specialize continuously to $\tilde{s}$; hence in the resulting compatible markings we have $G_Z = G_s = G_{\tilde{s}} \subseteq G_{\tilde{s}'} = G_{\widetilde{W}} = G_W$.
On the other hand, since $\Phi(W^\an) \subseteq \phi_{G_Z,\Gamma}(\Gamma_{G_Z} \backslash D_{G_Z})$, the lifted period image of $s'$ lies in $\gamma \cdot D_{G_Z}$ for some $\gamma \in \Gamma$, giving $G_W \subseteq \gamma G_Z \gamma^{-1}$.
As $G_Z$, $G_W$, and $\gamma G_Z \gamma^{-1}$ are connected $\Q$-algebraic groups with $\dim G_Z = \dim(\gamma G_Z \gamma^{-1})$, we obtain $G_W = G_Z$.
Maximality of $Z$ forces $W = Z$.

Conversely, suppose $Z^\an$ is an irreducible component of $\Phi^{-1}(\phi_{G_Z,\Gamma}(\Gamma_{G_Z} \backslash D_{G_Z}))$.
Let $W \supseteq Z$ be any irreducible closed enlargement with $G_W = G_Z$ (in compatible markings), and take a resolution $\rho : \widetilde{W} \to W$ with a lift $\tilde{s} \in \rho^{-1}(s)$ of a very general point $s \in Z^\an$ (with $G_s = G_Z$).
On the universal cover of the smooth connected manifold $\widetilde{W}^\an$, every point has Mumford--Tate group contained in $G_{\widetilde{W}} = G_W = G_Z$, so the lifted period map lands in the Noether--Lefschetz locus $\{V' \in D_{G_S} : \MT(V') \subseteq G_Z\}$.
By~\cite[Proposition~6.8]{BBKT24}, the connected component of this Noether--Lefschetz locus passing through $F_s$ is precisely the connected mixed Hodge domain $D_{G_Z}$.
Hence the lifted period map of $\widetilde{W}^\an$ lands in $D_{G_Z}$, so $\Phi(W^\an) \subseteq \phi_{G_Z,\Gamma}(\Gamma_{G_Z} \backslash D_{G_Z})$ (as $\rho$ is surjective).
Thus $W^\an \subseteq \Phi^{-1}(\phi_{G_Z,\Gamma}(\Gamma_{G_Z} \backslash D_{G_Z}))$, and irreducibility of the component $Z^\an$ forces $W = Z$.
\end{proof}

\subsection{External Theorems Used in the Proof}\label{subsec:external}

For complete clarity on dependencies, we summarize the exact external theorems invoked in \Cref{sec:hodge-graphs,sec:stratification,sec:arithmetic,sec:complex-bound,sec:strong-zp}.

\begin{theorem}[Monotonicity of flag-orbit increments; {\cite[Lemmas~6.1 and~6.2]{OAI26}}]\label{thm:oai-flag}
For bounded rank and bounded Hodge indices, generic Mumford--Tate groups are connected and (with $\Q(1)$ adjoined) are detected as the pointwise stabilizers of the rational Hodge vectors in a fixed finite computable list of direct sums of tensor constructions of the form $\bigl(\bigotimes_i \VV_i^{\otimes n_i}\bigr)(m)$ with $n_i \ge 0$ and $m \in \Z$.
Furthermore:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For any fixed linear algebraic group $G$ and bounded cocharacter indices in a faithful representation, the flags induced by such cocharacters form only finitely many $G(\C)$-orbits.
  \item Generic Mumford--Tate groups are invariant under dominant pullback and can only shrink under restriction to irreducible subvarieties (in compatible markings).
  \item For any two admissible variations $\VV, \WW$ on an irreducible variety $A'$ and any irreducible subvariety $A \subseteq A'$, the increment $d(\VV \oplus \WW) - d(\VV)$ is nonnegative and nonincreasing under restriction:
  \begin{equation}\label{eq:submod}
    0 \le d_A(\VV \oplus \WW) - d_A(\VV) \le d_{A'}(\VV \oplus \WW) - d_{A'}(\VV).
  \end{equation}
\end{enumerate}
\end{theorem}

\paragraph{Arithmetic systems and finite-precision comparison.}
Let $k = \Qbar \subset \C$ and let $B/k$ be a smooth connected quasi-projective variety.
Following~\cite[Definitions~6.4, 6.5, and~6.7 and Proposition~10.1]{OAI26} and~\cite[\S2]{LL26}, a finite direct sum $\HH = \bigoplus_{\nu=1}^M H^{m_\nu}(\cA_\nu/B, \Q)(a_\nu)$ of top-degree cohomologies of smooth affine $k$-families $\cA_\nu \to B$ of relative dimension $m_\nu$, each admitting a smooth projective relative compactification with relative simple normal crossings boundary over $B$, defines a \emph{path-geometric (PG) system} on $B$ (with the unit anchor on a point) equipped with compatible Betti, algebraic logarithmic de Rham (regular singular Gauss--Manin connection and algebraic Hodge filtration), and lisse $2$-adic \'{e}tale realizations over a common number field.
Passing to a fixed connected finite \'{e}tale cover over $k$ trivializing $\HH_\Z / 4\HH_\Z$ (called \emph{taking level}), adjoining a separate Tate summand $\Q(1)$, and working over finitely many $\Ralg$-semialgebraic open angular sector charts (each extending to a slightly larger sector) with flat lattice markings and algebraic frames of the Deligne canonical extension, we consider the frame space with coordinates $(x, \sigma)$ (including inverse matrices and local boundary inverses in an affine chart).
Write
\[
  \Psi(x, \sigma) := c(x)^{-1} \sigma, \qquad \Omega := \Psi^{-1} d\Psi = \sigma^{-1} \nabla \sigma.
\]

Let $\mathbf{U}$ be a countably saturated non-principal ultrapower of the standard mathematical universe over $\N$, and let $u$ be a positive infinite real number.
Following~\cite[\S\S7.4--7.6]{OAI26}, an internal list of algebraic data is \emph{low} (at scale $u$) if its length, polynomial degrees, common number-field degree over $\Q$, and absolute logarithmic heights are all $u^{o(1)}$ (meaning at most $u^\varepsilon$ for every standard $\varepsilon > 0$).
Fixing a standard precision exponent $g \ge 0$, a complex number $z$ is \emph{moderate} if $\log^+|z| \le u^{g + o(1)}$, and \emph{negligible} if $z = 0$ or $z^{-1}$ is not moderate; the \emph{residue} $\bar{z}$ is the image modulo the maximal ideal of negligible numbers.
A moderate tuple has \emph{gap} if every low polynomial taking a negligible value on it vanishes there.
By~\cite[Lemmas~7.3 and~7.5]{OAI26}, every point $p$ of a low locally closed variety has a unique smallest irreducible relatively closed low subvariety through it (its \emph{exact low locus}), and every residue of a moderate tuple admits a representative with gap; all such representatives share the same exact low locus (the \emph{residue low locus}), and coordinate projections map residue low loci dominantly onto the corresponding loci.

\begin{theorem}[Finite-precision comparison; {\cite[Theorem~7.6]{OAI26}}]\label{thm:oai-76}
In the ordinary ultrapower $\mathbf{U}$, fix a standard path-geometric system on level over $B/k$ with $\Q(1)$ adjoined, a scale $u$, and any standard precision exponent $g \ge 0$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Small comparison.} Let $X \subseteq B$ be low and irreducible, marked at any smooth point of $X$ in a fixed sector chart.
  In each fixed construction by direct sums, tensor products, and Tate twists, the generic Hodge vectors on $X$ have a $\Q$-basis whose rational coordinates have numerators and denominators bounded in absolute value by $u^{o(1)}$.
  \item \emph{Lifting and submersion.} Let $p = (x, c(x))$ be a moderate tuple on the comparison graph, with residue low locus $A$ in the frame chart and residue low locus $L$ of $x$ in the base chart.
  Then there exists a representative $q = (y, c(y))$ of the residue of $p$ with gap on the comparison graph (in the continued marking on the slightly larger sector), and at every representative $q$ of the residue of $p$ with gap,
  \[
    \Omega_q(T_q A) = \Lie(G_L)_\C.
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Absolute Hodge classes for mixed Nori motives; {\cite[Theorem~B]{Goe26MT}}]\label{thm:goel-B}
Let $K \subset \C$ be a finitely generated subfield over $\Q$, let $M \in \MM(K)$ be a rational mixed Nori motive over $K$, and let $T$ be a tensor construction on $M \oplus \Q(1)$.
For every rational Hodge class $v \in W_0 T_B \cap F^0 T_{B,\C}$ and every field automorphism $\alpha \in \Aut(\C)$, the conjugate class $v^\alpha$ defined via algebraic de Rham cohomology is a rational Hodge class of $T^\alpha$.
\end{theorem}

Finally, in \Cref{sec:stratification} we invoke the following purely cohomological generation theorem for mixed Nori motives, whose proof via simultaneous affine suspension and affine weak Lefschetz is self-contained and independent of \Cref{thm:oai-76}.

\begin{lemma}[Affine generation of mixed Nori motives; {\cite[Lemma~4.1]{LL26}}]\label{lem:ll-affine}
Let $L \subseteq \C$ be a subfield of characteristic zero.
Every rational cohomological mixed Nori motive $M \in \MM(L)$ is a subquotient of a finite direct sum $\bigoplus_\nu H^{m_\nu}(A_\nu)(a_\nu)$ with each $A_\nu$ a smooth affine $L$-variety of dimension $m_\nu$ and $a_\nu \in \Z$.
\end{lemma}

\section{Linear Coordinate Bounds and Total Degree of Integral Mixed Hodge Class Graphs}\label{sec:hodge-graphs}

In this section we establish \Cref{thm:hodge-graph-deg}, which controls both the local lattice coordinates of integral mixed Hodge classes and the global projective total degree of their marked graphs in the de Rham vector bundle.
The entire section is independent of the arithmetic comparison inputs of \Cref{subsec:external}.
We begin by restating the theorem, then prove the linear coordinate bound in \Cref{subsec:linear-coord} (first on the weight-$0$ graded piece via reduced Hodge metrics and then on $W_0$ via the $\fsl_2$-splitting), and finally establish closed algebraicity, finiteness of projection, and the $O((1+H)^r)$ total-degree estimate in \Cref{subsec:graph-degree}.

\thmhodgegraph*

Before starting the proof, we note that $q(v) = Q([v]_0, [v]_0)$ is positive definite on integral Hodge classes: for any $v \in W_0 \VV_{\Z,b} \cap F^0 \VV_{\C,b}$, its weight-$0$ projection $[v]_0 \in \Gr^W_0 \VV_{\Z,b}$ has pure Hodge type $(0,0)$, so the Weil operator $C_b$ of the polarized weight-$0$ Hodge structure $(\Gr^W_0 \VV_b, Q)$ satisfies $C_b [v]_0 = [v]_0$, and hence $q(v) = Q([v]_0, C_b [v]_0) = h_b([v]_0, [v]_0) \ge 0$, where $h_b$ is the positive definite Hodge inner product.
If $q(v) = 0$, then $[v]_0 = 0$, so $v \in W_{-1} \VV_{\Q,b} \cap F^0 \VV_{\C,b}$; because $1 \mapsto v$ defines a morphism of mixed Hodge structures $\Q(0) \to W_{-1} \VV_{\Q,b}$ and $\Gr^W_0(W_{-1} \VV_{\Q,b}) = 0$, strictness of morphisms of mixed Hodge structures~\cite{Del71,Del74} forces $v = 0$.

\subsection{Linear Coordinate Bound}\label{subsec:linear-coord}

We first construct a finite covering of $B(\C)$ by bounded-argument sector charts lifting into standard vertical strips.
Let $\overline{B}$ be a smooth projective compactification of $B$ such that $D := \overline{B} \setminus B$ is a simple normal crossings divisor.
Cover $\overline{B}$ by finitely many algebraic \'{e}tale coordinate charts $\varphi_\alpha : U_\alpha \to \C^n$ ($n = \dim B$) in which $D \cap U_\alpha$ is cut out by $z_1 \cdots z_k = 0$ ($0 \le k \le n$) and on which Deligne's canonical extension~\cite{Del70} of $\cV$ is algebraically free, together with small Nash inverse branches on polydisks whose inner open sub-polydisks cover $\overline{B}$.

To apply vertical-strip estimates uniformly in both punctured and unpunctured directions, we normalize the charts as follows:
\begin{itemize}
  \item \emph{Punctured directions ($1 \le j \le k$).}
  Local monodromy around $z_j = 0$ is quasi-unipotent; passing to a fixed local power cover $z_j = w_j^{m_j}$ ($m_j \ge 1$) on the polydisk makes all local monodromies unipotent.
  Rescaling the outer polydisk to $|z_j| < 1$ (so $|w_j| < 1$), shrink the inner punctured disk to $0 < |z_j| < e^{-2\pi m_j}$ (equivalently $0 < |w_j| < e^{-2\pi}$) and cover it by finitely many overlapping open angular sectors in the $z_j$-coordinate of opening strictly less than $2\pi$ (obtained by rotating the branch cut).
  Each such sector in $z_j$ lifts \emph{univalently} to an open angular sector in $w_j$ of opening strictly less than $2\pi / m_j \le 2\pi$, so after a fixed rotation in $w_j$ the uniformization $w_j = \exp(2\pi i (x_j + i y_j))$ embeds the sector injectively into the standard vertical strip $\mathcal{S}^1 := \{x_j + i y_j \in \mathbb{H} : 0 < x_j < 1,\ y_j > 1\}$.
  \item \emph{Unpunctured directions ($k < j \le n$).}
  Given an inner open disk $|z_j| < \rho$ inside a coordinate disk $|z_j| < R$, choose $0 < \rho < R/2$ sufficiently small that $3\rho / (R - 2\rho) < e^{-2\pi}$ and pick a shifted center $a_j$ with $|a_j| = 2\rho$.
  Deleting $z_j = a_j$ places $|z_j| < \rho$ inside the punctured disk $0 < |z_j - a_j| < R - 2\rho$, where $|z_j - a_j| \in (\rho, 3\rho)$ and the angular spread of $z_j - a_j$ is at most $2 \arcsin(1/2) = \pi/3 < 2\pi$.
  Rescaling $(z_j - a_j)/(R - 2\rho)$ and rotating once lifts the disk injectively into a compactly contained subset of the vertical strip $\mathcal{S}^1$ with trivial (hence unipotent) monodromy around $a_j$.
\end{itemize}
By compactness of $\overline{B}$, finitely many such normalized open sector charts $\Omega_\beta \subseteq B(\C)$ cover $B(\C)$, each admitting a slightly larger open sector $\widetilde{\Omega}_\beta \supset \Omega_\beta$ on which the flat marking continues, and each lifting injectively into the standard vertical strip $\mathcal{S}^n = \{x + i y \in \mathbb{H}^n : 0 < x_j < 1,\ y_j > 1\}$ on which the pulled-back variation has unipotent local monodromy.

\paragraph{Step 1: Pure weight-$0$ linear bound.}
If $d := \rk \Gr^W_0 \VV = 0$, then every integral Hodge class satisfies $q(v) = 0$ and hence $v = 0$, so~\eqref{eq:linear-coord} holds vacuously.
Assume $d \ge 1$.
Fix one normalized sector $\Omega_\beta$, and consider the pure weight-$0$ polarized $\Z\mathrm{VHS}$ $(\Gr^W_0 \VV, Q)$ pulled back to $\mathcal{S}^n$.
By Bakker--Klingler--Tsimerman~\cite[proof of Theorem~1.5, \S4.5, Definition~4.11 and the subsequent Claim]{BKT20}, together with the clarification in~\cite[\S1.5]{BKTErr} (noting that we work directly in the symmetric space of positive definite forms on $\Gr^W_0 \VV_\R$, which is the input space of the reduction argument and unaffected by the Siegel-preimage erratum), we may partition $\mathcal{S}^n$ into finitely many regions (according to the orderings of $y_1, \dots, y_n$ and the orderings of the Hodge norms of a fixed rational basis) such that on each region there exists a fixed ordered rational basis $e = (e_1, \dots, e_d)$ of $\Gr^W_0 \VV_\Q$ and a constant $C_0 > 0$ for which the Gram matrix $h = (h_{ij})_{1 \le i,j \le d}$ of the Hodge inner product $h_b(u, v) = Q(u, C_b v)$ satisfies
\begin{equation}\label{eq:bkt-reduced}
  |h_{ij}| \le C_0 h_{ii} \quad (1 \le i,j \le d),
  \qquad
  \prod_{i=1}^d h_{ii} \le C_0 \det(h).
\end{equation}
Set $D_h := \diag(h_{11}, \dots, h_{dd})$.
By~\eqref{eq:bkt-reduced}, every entry of $D_h^{-1} h$ has modulus at most $C_0$, while
\[
  \det(D_h^{-1} h) = \frac{\det(h)}{\prod_{i=1}^d h_{ii}} \ge C_0^{-1} > 0.
\]
Hence Cramer's rule yields a uniform entrywise bound $\|(D_h^{-1} h)^{-1}\|_\infty := \max_{i,j} |((D_h^{-1} h)^{-1})_{ij}| \le C_1$ depending only on $d$ and $C_0$.

Now let $w \in \Gr^W_0 \VV_{\Z,b}$ be an integral Hodge class of type $(0,0)$, identified with its coordinate column vector in the rational basis $e$.
If $w = 0$, the bound $\|w\|_\infty \le C q(w)$ is trivial; assume therefore that $w \ne 0$, so $q := Q(w, w) > 0$.
Because $w$ belongs to the fixed integral lattice $\Gr^W_0 \VV_\Z$, $Q$ is integral on $\Gr^W_0 \VV_\Z$, and $e$ comes from a finite collection of fixed rational bases, there exists a fixed constant $\delta > 0$ (the reciprocal of a common denominator of all basis vectors) such that every nonzero coordinate of $Q w = (Q(e_i, w))_{i=1}^d$ satisfies $|(Q w)_i| \ge \delta$.
Since $w$ has pure type $(0,0)$, the Weil operator fixes $w$, and therefore $h w = Q w$ as column vectors.
By the Cauchy--Schwarz inequality for the positive definite form $h$,
\[
  |(h w)_i| = |h(e_i, w)| \le \sqrt{h_{ii} q} \qquad (1 \le i \le d).
\]
We now bound each entry of $D_h^{-1} h w$:
\begin{itemize}
  \item If $h_{ii} < \delta^2 / q$, then $|(Q w)_i| = |(h w)_i| \le \sqrt{h_{ii} q} < \delta$, which forces $(h w)_i = 0$ and hence $(D_h^{-1} h w)_i = 0$.
  \item If $h_{ii} \ge \delta^2 / q$, then
  \[
    |(D_h^{-1} h w)_i| = \frac{|(h w)_i|}{h_{ii}} \le \sqrt{\frac{q}{h_{ii}}} \le \frac{q}{\delta}.
  \]
\end{itemize}
Thus $\|D_h^{-1} h w\|_\infty \le q/\delta$ in all coordinates.
Multiplying on the left by $(D_h^{-1} h)^{-1}$ yields
\begin{equation}\label{eq:pure-linear}
  \|w\|_\infty = \bigl\|(D_h^{-1} h)^{-1} (D_h^{-1} h w)\bigr\|_\infty \le d C_1 \delta^{-1} q.
\end{equation}
Since the change of basis between the finitely many rational bases $e$ and a fixed integral flat lattice basis of $\Gr^W_0 \VV_\Z$ on $\Omega_\beta$ is bounded,~\eqref{eq:pure-linear} holds in the flat lattice basis on $\Omega_\beta$ as well.

\paragraph{Step 2: Mixed transfer via the $\fsl_2$-splitting.}
Let $v \in W_0 \VV_{\Z,b} \cap F^0 \VV_{\C,b}$ be an integral mixed Hodge class over $b \in \Omega_\beta$.
By Bakker--Brunebarbe--Klingler--Tsimerman~\cite[Theorems~3.11 and~5.4]{BBKT24} (the $\fsl_2$-splitting of Deligne and Brosnan--Pearlstein), the canonical $\fsl_2$-splitting of the admissible variation $\VV$ defines a grading operator $T_b \in \End(\VV_{\R,b})$ (preserving $W_\bullet$ and acting as multiplication by $k$ on the $k$-th weight summand of the splitting; cf.~\cite[\S3.1]{BBKT24}) whose matrix entries in the flat basis of $\Omega_\beta$ are uniformly bounded throughout the vertical strip $\mathcal{S}^n$.

Because $1 \mapsto v$ is a morphism of real mixed Hodge structures $\R(0) \to \VV_{\R,b}$ and the $\fsl_2$-splitting is functorial for morphisms of real mixed Hodge structures~\cite[Theorem~3.11]{BBKT24}, we must have $T_b(v) = 0$.
Fix a linear section $s : \Gr^W_0 \VV_\R \to W_0 \VV_\R$ of the quotient projection $W_0 \VV_\R \to \Gr^W_0 \VV_\R$, and consider the Lagrange interpolation operator on $W_0 \VV_\R$:
\[
  P_b := \prod_{\substack{k < 0 \\ \Gr^W_k \VV \ne 0}} \frac{T_b - k I}{-k} \in \End(W_0 \VV_\R).
\]
On the eigenspace decomposition $W_0 \VV_\R = \bigoplus_{k \le 0} V_{k,b}$ of $T_b$, the operator $P_b$ acts as the identity on $V_{0,b}$ and annihilates every $V_{k,b}$ with $k < 0$ (hence annihilates $W_{-1} \VV_\R$).
Since $s([v]_0) - v \in W_{-1} \VV_\R$ and $v \in V_{0,b}$, we obtain
\begin{equation}\label{eq:sl2-recover}
  v = P_b(v) = P_b\bigl(s([v]_0)\bigr)
  = \left(\prod_{\substack{k < 0 \\ \Gr^W_k \VV \ne 0}} \frac{T_b - k I}{-k}\right) s([v]_0).
\end{equation}
Uniform boundedness of $T_b$ on $\mathcal{S}^n$ gives uniform boundedness of $P_b \circ s$, so combining~\eqref{eq:sl2-recover} with~\eqref{eq:pure-linear} yields
\[
  \|v\|_\infty \ll \|[v]_0\|_\infty \ll q(v)
\]
on each normalized sector $\Omega_\beta$.

Finally, let $\{O_\gamma\}$ be any fixed finite collection of flatly marked open semialgebraic charts covering $B(\C)$.
Since each $O_\gamma$ and each $\Omega_\beta$ (defined in Nash local coordinates on \'{e}tale charts) is definable in $\Ranexp$, every overlap $O_\gamma \cap \Omega_\beta$ has only finitely many connected components, on each of which the two flat markings differ by a constant rational matrix.
Taking the maximum operator norm over all finitely many overlap components proves~\eqref{eq:linear-coord} and completes Part~(1) of \Cref{thm:hodge-graph-deg}.

\subsection{Closed Algebraicity, Finiteness, and Polynomial Total Degree}\label{subsec:graph-degree}

Fix $H \ge 1$, and retain the finite covering of $B(\C)$ by the flatly marked normalized sector charts $\{\Omega_\beta\}$.
By Part~(1), on each $\Omega_\beta$ every integral Hodge class $v \in W_0 \VV_{\Z,b} \cap F^0 \VV_{\C,b}$ with $q(v) \le H$ satisfies $\|v\|_\infty \le C H$ in the flat lattice basis of $W_0 \VV_\Z$ (which has rank $r$).
Consequently, on each $\Omega_\beta$, at most $(2\lfloor C H \rfloor + 1)^r = O((1+H)^r)$ flat lattice vectors $v \in W_0 \VV_\Z$ can occur.

For a fixed chart $\Omega_\beta$ and a fixed flat lattice vector $v \in W_0 \VV_\Z$, define the local branch
\[
  Z_{\beta,v} := \bigl\{(b, c(b)v) \in \cV|_{\Omega_\beta} : c(b)v \in F^0 \cV_b\bigr\}.
\]
Since $b \mapsto c(b)v$ is holomorphic and $F^0 \cV \subseteq \cV$ is an algebraic subbundle, $Z_{\beta,v}$ is a closed complex analytic subset of $\cV|_{\Omega_\beta}$.
Because $Z_H \cap \cV|_{\Omega_\beta}$ is the finite union of the branches $Z_{\beta,v}$ over lattice vectors with $\|v\|_\infty \le C H$ and $q(v) \le H$, $Z_H$ is a closed complex analytic subset of $\cV$.
The same reasoning shows that its projection $\pi(Z_H) \subseteq B$ is locally on $\Omega_\beta$ a finite union of closed complex analytic subsets $\{b \in \Omega_\beta : c(b)v \in F^0 \cV_b\}$, hence closed complex analytic in $B$.

\paragraph{Definability, closed algebraicity, and finiteness.}
Because $(\cV, \nabla)$ has quasi-unipotent local monodromy at infinity (hence eigenvalues of modulus $1$), Bakker--Grimm--Schnell--Tsimerman~\cite[Proposition~4.1 and Corollary~4.2]{BGST23} show that on each bounded-argument sector $\Omega_\beta$ the transition matrix $c(b)$ between the flat frame and an algebraic frame of the Deligne canonical extension is $\Ranexp$-definable.
Replacing the lattice vector $v$ by an arbitrary real vector $v \in \R^r$ yields a \emph{fixed} $\Ranexp$-definable family
\[
  \cZ_\beta := \bigl\{(b, w, v) \in \cV|_{\Omega_\beta} \times \R^r : w = c(b) v \in F^0 \cV_b\bigr\},
\]
independent of $H$.
Since $Z_H$ and $\pi(Z_H)$ are finite unions of fibers of these definable families, both $Z_H \subseteq \cV$ and $\pi(Z_H) \subseteq B$ are $\Ranexp$-definable closed complex analytic subsets.
By the Peterzil--Starchenko definable Chow theorem~\cite[Theorem~4.4 and Corollary~4.5]{PS09} (see also~\cite[Theorem~2.2]{MPT19} and~\cite[Theorem~4.13]{BKT20}), both $Z_H \subseteq \cV$ and $\pi(Z_H) \subseteq B$ are closed algebraic subsets.

Moreover, the algebraic projection $\pi : Z_H \to B$ is finite.
Indeed, its fibers are finite, so it is quasi-finite.
To check properness, embed $\cV$ as an open subset of its projective bundle completion $\PP(\cV \oplus \cO_B)$ over $B$, and let $\overline{Z}_H^{\mathrm{bun}}$ be the Zariski closure of $Z_H$ in $\PP(\cV \oplus \cO_B)$.
If $\overline{Z}_H^{\mathrm{bun}}$ contained a point $p_\infty$ at infinity over some $b_0 \in B(\C)$, then by analytic density of $Z_H$ in $\overline{Z}_H^{\mathrm{bun}}$ there would exist a sequence $(b_m, w_m) \in Z_H$ converging to $p_\infty$; choosing $\Omega_\beta$ containing $b_0$, for large $m$ each $(b_m, w_m)$ would lie on one of the finitely many continuous sections $b \mapsto (b, c(b)v)$ over $\Omega_\beta$ and therefore stay bounded in $\cV|_{\Omega_\beta}$, contradicting $w_m \to \infty$.
Hence $Z_H = \overline{Z}_H^{\mathrm{bun}}$ is closed in $\PP(\cV \oplus \cO_B)$, so $\pi : Z_H \to B$ is proper and quasi-finite, hence finite.

\paragraph{Total degree estimate.}
Fix a locally closed quasi-projective embedding $\cV \hookrightarrow \PP^M_\C$.
Fix a dimension $0 \le d \le \dim \cV$, and let $W_1, \dots, W_s$ be the distinct $d$-dimensional irreducible components of $Z_H$.
For each $j \in \{1, \dots, s\}$, the boundary $\overline{W}_j \setminus W_j$, the singular locus $\Sing(W_j)$, and the intersection $W_j \cap W'$ with \emph{every} other irreducible component $W' \ne W_j$ of $Z_H$ (whether $\dim W' < d$, $\dim W' = d$, or $\dim W' > d$, since $W_j \not\subseteq W'$ implies $\dim(W_j \cap W') < d$) all have dimension strictly smaller than $d$.
Choose a general complex linear subspace $L \subseteq \PP^M_\C$ of codimension $d$.
Then $L$ misses all of these lower-dimensional loci and intersects each $\overline{W}_j$ transversely in exactly $\deg(\overline{W}_j)$ distinct points lying in $W_j^\sm \setminus \bigcup_{W' \ne W_j} W'$.

Every point $p \in \bigcup_{j=1}^s (L \cap W_j)$ therefore has an open neighborhood in $\cV$ where $Z_H$ coincides with $W_j$ and $L \cap Z_H = L \cap W_j$ is isolated at $p$.
Thus every such $p$ is an \emph{isolated point} of $L \cap Z_H$.
Since the charts $\Omega_\beta$ cover $B(\C)$, each such $p$ belongs to at least one local branch $Z_{\beta,v} \subseteq Z_H$, and because $p$ is isolated in $L \cap Z_H$, it is automatically an isolated point of $L \cap Z_{\beta,v}$.
Now, for each fixed $\beta$ and $d$, the incidence family
\[
  \bigl\{(p, v, L) \in \cV|_{\Omega_\beta} \times \R^r \times \operatorname{Grass}(M - d, \PP^M) : p \in L \cap Z_{\beta,v}\bigr\}
\]
is definable in the o-minimal structure $\Ranexp$.
By o-minimal uniform finiteness of connected components~\cite[Chapter~3, Corollary~3.6]{vdD98}, there exists a uniform constant $M_{\beta,d} < \infty$, independent of $v$ and $L$, such that $\#\Iso(L \cap Z_{\beta,v}) \le M_{\beta,d}$ for all $v \in \R^r$ and all codimension-$d$ subspaces $L$.
Summing over all charts $\beta$ and all $O((1+H)^r)$ lattice vectors $v$ with $\|v\|_\infty \le C H$ gives
\[
  \sum_{j=1}^s \deg(\overline{W}_j)
  \le \#\Iso(L \cap Z_H)
  \le \sum_\beta \sum_{\substack{v \in W_0 \VV_\Z \\ \|v\|_\infty \le CH}} \#\Iso(L \cap Z_{\beta,v})
  = O\bigl((1+H)^r\bigr).
\]
Summing over $d = 0, 1, \dots, \dim \cV$ yields the asserted $O((1+H)^r)$ bound for the total degree of $Z_H$ (with implied constant depending only on $(B, \VV, Q)$ and the fixed embedding).
The exact same linear-slice argument applied to the projections $\{b \in \Omega_\beta : c(b)v \in F^0 \cV_b\}$ in any fixed locally closed embedding of $B$ gives the same bound for $\pi(Z_H)$.
Finally, restricting to $0 < q(v) \le H$ or $q(v) = h \le H$ merely restricts the finite subset of lattice vectors $v$ on each chart $\Omega_\beta$, leaving the entire proof unchanged.
This proves \Cref{thm:hodge-graph-deg}. \qed

\section{Pointwise Realization at Degenerations and Finite Algebraic Stratification}\label{sec:stratification}

This section builds the geometric bridge from an arbitrary geometric $\Z\VMHS$ on $S$ (whose geometric presentation may hold only on a dense open subset $U \subseteq S$) to finitely many fixed $\Qbar$-defined smooth affine parent families.
In \Cref{subsec:nearby-cycles}, we use Saito's unipotent nearby cycles, Tubach's six-functor Hodge realization, the Ivorra--Morel equivalence, and Long--Le Blanc's affine generation lemma to show that every fiber---including fibers over the degeneration locus $S \setminus U$---satisfies the pointwise affine realization condition $(*)_s$ (\Cref{prop:pointwise-realization}).
In \Cref{subsec:finite-strat}, we combine \Cref{thm:hodge-graph-deg} with the Baire category theorem and Noetherian induction to assemble these pointwise realizations into a finite algebraic stratification with finite \'{e}tale covers mapping into fixed $\Qbar$-defined arithmetic parent families (\Cref{thm:finite-stratification}).
Nothing in this section uses \Cref{thm:oai-76} or \Cref{thm:goel-B}.

\subsection{Pointwise Realization at Degenerations via Nearby Cycles}\label{subsec:nearby-cycles}

Let $S$ be a smooth irreducible complex quasi-projective variety and $\VV$ an admissible graded-polarizable integral $\VMHS$ on $S$ (modulo torsion).
Recall from \Cref{subsec:results} that $\VV$ is of \emph{geometric origin} (generalizing~\cite[Definition~1.9(1)]{KT25} to rational subquotients and finite tensor constructions) if there exist a nonempty Zariski-open subset $U \subseteq S$ and finitely many algebraic morphisms $g_\alpha : X_\alpha \to U$ such that, after shrinking $U$ if necessary, each $R^{i_\alpha} g_{\alpha,*}\Q$ is a local system underlying a smooth admissible $\Q\VMHS$ on $U$, and $\VV_\Q|_U$ is a subquotient (in the category of rational $\VMHS$ on $U$) of a finite tensor construction (allowing finite direct sums, tensor products, duals, and Tate twists) built from the $R^{i_\alpha} g_{\alpha,*}\Q$.
Recall also that a point $s \in S(\C)$ satisfies condition $(*)_s$ if $\VV_{\Q,s}$ is a rational mixed Hodge subquotient of $\bigoplus_\nu H^{m_\nu}(A_\nu, \Q)(a_\nu)$ for finitely many smooth affine complex varieties $A_\nu$ with $m_\nu = \dim A_\nu$ and integers $a_\nu \in \Z$.

\begin{proposition}[Pointwise affine realization at all fibers]\label{prop:pointwise-realization}
If $(S, \VV)$ is of geometric origin, then every point $s \in S(\C)$ satisfies $(*)_s$.
In particular, this includes every point lying in the degeneration locus $S \setminus U$.
\end{proposition}

\begin{proof}
First, for each algebraic morphism $g_\alpha : X_\alpha \to U$, take a Nagata relative compactification $\bar{g}_\alpha : \overline{X}_\alpha \to U$ with open immersion $X_\alpha \hookrightarrow \overline{X}_\alpha$, equip $\overline{X}_\alpha$ with an algebraic Whitney stratification compatible with $X_\alpha$ and $\overline{X}_\alpha \setminus X_\alpha$~\cite{Ver76}, and shrink $U$ to a nonempty Zariski-open subset $U' \subseteq U$ over which every $\bar{g}_\alpha$ is a submersion on every stratum.
By Thom's first isotopy lemma~\cite{GM88}, each $g_\alpha : X_\alpha|_{U'} \to U'$ is locally topologically trivial over $U'$.
Hence each $R^{i_\alpha} g_{\alpha,*}\Q|_{U'}$ is a local system satisfying fiberwise Betti base change $(R^{i_\alpha} g_{\alpha,*}\Q)_u \cong H^{i_\alpha}(X_{\alpha,u}, \Q)$, and by conservativity of the forgetful functor $\mathrm{rat} : D^b\MHM \to D^b_c(\Q)$ and Saito's equivalence~\cite[Theorem~3.27 and~\S4.2]{Sai90MHM}, the shifted variation $(R^{i_\alpha} g_{\alpha,*}\Q)[\dim U']$ coincides with ${}^p H^{i_\alpha + \dim U'}(R g_{\alpha,*}\Q_{X_\alpha}^H) \in \MHM(U')$ and satisfies fiberwise mixed Hodge base change at every $u \in U'(\C)$.
Replace $U$ by $U'$.

If $s \in U(\C)$, then by fiberwise base change $\VV_{\Q,s}$ is a subquotient of the corresponding tensor construction on the rational mixed Hodge structures $H^{i_\alpha}(X_{\alpha,s}, \Q)$.
Each $H^{i_\alpha}(X_{\alpha,s})$ is a cohomological Nori motive in the Tannakian category $\MM(\C)$~\cite{HMS17}, so the tensor construction lies in $\MM(\C)$ and its Hodge realization coincides with Deligne's mixed Hodge structure~\cite[Corollary~4.3]{Sai99MHC}.
Applying \Cref{lem:ll-affine} yields $(*)_s$.

Assume now that $s \in S(\C) \setminus U(\C)$, which implies $\dim S \ge 1$.
Let $Z := S \setminus U$, a proper closed subvariety of $S$.
Since the tangent cone $C_s Z \subseteq T_s S$ has dimension $\dim_s Z < \dim S$, choosing algebraic \'{e}tale coordinates on a neighborhood of $s$ in $S$ centered at $s$ and taking a line through the origin outside $C_s Z$ produces---after taking the irreducible component through $s$ and deleting finitely many points---a smooth irreducible affine algebraic curve $C \subseteq S$ passing through $s$ with $C^* := C \setminus \{s\} \subseteq U$, together with a regular local parameter $t : C \to \A^1$ such that $t^{-1}(0) = \{s\}$ (scheme-theoretically) and $t(C^*) \subseteq T_1 := \Gm \setminus \{1\}$.
Write
\[
  j : C^* \hookrightarrow C, \qquad i_s : \{s\} \hookrightarrow C
\]
for the open and closed inclusions, and $\iota : C^* \hookrightarrow U$ for the inclusion into $U$.

\paragraph{Step 1: Motivic lift of the parent variation on $C^*$.}
Let $\HH$ denote the finite tensor construction on the $R^{i_\alpha} g_{\alpha,*}\Q$ over $U$ of which $\VV_\Q|_U$ is a subquotient, restricted to $C^*$, and set $K := \HH[1] \in \MHM(C^*)$.
We invoke Tubach's Hodge realization functor~\cite[Theorem~0.1, Theorem~4.5, and Corollary~4.8]{Tub25Nori},
\[
  R_H : D^b\bigl(\cM_\perv(-)\bigr) \longrightarrow D^b\bigl(\MHM(-)\bigr),
\]
which commutes with all six operations ($f^*, f_*, f_!, f^!, \otimes, \underline{\Hom}$) and is $t$-exact for the perverse $t$-structures.
For each $\alpha$, define in $D^b(\cM_\perv(C^*))$:
\[
  M_\alpha := \iota^*\Bigl({}^p H^{i_\alpha + \dim U}\bigl(g_{\alpha,*} \Q_{X_\alpha}\bigr)\Bigr)[-\dim U],
  \qquad
  N_\alpha := {}^p H^0\bigl(M_\alpha[1]\bigr)[-1].
\]
By six-functor compatibility and perverse $t$-exactness of $R_H$, we have $R_H({}^p H^{i_\alpha + \dim U}(g_{\alpha,*} \Q_{X_\alpha})) \cong (R^{i_\alpha} g_{\alpha,*}\Q)[\dim U]$; since $R^{i_\alpha} g_{\alpha,*}\Q$ is a local system on smooth $U$, pulling back along $\iota$ and shifting gives $R_H(N_\alpha) \cong \iota^*(R^{i_\alpha} g_{\alpha,*}\Q)$ (unshifted in $D^b\MHM(C^*)$).
Because $C^*$ is smooth, the dual of an unshifted smooth $\VMHS$ $\mathcal{L}$ on $C^*$ is $\underline{\Hom}(\mathcal{L}, \Q_{C^*})$ in $D^b\MHM(C^*)$.
Performing the exact same finite tensor construction (direct sums, tensor products, internal $\underline{\Hom}(-, \Q_{C^*})$, and Tate twists) on the objects $N_\alpha$ in $D^b(\cM_\perv(C^*))$ yields an object $N \in D^b(\cM_\perv(C^*))$ with $R_H(N) \cong \HH$; setting $K_\mot := {}^p H^0(N[1]) \in \cM_\perv(C^*)$ gives $R_H(K_\mot) \cong \HH[1] = K$.

\paragraph{Step 2: Unipotent nearby cycles and the motivic logarithmic variation.}
Let $\psi_{t,1} : \MHM(C^*) \to \MHM(\{s\}) = \MHS_\Q$ denote Saito's unipotent nearby-cycle functor (which includes the perverse shift and is exact; see~\cite{Sai90Ext} and~\cite[Propositions~3.29--3.31]{Tub25Stacks}).
For $h \ge 0$, let $E_h$ denote Saito's standard unipotent $\Q\VMHS$ on $\Gm$ of rank $h+1$~\cite[\S1.1]{Sai90Ext}, whose monodromy has a single Jordan block, whose weights are $0, 2, \dots, 2h$ with $\Gr^W_{2j} E_h \simeq \Q(-j)$, and whose stalk at $t = 1$ splits canonically over $\Q$.
Explicitly, following~\cite[\S1.1]{Sai90Ext}, $E_h$ carries canonical multivalued flat sections $e_j \in E_{h,\Q}(j)$ ($0 \le j \le h$) satisfying $N e_j = j e_{j-1}$ (with $e_{-1} := 0$ and $N := (2\pi i)^{-1} \log T$), and single-valued canonical-extension sections $\tilde{e}_j := \sum_{i=0}^j \binom{j}{i}(-\log t)^i e_{j-i}$ spanning the Hodge filtration $F^p E_h = \bigoplus_{j \ge p} \cO \tilde{e}_j$.
Since $K \in \MHM(C^*)$ extends to $M := j_{!*} K \in \MHM(C)$ with $j^* M = K$, choosing $h \ge 0$ sufficiently large that $N^{h+1} = 0$ on $\psi_{t,1} K$ yields, by Saito~\cite[Proposition~1.3]{Sai90Ext}, an isomorphism of rational mixed Hodge structures:
\begin{equation}\label{eq:saito-nearby}
  \psi_{t,1} K \simeq {}^p H^{-1} i_s^* R j_*\bigl(K \otimes t^* E_h\bigr),
\end{equation}
where $t^* E_h$ is unshifted, so $K \otimes t^* E_h \in \MHM(C^*)$.

We verify directly that $E_1|_{T_1}$ is motivic and that $E_h|_{T_1} \simeq \Sym^h(E_1|_{T_1})$.
On $T_1 = \Gm \setminus \{1\}$, consider the relative cohomology variation
\[
  E_1' := H^1(\Gm, \{1, t\}; \Q),
\]
an extension $0 \to \Q(0) \to E_1' \to \Q(-1) \to 0$.
In homology $H_1(\Gm, \{1, t\}; \Q)$, let $\gamma_t$ be a path from $1$ to $t$ and $\delta$ the positively oriented unit circle around $0$.
Integrating the logarithmic $1$-form $\eta = dz/z \in F^1 H^1_\dR(\Gm, \{1, t\})$ gives $\int_{\gamma_t} \eta = \log t$ and $\int_\delta \eta = 2\pi i$.
In the dual Betti basis $(\alpha, \beta)$ of $H^1(\Gm, \{1, t\}; \Q)$, we thus have $\eta = (\log t)\alpha + (2\pi i)\beta$.
As $t$ loops positively once around $0$, $\log t \mapsto \log t + 2\pi i$; since $\eta$ is single-valued, monodromy acts by $T(\alpha) = \alpha$ and $T(\beta) = \beta - \alpha$.
Setting $e_0 := -\alpha \in E'_{1,\Q}$ and $e_1 := 2\pi i \beta \in E'_{1,\Q}(1)$ yields $T(e_1) = e_1 + 2\pi i e_0$, hence $N e_1 = e_0$, $N e_0 = 0$, and setting $\tilde{e}_0 := e_0$, $\tilde{e}_1 := e_1 - (\log t) e_0 = \eta$, we obtain $F^1 = \cO \tilde{e}_1$, which splits canonically over $\Q$ along the principal continuation to $t = 1$ ($\log 1 = 0$, via $\alpha, \beta \in E'_{1,\Q}$).
This matches Saito's $E_1|_{T_1}$ verbatim~\cite[\S1.1]{Sai90Ext}.
Moreover, the map $\Sym^h E_1 \to E_h$ sending $e_0^{h-j} e_1^j \mapsto e_j$ intertwines $N$ (since $N(e_0^{h-j} e_1^j) = j e_0^{h-(j-1)} e_1^{j-1}$), preserves weights, and maps $\tilde{e}_0^{h-j} \tilde{e}_1^j = e_0^{h-j}(e_1 - (\log t)e_0)^j$ to $\sum_{i=0}^j \binom{j}{i}(-\log t)^i e_{j-i} = \tilde{e}_j$, giving an isomorphism $\Sym^h(E_1|_{T_1}) \xrightarrow{\sim} E_h|_{T_1}$ of $\Q\VMHS$ on $T_1$.

To realize $E_1|_{T_1}$ motivically, let $\pi : Y := \Gm \times T_1 \to T_1$ be the projection, let $Z_1 \subset Y$ be the union of the two disjoint sections $t \mapsto (1, t)$ and $t \mapsto (t, t)$, and let $u : Y \setminus Z_1 \hookrightarrow Y$ be the complement.
Then $u_! \Q_{Y \setminus Z_1} \in D^b(\cM_\perv(Y))$ computes relative cohomology under $R_H$, so
\[
  E_{1,\mot} := {}^p H^2\bigl(\pi_* u_! \Q_{Y \setminus Z_1}\bigr)[-1] \in D^b\bigl(\cM_\perv(T_1)\bigr)
\]
satisfies $R_H(E_{1,\mot}) \cong E_1|_{T_1}$.
Because $E_h|_{T_1} \simeq \Sym^h(E_1|_{T_1})$ is a direct summand of $(E_1|_{T_1})^{\otimes h}$ in $\VMHS(T_1)$ (via the rational symmetrizing idempotent) and the functor ${}^p H^{-1} i_s^* R j_*$ is additive,~\eqref{eq:saito-nearby} shows that $\psi_{t,1} K$ is a direct summand of
\[
  {}^p H^{-1} i_s^* R j_*\Bigl(K \otimes t^*\bigl((E_1|_{T_1})^{\otimes h}\bigr)\Bigr)
  \cong R_H(M_s),
\]
where
\[
  M_s := {}^p H^{-1} i_s^* j_*\Bigl(K_\mot \otimes t^*\bigl(E_{1,\mot}^{\otimes h}\bigr)\Bigr) \in \cM_\perv(\Spec \C).
\]

\paragraph{Step 3: Passing to the subquotient $\VV_{\Q,s}$ and affine generation.}
Because $\VV_\Q|_{C^*}[1]$ is a subquotient of $K = \HH[1]$ in the full abelian subcategory $\VMHS^{\mathrm{adm}}(C^*)[1] \hookrightarrow \MHM(C^*)$~\cite[Theorem~3.27]{Sai90MHM} and $\psi_{t,1}$ is exact, $\psi_{t,1}(\VV_\Q|_{C^*}[1])$ is a mixed Hodge subquotient of $\psi_{t,1} K$, hence a subquotient of $R_H(M_s)$.
Since $\VV$ is smooth across $s \in C$, its local monodromy around $s$ is trivial ($h = 0$ suffices in~\eqref{eq:saito-nearby}), and the natural adjunction morphism
\[
  \VV_{\Q,s} = {}^p H^0\bigl(i_s^*(\VV_\Q|_C)\bigr)
  \longrightarrow {}^p H^0\bigl(i_s^* R j_*(\VV_\Q|_{C^*})\bigr)
  = {}^p H^{-1} i_s^* R j_*\bigl(\VV_\Q|_{C^*}[1]\bigr)
  \simeq \psi_{t,1}\bigl(\VV_\Q|_{C^*}[1]\bigr)
\]
is an isomorphism on underlying $\Q$-vector spaces (as $(R^0 j_* j^* \VV_\Q)_s = \VV_{\Q,s}$), hence an isomorphism of rational mixed Hodge structures.
Thus $\VV_{\Q,s}$ is a rational mixed Hodge subquotient of $R_H(M_s)$.

Finally, by Ivorra--Morel~\cite[Proposition~2.11]{IM23}, there is a canonical equivalence $F : \HM(\C) \xrightarrow{\sim} \cM_\perv(\Spec \C)$ with homological Nori motives; combining $F$ with the contravariant dual equivalence $d : \MM(\C)^{\mathrm{op}} \xrightarrow{\sim} \HM(\C)$ (reversing Tate twists; see~\cite[Remark~3.2]{HubSA}) and perverse Verdier duality $\mathbb{D}$ on $\cM_\perv(\Spec \C)$~\cite[Proposition~2.6]{IM23} gives a covariant exact equivalence $\mathbb{D} \circ F \circ d : \MM(\C) \xrightarrow{\sim} \cM_\perv(\Spec \C)$.
On any pair $(Y, Z)$ with $u : Y \setminus Z \hookrightarrow Y$ and $a : Y \to \Spec \C$, six-functor compatibility of $R_H$ gives
\[
  R_H\bigl(\mathbb{D} F d (H^i(Y, Z))\bigr) \cong H^0\bigl(R a_* u_! \Q^H_{Y \setminus Z}[i]\bigr) = H^i(Y, Z; \Q),
\]
whose mixed Hodge structure agrees with Deligne's by~\cite[Corollary~4.3]{Sai99MHC}.
Applying \Cref{lem:ll-affine} to the object of $\MM(\C)$ corresponding to $M_s$ and taking Hodge realizations shows that $R_H(M_s)$---and therefore its subquotient $\VV_{\Q,s}$---is a rational mixed Hodge subquotient of a finite direct sum $\bigoplus_\nu H^{m_\nu}(A_\nu, \Q)(a_\nu)$ with $A_\nu/\C$ smooth affine of dimension $m_\nu$.
\end{proof}

\subsection{From Pointwise Realization to Finite Algebraic Stratification}\label{subsec:finite-strat}

We now show that pointwise realization $(*)_s$ at every point of $S(\C)$ automatically globalizes into finitely many algebraic correspondences into fixed $\Qbar$-defined arithmetic parent families.

\begin{theorem}[Finite algebraic stratification into arithmetic parent families]\label{thm:finite-stratification}
Let $S$ be a smooth irreducible complex quasi-projective variety and $\VV$ an admissible graded-polarizable integral $\VMHS$ on $S$ (modulo torsion) such that every point $s \in S(\C)$ satisfies $(*)_s$.
Then there exists a finite partition $S = \bigsqcup_{j=1}^N S_j$ into smooth irreducible locally closed subvarieties $S_j$, together with, for each $j$:
\begin{itemize}
  \item a finite \'{e}tale surjective morphism $p_j : S'_j \to S_j$ from a smooth irreducible variety $S'_j$;
  \item a fixed smooth connected affine variety $B_j$ defined over $k = \Qbar$ carrying a finite direct sum
  \[
    \HH_j = \bigoplus_{\nu=1}^{M_j} H^{m_{j,\nu}}(\cA_{j,\nu} / B_j, \Q)(a_{j,\nu})
  \]
  of top-degree cohomologies of smooth affine $k$-families $\cA_{j,\nu} \to B_j$ of relative dimension $m_{j,\nu}$, each equipped with a relative smooth projective compactification and relative simple normal crossings boundary over $B_j$ such that the Betti, algebraic logarithmic de Rham, and lisse $2$-adic realizations hold on $B_j$ over a number field; and
  \item an algebraic morphism $b_j : S'_j \to B_{j,\C}$ (possibly defined over $\C$)
\end{itemize}
such that for \emph{every} point $x \in S'_j(\C)$, the fiber $\VV_{\Q,p_j(x)}$ is a rational mixed Hodge subquotient of $\HH_{j, b_j(x)}$.
\end{theorem}

\begin{proof}
If $\VV = 0$, the assertion is trivial (take $N = 1$, $S'_1 = S_1 = S$, $B_1 = \Spec k$, $\HH_1 = 0$).
Assume $\rk \VV \ge 1$.

\paragraph{Step 1: Countable enumeration of $k$-defined parent families.}
We first produce a countable list $\{(B_\alpha, \HH_\alpha)\}_{\alpha \in \N}$ of smooth connected affine $k$-varieties carrying variations $\HH_\alpha$ of the required form such that every complex direct sum $\bigoplus_{\nu=1}^M H^{m_\nu}(A_\nu, \Q)(a_\nu)$ as in~\eqref{eq:star-s} appears as a fiber $\HH_{\alpha, b_0}$ for some $\alpha$ and some $b_0 \in B_\alpha(\C)$.

Indeed, given finitely many smooth affine complex varieties $A_\nu$ ($\dim A_\nu = m_\nu$) and twists $a_\nu \in \Z$, we first discard any connected components of $A_\nu$ of dimension strictly less than $m_\nu$ (since top-degree cohomology $H^{m_\nu}$ of a lower-dimensional smooth affine variety vanishes) so that each $A_\nu$ is equidimensional of dimension $m_\nu$.
Choose for each $\nu$ a smooth projective compactification $\overline{A}_\nu/\C$ with simple normal crossings boundary $D_\nu = \overline{A}_\nu \setminus A_\nu$ by embedded resolution of singularities, together with a closed affine presentation $A_\nu \hookrightarrow \A^{N_\nu}_\C$ and mutually inverse morphisms identifying $A_\nu$ with $\overline{A}_\nu \setminus D_\nu$.
The finitely many complex coefficients defining all of these varieties, divisor strata, embeddings, and isomorphisms generate a finitely generated extension $L/k$ inside $\C$.
Choose a smooth connected affine $k$-variety $B$ with function field $L$; the embedding $L \hookrightarrow \C$ defines a $k$-generic point $b_0 \in B(\C)$.
Spreading out the data over a nonempty affine $k$-open subset $B' \subseteq B$ preserves smoothness of $\overline{\cA}_\nu \to B'$, relative simple normal crossings of $\cD_\nu \subset \overline{\cA}_\nu$, and the affine isomorphism $\cA_\nu \cong \overline{\cA}_\nu \setminus \cD_\nu$.
Shrinking $B'$ further to a nonempty affine $k$-open subset (which still contains the $k$-generic point $b_0$) ensures that the Betti, algebraic logarithmic de Rham, and lisse $2$-adic realizations hold on $B'$ over a number field, as in~\cite[Proposition~10.1]{OAI26} and~\cite[\S2]{LL26}.
Since $k = \Qbar$ is countable, there are only countably many finite presentations of such data $(B', (\overline{\cA}_\nu, \cD_\nu, \cA_\nu, m_\nu, a_\nu))$ over $k$.
At the $k$-generic point $b_0 \in B'(\C)$, the fiber of $\HH$ is isomorphic to $\bigoplus_\nu H^{m_\nu}(A_\nu, \Q)(a_\nu)$.

\paragraph{Step 2: Encoding rational subquotients as a countable union of closed algebraic incidence varieties.}
Fix one pair $(B, \HH)$ from the countable list, and equip $S \times B_\C$ with the admissible graded-polarizable integral $\VMHS$ $\WW := \pr_2^* \HH \oplus \pr_1^* \VV$ (using the torsion-free integral cohomology lattice on $\HH$ with saturated weight filtration and cleared graded polarizations).
Denote the direct-sum fiber projections by $p_H : \HH_{\Q,b} \oplus \VV_{\Q,s} \to \HH_{\Q,b}$ and $p_V : \HH_{\Q,b} \oplus \VV_{\Q,s} \to \VV_{\Q,s}$.
We claim that for any point $(s, b) \in (S \times B_\C)(\C)$,
\begin{equation}\label{eq:subquot-graph}
  \VV_{\Q,s} \text{ is a subquotient of } \HH_{\Q,b} \text{ in } \MHS_\Q
\end{equation}
if and only if there exists a rational sub-MHS $L \subseteq \HH_{\Q,b} \oplus \VV_{\Q,s}$ such that $p_H|_L : L \to \HH_{\Q,b}$ is injective and $p_V|_L : L \to \VV_{\Q,s}$ is surjective.
Indeed, if $E \subseteq \HH_{\Q,b}$ is a sub-MHS and $q : E \twoheadrightarrow \VV_{\Q,s}$ is a surjective morphism of MHS, then its graph $L = \{(e, q(e)) : e \in E\}$ satisfies both properties; conversely, given such a sub-MHS $L$, strictness in the abelian category $\MHS_\Q$~\cite{Del71,Del74} implies that $E := p_H(L) \subseteq \HH_{\Q,b}$ is a sub-MHS isomorphic to $L$ via $p_H|_L$, so $p_V \circ (p_H|_L)^{-1} : E \twoheadrightarrow \VV_{\Q,s}$ realizes $\VV_{\Q,s}$ as a subquotient of $\HH_{\Q,b}$.

Next, let $L \subseteq \WW_{\Q,(s,b)}$ be a $\Q$-vector subspace of dimension $l$ ($\rk \VV \le l \le \rk \HH$).
We observe that $L$ is a sub-MHS of $\WW_{\Q,(s,b)}$ if and only if its determinant line $\det L = \bigwedge^l L \subseteq \bigwedge^l \WW_{\Q,(s,b)}$ is a $1$-dimensional sub-MHS.
The ``only if'' direction is immediate.
Conversely, suppose $\det L = \Q \cdot \ell$ (with $\ell \ne 0$ decomposable) is a $1$-dimensional sub-MHS.
Every $1$-dimensional rational MHS is pure of some Hodge type $(h, h)$ ($h \in \Z$) by Hodge symmetry, so after twisting by $\Q(h)$ the vector $\ell$ becomes a nonzero Hodge class in $(\bigwedge^l \WW_{\Q,(s,b)})(h)$.
The wedge-product map
\[
  \varphi_\ell : \WW_{\Q,(s,b)} \longrightarrow \Bigl(\bigwedge^{l+1} \WW_{\Q,(s,b)}\Bigr)(h),
  \qquad w \longmapsto w \wedge \ell,
\]
is then a morphism of rational mixed Hodge structures whose kernel is precisely $L$ (as $\ell$ is nonzero and decomposable).
Hence $L = \ker(\varphi_\ell)$ is a sub-MHS of $\WW_{\Q,(s,b)}$.

Now fix integers $l \in \{\rk \VV, \dots, \rk \HH\}$, $h \in \Z$, and $H \ge 1$, and form the admissible graded-polarizable integral $\VMHS$ $\cE_{l,h} := (\bigwedge^l \WW)(h)$ on $S \times B_\C$.
By \Cref{thm:hodge-graph-deg} applied to $(S \times B_\C, \cE_{l,h})$, the marked graph $Z_{l,h,H} \subseteq \cE_{l,h,\dR}$ of integral Hodge classes $\ell$ with $q(\ell) \le H$ is a closed algebraic subvariety, finite over $S \times B_\C$.
Over any flatly marked open chart $\Omega$ of $S \times B_\C$, $Z_{l,h,H}$ is a finite union of local branches $Z_{\Omega,\ell} = \{((s,b), c(s,b)\ell) : c(s,b)\ell \in F^0\}$.
Because $c(s,b)$ is a linear isomorphism at each point $(s,b)$, distinct flat vectors $\ell_1 \ne \ell_2$ on $\Omega$ have \emph{pairwise disjoint} branches $Z_{\Omega,\ell_1} \cap Z_{\Omega,\ell_2} = \emptyset$.
Consequently, the flat vector $\ell$ (up to parallel transport in the direct-sum local system $\HH \oplus \VV$) is locally constant on $Z_{l,h,H}$.
Since parallel transport in $\HH \oplus \VV$ preserves nonvanishing of $\ell$, decomposability of $\ell$, and the ranks of $p_H|_{\ker(\varphi_\ell)}$ and $p_V|_{\ker(\varphi_\ell)}$, the subset $Z_{l,h,H}^{\mathrm{good}} \subseteq Z_{l,h,H}$ where $\ell \ne 0$ is decomposable and $L = \ker(\varphi_\ell)$ has $p_H|_L$ injective and $p_V|_L$ surjective is a union of connected components of $Z_{l,h,H}$---hence a closed algebraic subvariety of $Z_{l,h,H}$.
Since $\pi : Z_{l,h,H} \to S \times B_\C$ is finite (hence closed), the image
\[
  I_{l,h,H} := \pi\bigl(Z_{l,h,H}^{\mathrm{good}}\bigr) \subseteq S \times B_\C
\]
is a closed algebraic subset of $S \times B_\C$.
Clearing denominators on $\ell$, we conclude that $(s, b)$ satisfies~\eqref{eq:subquot-graph} if and only if $(s, b) \in \bigcup_{l,h,H} I_{l,h,H}$.

\paragraph{Step 3: Baire category, finite \'{e}tale cover, and Noetherian induction.}
By hypothesis $(*)_s$ and Steps~1--2, the projections $\pr_1(I_\beta) \subseteq S(\C)$---as $I_\beta \subseteq S \times B_{\alpha(\beta),\C}$ ranges over the countably many irreducible components of all closed incidence varieties $I_{l,h,H}$ across all countably many pairs $(B_\alpha, \HH_\alpha)$---cover all of $S(\C)$.
If every Zariski closure $\overline{\pr_1(I_\beta)}$ were a proper closed subvariety of $S$, then $S(\C)$ would be covered by countably many closed nowhere-dense sets, contradicting the Baire category theorem.
Therefore there exist some $(B_1, \HH_1)$ from our list and an irreducible closed subvariety $J \subseteq I_{l,h,H} \subseteq S \times B_{1,\C}$ whose projection $\pr_1|_J : J \to S$ is dominant.

Let $K := \C(S)$ be the function field of $S$.
The generic fiber $J_K = J \times_S \Spec K$ is a nonempty scheme of finite type over $K$, so by the Nullstellensatz it contains a closed point $\eta \in J_K$ whose residue field $\kappa(\eta)$ is a finite separable extension of $K$.
Let $S_0 \subseteq J$ be the reduced Zariski closure of $\{\eta\}$ in $J$; then $\pr_1|_{S_0} : S_0 \to S$ is dominant and generically finite.
Since $\operatorname{char} \C = 0$, there exists a nonempty Zariski-open subset $S_1 \subseteq S$ (automatically smooth and irreducible) such that, setting $S'_1 := S_0 \cap \pr_1^{-1}(S_1)$, the variety $S'_1$ is smooth and irreducible, the projection $p_1 := \pr_1|_{S'_1} : S'_1 \to S_1$ is finite \'{e}tale and surjective, and the morphism $b_1 := \pr_2|_{S'_1} : S'_1 \to B_{1,\C}$ satisfies $(p_1(x), b_1(x)) \in J(\C) \subseteq I_{l,h,H}(\C)$ for \emph{every} $x \in S'_1(\C)$.
Hence $\VV_{\Q,p_1(x)}$ is a rational mixed Hodge subquotient of $\HH_{1, b_1(x)}$ for every $x \in S'_1(\C)$.

Finally, the complement $S \setminus S_1$ is a proper closed algebraic subset of $S$ of dimension strictly smaller than $\dim S$.
Decomposing $S \setminus S_1$ into finitely many smooth irreducible locally closed strata $W$ (for each of which $\VV|_W$ remains an admissible graded-polarizable integral $\VMHS$~\cite[Theorem~3.27]{Sai90MHM} still satisfying $(*)_s$ at every point) and repeating the argument inductively on each stratum terminates after finitely many steps because dimension strictly decreases at every stage (the $0$-dimensional case being immediate by taking $S'_j = S_j = \{s\}$ and $p_j = \id$).
\end{proof}

\section{Arithmetic Mixed Period Families: Optimal Subvarieties and Polynomial Total Degree}\label{sec:arithmetic}

In this section we prove \Cref{thm:arith-poly} for a fixed arithmetic mixed period family $(B, \HH)$ over $k = \Qbar$.
We restate the theorem first, then carry out the proof in five steps:
\Cref{subsec:arith-descent} proves countability of $\cO_e(X)$ and descent of all complex $e$-optima to $k = \Qbar$ via \Cref{thm:goel-B};
\Cref{subsec:arith-setup} passes to a level-$4$ finite \'{e}tale cover and sets up the ultrapower scale $u = \max(\cB, H)$ with varying input budget $T = u^{o(1)}$;
\Cref{subsec:arith-sampling} performs quantitative sampling on $Z$ adapting~\cite[Lemmas~8.2 and~8.3]{OAI26};
\Cref{subsec:arith-dim-ineq} derives the dimension inequality $d(Y) + \dim Z \le \dim Y + d(Z)$ via \Cref{thm:oai-76}, yielding $\cB(Z) \le T^C$ and the uniform integral tensor-basis bound $H \le T^C$;
and \Cref{subsec:arith-total-deg} combines \Cref{thm:hodge-graph-deg} with an exact B\'{e}zout branching-tree bound to establish $\sum_{Z \in \cO_e(X)} \deg(\overline{Z}) \le T^C$ and descends back to $B$.

\thmarithpoly*

Throughout this section we fix the $k$-defined locally closed projective embedding $B \hookrightarrow \PP^N_k$ and finite affine cover over $k$, and we adjoin a separate trivial Tate summand $\Q(1)$ to $\HH$ (which preserves $d(\cdot)$ and hence $\cO_e(X)$ by \Cref{lem:tate-adjunction}).
Recall that $(B, \HH)$ is allowed to include fixed smooth quasi-projective $k$-parameter factors carrying the trivial variation and finite direct sums of pullbacks along projections; such products remain fixed path-geometric systems with the unit anchor on a point~\cite[Definitions~6.4--6.7 and Proposition~10.1]{OAI26}.

\subsection{Countability and Descent to \texorpdfstring{$\overline{\mathbb{Q}}$}{Qbar}}\label{subsec:arith-descent}

Let $X \subseteq B_\C$ be a locally closed subset defined over $k = \Qbar$.

\paragraph{Countability of $\cO_e(X)$.}
Let $\mathbb{T}_1, \dots, \mathbb{T}_K$ be the fixed finite list of tensor constructions of \Cref{thm:oai-flag} (with $\Q(1)$ adjoined) detecting generic Mumford--Tate groups of $\HH$ as pointwise stabilizers.
Form the single fixed admissible graded-polarizable integral $\VMHS$
\begin{equation}\label{eq:detect-bundle}
  \cE := \bigoplus_{j=1}^K \mathbb{T}_j^{\oplus \rk(\mathbb{T}_j)}
\end{equation}
on $B$, reserving $\rk(\mathbb{T}_j)$ vector slots for each $\mathbb{T}_j$.
Given any $Z \in \cO_e(X)$, pick a very general smooth point $z \in Z^\sm(\C)$ (where $G_z = G_Z$) and a flat marking at $z$.
Choosing an integral lattice $\Q$-basis for the generic rational Hodge space in each $\mathbb{T}_{j,z}$ and padding unused slots with zero produces a single integral Hodge class $v \in W_0 \cE_{\Z,z} \cap F^0 \cE_{\C,z}$ whose pointwise stabilizer is precisely $G_z = G_Z$.

Pick an integer $H \ge \max(1, q(v))$, and let $Z_H \subseteq \cE_\dR$ be the marked algebraic graph of \Cref{thm:hodge-graph-deg}, which is finite over $B_\C$ via $\pi : Z_H \to B_\C$.
Set $Z_H|_X := \pi^{-1}(X) \subseteq Z_H$.
Because $v$ remains an integral Hodge class of constant norm $q(v) \le H$ on a small smooth neighborhood of $z$ in $Z^\sm$, the map $b \mapsto (b, c(b)v)$ defines a lifted analytic germ of $Z$ inside $Z_H|_X$ through $(z, c(z)v)$.
Let $J$ be an irreducible component of $Z_H|_X$ containing this germ.
Since $\pi : Z_H|_X \to X$ is finite, $W := \pi(J)$ is an irreducible relatively closed subvariety of $X$ containing $Z$.

To compare $d(W)$ with $d(Z)$---including when $z$ may lie in $\Sing(W)$---choose a resolution of singularities $\rho : \widetilde{J} \to J$, so that $\tau := \pi \circ \rho : \widetilde{J} \to W$ is proper, surjective, and generically finite (hence dominant).
Pick a lift $\tilde{z} \in \widetilde{J}(\C)$ with $\rho(\tilde{z}) = (z, c(z)v)$.
Because the local flat branches of $Z_H$ over any marked chart of $B_\C$ are pairwise disjoint, the tautological section of $\tau^*\cE$ on the smooth connected variety $\widetilde{J}$ is globally flat and Hodge, with value $v$ at $\tilde{z}$ in the pulled-back marking.
Hence the generic Mumford--Tate group $G_{\widetilde{J}}$ fixes $v$, giving $G_{\widetilde{J}} \subseteq \Stab(v) = G_z = G_Z$.
On the other hand, \Cref{thm:oai-flag}(2) gives $G_Z = G_z = G_{\tilde{z}} \subseteq G_{\widetilde{J}} = G_W$.
Thus $G_W = G_Z$ and $d(W) = d(Z)$.
If $Z \subsetneq W$, then $\dim W > \dim Z$, giving $e(W) = d(Z) - \dim W < d(Z) - \dim Z = e(Z)$, contradicting $e$-optimality of $Z$ in $X$.
Therefore $W = Z = \pi(J)$.
As each $Z_H|_X$ has finitely many irreducible components, varying $H \in \Z_{\ge 1}$ shows that $\cO_e(X)$ is at most countable.

\paragraph{Descent to $k = \Qbar$.}
Let $\alpha \in \Aut(\C/k)$.
Because $B$ and the smooth affine families $\cA_\nu \to B$ (with their compactifications, boundaries, and twists) are defined over a common number field $K_0 \subset k$, for every point $b \in B(\C)$ the coordinates of $b$ in a $k$-affine chart of $B$ generate a finitely generated subfield $K \subset \C$ over $K_0$ (hence over $\Q$), and the fiber
\[
  M_b := \bigoplus_{\nu=1}^M H^{m_\nu}(\cA_{\nu,b})(a_\nu)
\]
is a rational mixed Nori motive in $\MM(K)$ whose Betti realization is $\HH_b$ and whose algebraic de Rham realization is $\cH_{\dR,b} = H_\dR(M_b) \otimes_K \C$.
Because $\alpha$ fixes $K_0$, base change by $\alpha$ sends $\cA_{\nu,b}$ to $\cA_{\nu,\alpha(b)}$, sends $(\cH_{\dR,b}, F^\bullet \cH_{\dR,b})$ to $(\cH_{\dR,\alpha(b)}, F^\bullet \cH_{\dR,\alpha(b)})$, and by \Cref{thm:goel-B} (applied to $\alpha$ and $\alpha^{-1}$) maps the $\Q$-vector space of de Rham images of rational Hodge classes in every tensor construction on $M_b \oplus \Q(1)$ bijectively onto the corresponding space for $M_{\alpha(b)} \oplus \Q(1)$.
Consequently, $\alpha$-base change sends the complexified de Rham Mumford--Tate group $G_{b,\dR} = c(b) G_{b,\C} c(b)^{-1}$ to $G_{\alpha(b),\dR}$, and sends the orbit $G_{b,\dR} \cdot F^\bullet \cH_{\dR,b}$ isomorphically (twisted by $\alpha$) onto $G_{\alpha(b),\dR} \cdot F^\bullet \cH_{\dR,\alpha(b)}$.
Therefore $d(\{\alpha(b)\}) = d(\{b\})$ for every $b \in B(\C)$.

By the maximum formula~\eqref{eq:d-max}, $d(\alpha(Z)) = d(Z)$ for every irreducible locally closed $Z \subseteq B_\C$.
Since $X$ is defined over $k$, $\alpha$ preserves $X$ and dimensions, and therefore permutes the countable set $\cO_e(X)$.
For each $Z \in \cO_e(X)$, the normalized projective Chow point $\Ch(\overline{Z})$ therefore has at most countably many conjugates under $\Aut(\C/k)$, which forces every coordinate of $\Ch(\overline{Z})$ to lie in $k$ (otherwise extending a transcendental coordinate to a transcendence basis of $\C/k$ would yield uncountably many conjugates).
Hence $\overline{Z}$ and $Z = \overline{Z} \cap X$ are defined over $k$.

\subsection{Level Reduction and Ultrapower Setup}\label{subsec:arith-setup}

Pass first to a fixed connected finite \'{e}tale cover $\nu : B' \to B$ defined over $k$ trivializing $\HH_\Z / 4\HH_\Z$~\cite[\S6.1 and Lemma~6.3]{OAI26}; we will descend the bounds from $B'$ back to $B$ in \Cref{subsec:arith-total-deg}.
Note that pulling back a locally closed set $X \subseteq B_\C$ of arithmetic budget $T$ along the fixed $k$-morphism $\nu$ produces a locally closed set $X' = \nu^{-1}(X) \subseteq B'_\C$ of arithmetic budget at most $O_{B,B'}(T)$.
We work on $B'$ through \Cref{subsec:arith-dim-ineq}, with fixed finite $\Ralg$-semialgebraic open sector charts $\{O_\gamma\}$ (each admitting a slightly larger open sector $\widetilde{O}_\gamma$ on which the flat marking continues) and algebraic frames of Deligne's canonical extension~\cite{Del70} as in~\cite[\S6.2]{OAI26}.

We first prove that there exists a constant $C_1 = C_1(B', \HH)$ such that every locally closed $X \subseteq B'_\C$ of arithmetic budget $T \ge 2$ and every $Z \in \cO_e(X)$ satisfy $\cB(Z) \le T^{C_1}$.
Suppose for the sake of contradiction that no such $C_1$ exists.
Then for every integer $j \ge 1$ there exist $T_j \ge 2$, a locally closed $X_j \subseteq B'_\C$ of budget $T_j$, and $Z_j \in \cO_e(X_j)$ such that $\cB_j := \cB(Z_j) > T_j^j$.
Passing to a subsequence, we may assume that $s := \dim Z_j$ is constant.

For each $j$, $Z_j$ is defined over $k$ by \Cref{subsec:arith-descent}.
We choose a smooth algebraic point $b_j \in Z_j^\sm(k)$ and local \'{e}tale coordinates of complexity $\cB_j^{O(1)}$ as follows.
Let $f_1, \dots, f_m$ ($m \le T_j$) be the polynomials appearing in the budget-$T_j$ Boolean description of $X_j$, and let $I_j := \{i : f_i|_{\overline{Z}_j} \not\equiv 0\}$.
Every point of the nonempty Zariski-open subset
\[
  U_j := (\overline{Z}_j \cap B'_\C) \setminus \bigcup_{i \in I_j} \{f_i = 0\}
\]
has the exact same zero/nonzero pattern on $(f_1, \dots, f_m)$ as the generic point of $Z_j \subseteq X_j$, so $U_j \subseteq \overline{Z}_j \cap X_j = Z_j$.
If $s = 0$, then $Z_j = \{b_j\}$ is already a single $k$-point in $U_j \cap Z_j^\sm(k)$ of degree and logarithmic height at most $\cB_j$.
If $s \ge 1$, working in a fixed $k$-affine chart of $B'$ meeting $Z_j$, choose $s$ independent coordinates $t = (t_1, \dots, t_s)$ on $\overline{Z}_j$; by fixed-dimension arithmetic elimination~\cite[Lemma~7.2(ii)--(iii) and~\S8.1]{OAI26}, the projection equations for the remaining coordinates together with $t$, their leading coefficients, and their discriminants have degrees, common number-field degree, and logarithmic heights at most $\cB_j^{O(1)}$.
For each $i \in I_j$, the projection of $\{f_i = 0\} \cap \overline{Z}_j$ to $t$-space lies in a proper hypersurface of degree at most $\deg(\overline{Z}_j)\deg(f_i) \le \cB_j T_j \le \cB_j^2$; the discriminant, leading-coefficient, and chart-boundary loci similarly project to hypersurfaces of total degree $\cB_j^{O(1)}$.
Since $|I_j| \le T_j \le \cB_j$, the union of all these bad hypersurfaces in $t$-space has total degree $\cB_j^{O(1)}$, so a point $t^{(0)}$ in an integer grid $\{0, 1, \dots, M_{\mathrm{grid}}\}^s$ of side $M_{\mathrm{grid}} = \cB_j^{O(1)}$ avoids them all.
Choosing a lift $b_j \in \overline{Z}_j$ of $t^{(0)}$ (which satisfies the finite \'{e}tale fiber equations) yields a smooth point $b_j \in U_j \cap \overline{Z}_j^\sm \subseteq Z_j^\sm(k)$ whose degree and logarithmic height are $\cB_j^{O(1)}$.

Passing to a further subsequence, all $b_j$ lie in a single fixed open sector chart $O_\gamma$.
In the flat marking of $O_\gamma$ at $b_j$, let $H_j \ge 2$ be the least integer bounding the absolute values of the entries of an integral lattice $\Q$-basis for the generic rational Hodge spaces of $Z_j$ across the finite list of tensor constructions of \Cref{thm:oai-flag}.
Now pass to the countably saturated non-principal ultrapower $\mathbf{U}$ (dropping the index $j$ from internal objects), and set
\[
  u := \max(\cB, H).
\]
Since $\cB_j > T_j^j \ge 2^j$, $u$ is a positive infinite real and $T = u^{o(1)}$.
In particular, the entire arithmetic description of $X$ is \emph{low} at scale $u$, and the minimal integral detecting basis of $G_Z$ at $b$ has entries bounded by $H \le u$ (hence logarithmic height at most $\log u = u^{o(1)}$), so this basis is also \emph{low} at scale $u$.

\subsection{Quantitative Sampling with Varying Input Budget}\label{subsec:arith-sampling}

We now construct a holomorphic parametrization on $Z$ and a sampled point $p = (x, c(x))$ satisfying the analogues of~\cite[Lemmas~8.2 and~8.3]{OAI26}, verifying that the varying low input $X$ causes no obstruction.

\begin{lemma}[Sampling on $Z$]\label{lem:arith-sampling}
There exist standard constants $\kappa_1 > \kappa_0 > 0$ and a holomorphic parametrization $x = x(z)$ of an open piece of $Z^\sm \cap O_\gamma$ on the polydisk $\{z \in \C^s : |z_j| < 2\}$ (obtained by translating and rescaling $t$ with scale and inverse scale bounded by $\exp(u^{\kappa_0})$) such that, writing $p(z) := (x(z), c(x(z)))$ (including all required matrix and boundary inverses):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item All affine coordinates of $p(z)$ and their first two partial derivatives on $\{|z_j| < 2\}$ have modulus at most $\exp(u^{\kappa_1})$.
  \item For every low polynomial $f$ in the base chart not vanishing identically on $Z$, we have $|f(x(z))| \ge \exp(-u^{\kappa_0})$ throughout $\{|z_j| < 2\}$ (and in particular $x(z) \in U \subseteq Z \subseteq X$ everywhere on $\{|z_j| < 2\}$).
  \item For any fixed standard precision exponent $g > \kappa_1$, there exists a point $z^* \in [-1/2, 1/2]^s$ such that for every low polynomial $P$ on the frame chart,
  \[
    P(p(z^*)) \text{ negligible} \implies \partial_{z_j}(P \circ p)(z^*) \text{ negligible for all } 1 \le j \le s.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
We verify each of the three steps, following~\cite[Lemmas~8.2 and~8.3]{OAI26}.
\begin{enumerate}[label=\emph{Step \arabic*.},leftmargin=*,align=left]
  \item \emph{Implicit parametrization and comparison bounds.}
  Since $b \in Z^\sm$ has degree and logarithmic height at most $u^{O(1)}$, the product formula bounds the inverses of all nonzero Jacobian minors, denominators, boundary coordinates of the compactification chart, and the squared Euclidean distance from $b$ to $\partial O_\gamma$ (a positive real algebraic number of degree and height $u^{O(1)}$ by fixed-dimension real elimination) by $\exp(u^{O(1)})$.
  On a unit ball around $b$, the implicit polynomials defining $Z$ and their first two derivatives are bounded by $\exp(u^{O(1)})$.
  By the quantitative implicit function theorem (contraction after inverting the frozen Jacobian block), there is a holomorphic sheet $x(t)$ of $Z^\sm$ staying inside $O_\gamma$ over a polydisk of radius $\exp(-u^{O(1)})$ around $t(b)$, with affine coordinates and derivatives bounded by $\exp(u^{O(1)})$.
  By the regularized period formula~\cite[(6.1) and Lemma~10.3]{OAI26}, $C_\reg$ and $C_\reg^{-1}$ are bounded by standard constants on the fixed charts of $(B', \HH)$, and the boundary coordinates have modulus at least $\exp(-u^{O(1)})$, so $|\log z_k| \le u^{O(1)}$ and hence $c(x(t))$, $c(x(t))^{-1}$ and their derivatives are bounded by $\exp(u^{O(1)})$ on the polydisk.

  \item \emph{Simultaneous avoidance of low base polynomials.}
  Let $\cL_{\mathrm{base}}$ be the internal list of all polynomials in the base chart of degree at most $u$ whose coefficients each have absolute degree and logarithmic height at most $u$.
  In fixed ambient dimension, Mahler's measure bounds the number of such algebraic numbers by $\exp(u^{O(1)})$ and hence $\#\cL_{\mathrm{base}} \le \exp(u^{O(1)})$; every low base polynomial belongs to $\cL_{\mathrm{base}}$.
  For each $f \in \cL_{\mathrm{base}}$ not vanishing identically on $Z$, the projection of $\{f = 0\} \cap \overline{Z}$ to $t$-space lies in a proper hypersurface of degree at most $\cB u \le u^2$.
  The product of these hypersurface equations has degree at most $u^2 \exp(u^{O(1)}) = \exp(u^{O(1)})$.
  Hence a rectangular grid of equally spaced rational offsets from $t(b)$ inside our parameter polydisk, with step size $\exp(-u^{O(1)})$ and logarithmic height $u^{O(1)}$, contains a point $t^*$ avoiding all of them.
  Lifting $t^*$ along the finite fiber equations gives an algebraic point $x(t^*)$ of degree and height $u^{O(1)}$ (for $s = 0$, simply take $b$ itself).
  For every low polynomial $f$ not vanishing on $Z$, the nonzero algebraic number $f(x(t^*))$ has degree and logarithmic height $u^{O(1)}$ with a standard exponent independent of $f$ (using the common coefficient field of $f$), so the product formula gives $|f(x(t^*))| \ge \exp(-u^{C'})$.
  Using Cauchy's derivative bounds on $f \circ x$, shrinking to a sub-polydisk of radius $\exp(-u^{C''})$ around $t^*$, and rescaling to $\{|z_j| < 2\}$ establishes~(1) and~(2) for suitable $\kappa_0 > 0$.
  In particular, since $x(z) \in O_\gamma \subseteq B'_\C$ and each $f_i$ ($i \in I$) from the description of $X$ is low and nonzero on $Z$, we have $f_i(x(z)) \ne 0$ and thus $x(z) \in U \subseteq Z \subseteq X$ on $\{|z_j| < 2\}$.

  \item \emph{Derivative exclusion.}
  Form the analogous enlarged internal list $\cL_{\mathrm{frame}}$ of polynomials $P$ in the frame coordinates of degree, coefficient degree, and coefficient height at most $u$; again $\#\cL_{\mathrm{frame}} \le \exp(u^{\kappa_1})$ after choosing $\kappa_1 > \kappa_0$ large enough to dominate the list-length exponent and the $\exp(u^{\kappa_1})$ bound on $f = P \circ p$ and its first two derivatives on $[-1/2, 1/2]^s$.
  Fix any standard $g > \kappa_1$.
  For each standard rational $r > g$, set $\tau := \exp(-u^r)$ and consider the bad set
  \[
    E_{P,j,r} := \bigl\{z \in [-1/2, 1/2]^s : |f(z)| < \tau \text{ and } |\partial_{z_j} f(z)| > \tau^{1/8}\bigr\}.
  \]
  Partition each unit line segment parallel to the $j$-th real axis into at most $2 \tau^{-1/4}$ subintervals of length at most $\tau^{1/4}$.
  On any subinterval containing a point $z_0 \in E_{P,j,r}$, project $f$ orthogonally onto the real direction of $\partial_{z_j} f(z_0)$; because $\tau^{1/4} \exp(u^{\kappa_1}) < \tau^{1/8} / 2$ (as $r > g > \kappa_1$), the real derivative of this projection stays strictly above $\tau^{1/8}/2$ throughout the subinterval, so the portion where $|f| < \tau$ has length at most $4 \tau / \tau^{1/8} = 4 \tau^{7/8}$.
  Summing over the subintervals and integrating over the remaining $s - 1$ real coordinates by Fubini gives $\operatorname{vol}(E_{P,j,r}) \le 8 \tau^{5/8}$.
  Summing over all $P \in \cL_{\mathrm{frame}}$ and $1 \le j \le s$, the total excluded volume is at most $8 s \exp(u^{\kappa_1}) \exp(-\frac{5}{8} u^r)$, which is infinitesimal.
  By countable saturation of $\mathbf{U}$, there exists a point $z^* \in [-1/2, 1/2]^s$ outside $E_{P,j,r}$ for every $P \in \cL_{\mathrm{frame}}$, every $j$, and every standard rational $r > g$.
  If $P$ is low and $P(p(z^*))$ is negligible, then $|P(p(z^*))| < \exp(-u^r)$ for some standard rational $r > g$; hence $|\partial_{z_j}(P \circ p)(z^*)| \le \exp(-\frac{1}{8} u^r) < \exp(-u^{r'})$ for any standard $r' \in (g, r)$, which is negligible (and by holomorphy agrees with the complex derivative). \qedhere
\end{enumerate}
\end{proof}

\subsection{The Dimension Inequality and Individual Bounds}\label{subsec:arith-dim-ineq}

Fix $g > \kappa_1$ and let $p := p(z^*) = (x, c(x))$ be the point produced by \Cref{lem:arith-sampling}.
By \Cref{lem:arith-sampling}(2), any low base polynomial taking a negligible value at $x$ has modulus $< \exp(-u^{\kappa_0})$ at $x$ and must therefore vanish identically on $Z$; in particular, $x$ has \emph{gap}, and its exact low locus $L$ in the affine base chart contains $Z$ in that chart.

Apply \Cref{thm:oai-76}(ii) to the moderate graph tuple $p = (x, c(x))$ at precision exponent $g$.
Let $A$ be the residue low locus of $p$ in the frame chart; then the residue low locus of $x$ in the base chart is $L$, and there exists a representative $q = (y, c(y))$ of the residue of $p$ with gap on the comparison graph such that $A$ is the exact low locus of $q$, $L$ is the exact low locus of $y$, and
\begin{equation}\label{eq:oai-submersion}
  \Omega_q(T_q A) = \Lie(G_L)_\C.
\end{equation}
Let $\overline{L}$ be the Zariski closure of $L$ in $B'$, and define $Y := \overline{L} \cap X$.
Since $X$ is low, both $\overline{X}$ and $E := \overline{X} \setminus X$ are low closed subsets~\cite[Lemma~7.2(ii)]{OAI26}.
Because $x \in Z \subseteq X \subseteq \overline{X}$, we have $\overline{L} \subseteq \overline{X}$ and $x \notin E$, so $\overline{L} \cap E$ is a proper low closed subset of the irreducible variety $\overline{L}$.
Hence $Y = \overline{L} \setminus (\overline{L} \cap E)$ is a nonempty Zariski-open subset of $\overline{L}$: it is irreducible, relatively closed in $X$, low, contains $Z$, satisfies $\dim Y = \dim L$, and shares a dense open subset with $L$, so $G_Y = G_L$ and $d(Y) = d(L)$.
Moreover, $y$ is low-generic on $L$ and hence avoids $L \cap E$, so $y \in Y$.

Consider the algebraic morphism on the frame chart
\[
  \varpi(x', \sigma) := \bigl(x',\ \sigma^{-1} F_\dR(x')\bigr) \in B' \times \Flag(V_\C).
\]

\paragraph{Upper bound on $\dim \overline{\varpi(A)}$.}
Because $G_Z$ is cut out by the low detecting vectors from \Cref{subsec:arith-setup}, its defining equations and Lie algebra equations are low.
Let $\cF_Z \subseteq \Flag(V_\C)$ be the union of all $G_{Z,\C}$-orbits of dimension at most $d(Z)$ of flags induced by cocharacters $\mu : \Gm \to G_{Z,\C}$ with the prescribed Hodge indices.
By \Cref{thm:oai-flag}(1), $\cF_Z$ is a finite union of orbits, so its Zariski closure $\overline{\cF}_Z$ has $\dim \overline{\cF}_Z \le d(Z)$.
Furthermore, $\overline{\cF}_Z$ is a \emph{low} closed subset of $\Flag(V_\C)$: indeed, fixing the standard diagonal cocharacters $\mu_0$ with the prescribed Hodge indices (acting by $t^{-1}$ on the separate summand $\Q(1)$) and standard coordinate flags $F_0^\bullet$, a flag $F^\bullet$ lies in $\cF_Z$ if and only if there exists $g \in \GL(\HH_\C)$ (extended by the identity on $\Q(1)_\C$, preserving the splitting $V_\C = \HH_\C \oplus \Q(1)_\C$) such that $F^\bullet = g \cdot F_0^\bullet$, all Laurent coefficients in $t$ of the low defining equations of $G_Z$ evaluated on $g \mu_0(t) g^{-1}$ vanish, and the infinitesimal action $\Lie(G_Z)_\C \to \End(V_\C) / g \fp_0 g^{-1}$ has rank at most $d(Z)$; eliminating the bounded-dimension variable $g$ and taking Zariski closure by~\cite[Lemma~7.2(i)--(ii)]{OAI26} preserves lowness.

At the graph point $p = (x, c(x))$ with $x \in Z \cap O_\gamma$, the marked flag $c(x)^{-1} F_\dR(x)$ lies in the $G_{Z,\C}$-orbit of dimension $d(Z)$ (\Cref{thm:oai-flag}), so $\varpi(p) \in L \times \cF_Z \subseteq \overline{L} \times \overline{\cF}_Z$.
Every low defining polynomial of $\overline{\cF}_Z$, pulled back via $\varpi$, therefore vanishes at $p$; since $q \equiv p$ modulo negligible elements, it takes a negligible value at $q$, hence vanishes at $q$ by gap, and hence vanishes identically on $A$.
Thus $\varpi(A) \subseteq \overline{L} \times \overline{\cF}_Z$, giving
\begin{equation}\label{eq:piA-upper}
  \dim \overline{\varpi(A)} \le \dim \overline{L} + \dim \overline{\cF}_Z \le \dim Y + d(Z).
\end{equation}

\paragraph{Lower bound on $\rk(d\varpi_q|_{T_q A})$.}
Choose low defining equations cutting out $A$ smoothly at the low-generic point $q$, with Jacobian matrix $J_q$, and let $P_0$ denote the linear projection from the tangent space of the frame chart to $T_y B'$.
Set $M_q := \binom{J_q}{\Omega_q}$, so that $\ker(\Omega_q|_{T_q A}) = \ker M_q$.
By rank-nullity,
\[
  \dim P_0\bigl(\ker(\Omega_q|_{T_q A})\bigr) = \rk \begin{pmatrix} M_q \\ P_0 \end{pmatrix} - \rk(M_q).
\]
Every entry of $J_q, \Omega_q, P_0$ is a low rational function evaluated at the gap point $q$ (with nonzero low denominators, hence moderate units), and every nonzero minor of $M_q$ or $\binom{M_q}{P_0}$ is a nonzero low value at $q$, hence has moderate inverse by gap.
Passing to the residue field modulo negligible elements therefore preserves both $\rk(M_q)$ and $\rk\binom{M_q}{P_0}$, so $\dim P_0(\ker M_q) = \dim \overline{P}_0(\ker \overline{M}_q)$.

Consider the $s$ parameter tangent vectors $v_i := \partial_{z_i} p(z^*)$ ($1 \le i \le s$) from \Cref{lem:arith-sampling}.
Each $v_i$ is moderate by \Cref{lem:arith-sampling}(1).
For every low defining equation $P$ of $A$, $P(q) = 0$ implies $P(p)$ is negligible, so \Cref{lem:arith-sampling}(3) gives $dP_p(v_i) = \partial_{z_i}(P \circ p)(z^*)$ negligible; since $p \equiv q$ modulo negligible elements and $v_i$ is moderate, $dP_q(v_i)$ is negligible, i.e.\ $\overline{J}_q \overline{v}_i = 0$.
Similarly, along the comparison graph $\sigma = c(x(z))$ horizontality gives $\Omega_p(v_i) = 0$, so congruence $p \equiv q$ yields $\overline{\Omega}_q \overline{v}_i = 0$.
Finally, the $t$-coordinates of $P_0(v_i) = \partial_{z_i} x(z^*)$ form $\lambda I_s$ where both $\lambda$ and $\lambda^{-1}$ are bounded by $\exp(u^{\kappa_0})$ ($\kappa_0 < \kappa_1 < g$), so $\overline{\lambda} \ne 0$ and $\overline{P}_0(\overline{v}_1), \dots, \overline{P}_0(\overline{v}_s)$ are linearly independent over the residue field.
Hence
\begin{equation}\label{eq:base-ker-lb}
  \dim P_0\bigl(\ker(\Omega_q|_{T_q A})\bigr) = \dim \overline{P}_0(\ker \overline{M}_q) \ge s.
\end{equation}

Now write $F(x') := c(x')^{-1} F_\dR(x') \in \Flag(V_\C)$, so $\varpi(x', \sigma) = (x', \Psi(x', \sigma)^{-1} \cdot F(x'))$ with $\Psi(x', \sigma) = c(x')^{-1} \sigma$.
At the graph point $q = (y, c(y))$ we have $\Psi(q) = I$ and $d(\Psi^{-1})_q = -d\Psi_q = -\Omega_q$, so differentiating $\varpi$ at $q$ yields, for every $v \in T_q A$ with $\xi := P_0(v)$,
\[
  d\varpi_q(v) = \bigl(\xi,\ dF_y(\xi) - \Omega_q(v) \cdot F(y)\bigr) \in T_y B' \times T_{F(y)} \Flag(V_\C).
\]
Consider the linear map $\psi : T_y B' \times T_{F(y)} \Flag(V_\C) \to T_{F(y)} \Flag(V_\C)$ given by $\psi(\xi, \eta) := dF_y(\xi) - \eta$.
Then $(\psi \circ d\varpi_q)(v) = \Omega_q(v) \cdot F(y)$.
By~\eqref{eq:oai-submersion} and $G_L = G_Y$, the image of $\psi|_{d\varpi_q(T_q A)}$ is $\Lie(G_Y)_\C \cdot F(y) = T_{F(y)}(G_{Y,\C} \cdot F(y))$, which has dimension $d(Y)$ by \Cref{thm:oai-flag} (since $y \in Y$ lies in the continued marking).
On the other hand, for every $v \in \ker(\Omega_q|_{T_q A})$, we have $d\varpi_q(v) = (P_0(v), dF_y(P_0(v))) \in \ker(\psi|_{d\varpi_q(T_q A)})$, so the first projection maps $\ker(\psi|_{d\varpi_q(T_q A)})$ onto a subspace containing $P_0(\ker(\Omega_q|_{T_q A}))$, which has dimension at least $s$ by~\eqref{eq:base-ker-lb}.
By rank-nullity for $\psi|_{d\varpi_q(T_q A)}$,
\begin{equation}\label{eq:piA-lower}
  d(Y) + s \le \rk\bigl(d\varpi_q|_{T_q A}\bigr) \le \dim \overline{\varpi(A)},
\end{equation}
where the second inequality holds because $q$ is a smooth point of $A$ in characteristic zero.

\paragraph{Contradiction and proof of the individual bounds.}
Combining~\eqref{eq:piA-upper} and~\eqref{eq:piA-lower} gives
\[
  d(Y) + \dim Z = d(Y) + s \le \dim Y + d(Z),
  \qquad\text{so}\qquad
  e(Y) \le e(Z).
\]
Since $Z \subseteq Y \subseteq X$ with $Y$ irreducible and relatively closed in $X$, $e$-optimality of $Z$ forces $Y = Z$.
Because $Y$ is low at scale $u$,~\cite[Lemma~7.2(ii)]{OAI26} gives $\cB = \cB(Z) = \cB(Y) \le u^{o(1)}$.
Now apply \Cref{thm:oai-76}(i) to the low irreducible variety $Z$ at the smooth point $b \in Z^\sm \cap O_\gamma$: in each of the finitely many fixed tensor constructions of \Cref{thm:oai-flag}, the generic Hodge vectors have a $\Q$-basis whose rational coordinates have numerators and denominators bounded in absolute value by $u^{o(1)}$.
Clearing the bounded number of denominators in each vector yields an integral lattice $\Q$-basis with entries bounded by $u^{o(1)}$, so $H \le u^{o(1)}$.
Thus $u = \max(\cB, H) \le u^{o(1)}$, contradicting that $u$ is infinite.
This proves $\cB(Z) \le T^{C_1}$ for all $Z \in \cO_e(X)$ on $B'$.

Next we prove the uniform integral tensor-basis bound $H \le T^{C_2}$ across all fixed sector charts $\{O_\gamma\}$ on $B'$.
If no such $C_2$ exists, pick counterexamples $(T_j, X_j, Z_j, b_j)$ with $b_j \in Z_j^\sm \cap O_\gamma$ (for one fixed $\gamma$ after passing to a subsequence) whose minimal integral basis bound satisfies $H_j > T_j^j$.
In the ultrapower $\mathbf{U}$ at scale $u := [H_j]$, we have $T = u^{o(1)}$, and by the bound $\cB(Z) \le T^{C_1}$ just proved, $Z$ is already low at scale $u$.
Applying \Cref{thm:oai-76}(i) directly to $Z$ at $b \in Z^\sm \cap O_\gamma$ produces an integral lattice $\Q$-basis with entries bounded by $u^{o(1)}$, contradicting $H = u$.
Moreover, once a $\Q$-basis of integral generic Hodge vectors has entries bounded by $T^{C_2}$ at one smooth point $b \in Z^\sm \cap O_\gamma$, each basis vector $v$ has weight-$0$ polarization norm $q(v) = O(T^{2C_2})$.
Analytic continuation along $Z^\sm$ preserves both integrality and the flat polarization $Q$, hence preserves $q(v) = O(T^{2C_2})$; \Cref{thm:hodge-graph-deg}(1) therefore yields an $O(T^{2C_2})$ coordinate bound in every predetermined open semialgebraic sector chart covering $B'(\C)$.

\subsection{Polynomial Total Degree and Descent to the Original Base}\label{subsec:arith-total-deg}

Still working on the level cover $B'$, let $\cE$ be the single fixed detecting variation~\eqref{eq:detect-bundle}.
By \Cref{subsec:arith-dim-ineq}, for every $Z \in \cO_e(X)$ the padded integral detecting vector $v \in W_0 \cE_{\Z,b} \cap F^0 \cE_{\C,b}$ has $\|v\|_\infty \le T^{C_2}$ and hence $q(v) \le C_3 T^{2C_2} =: H_0$.
By \Cref{subsec:arith-descent}, every $Z \in \cO_e(X)$ equals $\pi(J)$ for some irreducible component $J$ of $Z_{H_0}|_X = Z_{H_0} \cap \pi^{-1}(X)$.

Embed $\cE_\dR \hookrightarrow \PP^N \times \PP^{M_0} \hookrightarrow \PP^{(N+1)(M_0+1)-1}$ via the Segre embedding (extending the fixed embedding $B' \hookrightarrow \PP^N$ so that $\pi : \cE_\dR \to B'$ is the first coordinate projection).
By \Cref{thm:hodge-graph-deg}(2), the total Segre degree of $Z_{H_0}$ satisfies
\[
  \sum_{W_0 \in \Irr(Z_{H_0})} \deg_\Seg(\overline{W}_0) = O\bigl((1 + H_0)^{\rk W_0 \cE}\bigr) = T^{O(1)}.
\]
Homogenizing the defining polynomials of $X$ on $\PP^N$ (together with the $O(1)$ fixed chart-boundary forms if $X$ is presented on the fixed finite affine cover), we obtain a list of homogeneous polynomials $f_1, \dots, f_m$ on $\PP^N$ of degrees $d_r \le \tilde{T} := c_B T$ with $m \le c_B T$ (where $c_B$ depends only on the fixed embedding and affine cover of $B'$) whose zero/nonzero patterns determine membership in $X$.

For any irreducible locally closed piece $W_0 \subseteq \PP^N \times \PP^{M_0}$ of dimension $d$, we partition $W_0$ inductively by testing $f_1 \circ \pi, \dots, f_m \circ \pi$ one by one:
\begin{itemize}
  \item At step $r \in \{1, \dots, m\}$, for each current irreducible locally closed piece $V \subseteq \PP^N \times \PP^{M_0}$: if $f_r \circ \pi \equiv 0$ on $V$ or $f_r \circ \pi$ is nowhere zero on $V$, keep $V$ unchanged; otherwise split $V$ into the open child $V \setminus \{f_r \circ \pi = 0\}$ (still irreducible, same dimension and closure degree $\deg_\Seg(\overline{V})$) and the closed children $V_1, \dots, V_\ell \in \Irr(V \cap \{f_r \circ \pi = 0\})$.
  By Krull's principal ideal theorem, every $V_i$ has dimension exactly $\dim V - 1$.
  Choose a homogeneous coordinate $y_{j_0}$ of $\PP^{M_0}$ not vanishing identically on $\overline{V}$.
  In the Segre coordinates $z_{a,b} = x_a y_b$, the polynomial $F_{r,j_0}(z) := f_r(z_{0,j_0}, \dots, z_{N,j_0}) = y_{j_0}^{d_r} f_r(x)$ is a genuine homogeneous form of degree $d_r \le \tilde{T}$ on $\PP^{(N+1)(M_0+1)-1}$ not vanishing identically on $\overline{V}$.
  Because $\dim \overline{V}_i = \dim \overline{V} - 1$ and $\overline{V}_i \subseteq \overline{V} \cap \{F_{r,j_0} = 0\}$, each $\overline{V}_i$ is an irreducible component of $\overline{V} \cap \{F_{r,j_0} = 0\}$, so Fulton's refined B\'{e}zout inequality~\cite[Example~8.4.6]{Ful98} gives $\sum_{i=1}^\ell \deg_\Seg(\overline{V}_i) \le \tilde{T} \deg_\Seg(\overline{V})$.
\end{itemize}
Let $S(m, d)$ denote the worst-case ratio $\bigl(\sum_{\text{leaves } U} \deg_\Seg(\overline{U})\bigr)/\deg_\Seg(\overline{W}_0)$ after $m$ steps starting from dimension $d$.
Then $S(0, d) = 1$, $S(m, 0) = 1$ (no split occurs on a point), and for $m, d \ge 1$,
\[
  S(m, d) \le S(m - 1, d) + \tilde{T}\, S(m - 1, d - 1).
\]
By induction on $m + d$ via Pascal's identity (noting $c_B \ge 1$ and $T \ge 2$),
\[
  S(m, d) \le \sum_{i=0}^d \binom{m}{i} \tilde{T}^i \le (d + 1) \bigl((1 + m) \tilde{T}\bigr)^d = T^{O(1)}.
\]
On every leaf $U$ of this tree, each $f_1 \circ \pi, \dots, f_m \circ \pi$ is either identically zero or nowhere zero, so either $U \subseteq \pi^{-1}(X)$ or $U \cap \pi^{-1}(X) = \emptyset$.
Hence $W_0 \cap \pi^{-1}(X)$ is the finite union of the leaves $U \subseteq \pi^{-1}(X)$, and every irreducible component $J$ of $Z_{H_0}|_X$ satisfies $\overline{J} = \overline{U}$ for some leaf $U$ of some component $W_0 \in \Irr(Z_{H_0})$.
Therefore
\[
  \sum_{J \in \Irr(Z_{H_0}|_X)} \deg_\Seg(\overline{J})
  \le \biggl(\sum_{W_0 \in \Irr(Z_{H_0})} \deg_\Seg(\overline{W}_0)\biggr) \cdot \sum_{i=0}^{\dim \cE_\dR} \binom{m}{i} \tilde{T}^i
  = T^{O(1)}.
\]
Under the first coordinate projection $\pr_1 : \PP^N \times \PP^{M_0} \to \PP^N$, the multidegree expansion of $(H_1 + H_2)^{\dim J}$ has nonnegative integer terms including $\deg_{\PP^N}(\overline{\pi(J)}) \cdot \deg(\text{general fiber}) \ge \deg_{\PP^N}(\overline{\pi(J)})$, so $\deg_{\PP^N}(\overline{\pi(J)}) \le \deg_\Seg(\overline{J})$.
Since every $Z \in \cO_e(X)$ equals $\pi(J)$ for some $J \in \Irr(Z_{H_0}|_X)$, summing over $J$ yields $\sum_{Z \in \cO_e(X)} \deg(\overline{Z}) \le T^C$ on $B'$.

\paragraph{Descent from the level cover $\nu : B' \to B$.}
Finally, let $X \subseteq B_\C$ have arithmetic budget $T \ge 2$, and set $X' := \nu^{-1}(X) \subseteq B'_\C$ (which has budget $O(T)$).
For any $Z \in \cO_e(X)$, let $Z'$ be an irreducible component of $\nu^{-1}(Z)$.
Since $\nu : B' \to B$ is finite \'{e}tale, $\nu|_{Z'} : Z' \to Z$ is finite and dominant, with $\dim Z' = \dim Z$ and $d(Z') = d(Z)$.
Moreover, $Z' \in \cO_e(X')$: if $Z' \subsetneq W' \subseteq X'$ is an irreducible relatively closed strict enlargement, then $W := \nu(W')$ is irreducible and relatively closed in $X$ (as $\nu$ is finite, hence closed) with $\dim W = \dim W' > \dim Z$ and $d(W) = d(W')$, so $e(W') = e(W) > e(Z) = e(Z')$.
Applying the theorem on $B'$ to $X'$ gives:
\begin{itemize}
  \item $\cB(Z') \le T^{C'}$, hence $\cB(Z) \le \cB(Z')^{O(1)} \le T^C$ because $Z = \nu(Z')$ is the image of $Z'$ under a fixed finite $k$-morphism (\cite[Lemma~7.2(ii)]{OAI26});
  \item distinct $Z \in \cO_e(X)$ have distinct lifts $Z' \in \cO_e(X')$, and $\deg(\overline{Z}) \le C_\nu \deg(\overline{Z'})$, whence
  \[
    \sum_{Z \in \cO_e(X)} \deg(\overline{Z}) \le C_\nu \sum_{Z' \in \cO_e(X')} \deg(\overline{Z'}) \le T^C;
  \]
  \item at a very general smooth point $z' \in Z'$ over $z = \nu(z') \in Z$, dominant pullback $\nu^*$ identifies the generic Hodge spaces, so the integral $\Q$-basis upstairs gives an integral $\Q$-basis at $z$ with $q(v) \le O(T^{2C'})$; parallel transport along $Z^\sm$ preserves $q(v)$, and \Cref{thm:hodge-graph-deg}(1) gives the $O(T^{2C'})$ coordinate bound in every predetermined open semialgebraic sector chart on $B(\C)$.
\end{itemize}
This completes the proof of \Cref{thm:arith-poly}. \qed

\section{From Arithmetic Families to Complex Geometric Variations}\label{sec:complex-bound}

In this section we pass from fixed $\Qbar$-defined inputs on arithmetic parent families (\Cref{thm:arith-poly}) to arbitrary complex locally closed subvarieties $X \subseteq S$ of a geometric variation $(S, \VV)$, proving the uniform complex total-degree bound in Part~(1) of \Cref{thm:main}.
In \Cref{subsec:common-section}, we adapt the common-section incidence argument of~\cite[Lemma~3.2]{OAI26} and~\cite[Lemma~3.1]{Goe26Pure} to the mixed setting and combine it with a universal $\Qbar$-family of degree-$\le D$ subvarieties to obtain uniform complex degree bounds on any fixed arithmetic parent family $(B, \HH)$.
In \Cref{subsec:transfer-strat}, we combine this with the finite stratification of \Cref{thm:finite-stratification} and a pointwise subquotient transfer of $e$-optimality to establish \Cref{thm:complex-degree-bound}.

\subsection{Common-Section Incidence Bound and Complex Coefficients}\label{subsec:common-section}

Let $(B, \HH)$ be a fixed arithmetic mixed period family over $k = \Qbar$ as in \Cref{thm:arith-poly}, with a fixed locally closed $k$-embedding $B \hookrightarrow \PP^{N_B}_k$.
Recall from \Cref{thm:oai-flag}(3) that for any product $P \times B_\C^m$ (equipped with the trivial variation on $P$ and the direct sum $\HH^{\boxplus m} = \bigoplus_{j=1}^m \pr_j^* \HH$), if $A \subseteq A'$ are irreducible constructible subsets of $P \times B_\C^m$ and $\pi$ forgets any subset of factors, then
\begin{equation}\label{eq:proj-submod}
  0 \le d(A) - d(\pi(A)) \le d(A') - d(\pi(A')).
\end{equation}
Indeed, since $A \to \pi(A)$ and $A' \to \pi(A')$ are dominant, \Cref{thm:oai-flag}(2) identifies $d(\pi(A))$ and $d(\pi(A'))$ with $d_A$ and $d_{A'}$ of the pulled-back kept summands, so~\eqref{eq:proj-submod} is a direct instance of~\eqref{eq:submod}.

Let $P$ be a $t$-dimensional complex quasi-projective variety (embedded in $\PP^{N_P}_\C$ and carrying the trivial variation), and let $Y \subseteq P \times B_\C$ be a relatively closed algebraic subset.
Set $m := t + 1$, and for $0 \le i \le m$ define the $i$-fold fiber power
\[
  R_i := \bigl\{(p, x_1, \dots, x_i) \in P \times B_\C^i : (p, x_j) \in Y \text{ for all } 1 \le j \le i\bigr\},
  \qquad R_0 := P,
\]
equipped with the variation $\HH^{\boxplus i}$ and with degrees measured in the Segre embedding of $\PP^{N_P} \times (\PP^{N_B})^i$.
For each $p \in P(\C)$, denote the fiber by $Y_p := \{x \in B_\C : (p, x) \in Y\} \subseteq B_\C$.

\begin{proposition}[Common-section inequality]\label{prop:common-section}
With the notation above ($m = \dim P + 1$), for every $p \in P(\C)$,
\begin{equation}\label{eq:common-section}
  \Sigma(Y_p) \le \Sigma(R_m).
\end{equation}
\end{proposition}

\begin{proof}
We may assume $\Sigma(R_m) < \infty$ (otherwise~\eqref{eq:common-section} is trivial); since every projective degree is a positive integer, $\cO_e(R_m)$ is finite.
For each $T \in \cO_e(R_m)$ and $0 \le i \le m$, let $T_i$ be the relative closure in $R_i$ of the projection $\pi_i(T) \subseteq R_i$.
For any $1 \le i \le m$ and any $z = (p, x_1, \dots, x_{i-1}) \in R_{i-1}$, define the slice
\[
  T_i(z) := \bigl\{x \in B_\C : (z, x) \in T_i\bigr\} \subseteq Y_p.
\]

We first verify that for every $T \in \cO_e(R_m)$, every $1 \le i \le m$, and every $z \in R_{i-1}$,
\begin{equation}\label{eq:slice-deg}
  \sum_{W \in \Irr(T_i(z))} \deg_{\PP^{N_B}}(\overline{W}) \le \deg_\Seg(\overline{T}).
\end{equation}
Indeed, projective projection sends $\overline{T} \subseteq \PP^{N_P} \times (\PP^{N_B})^m$ onto $\overline{T}_i \subseteq \PP^{N_P} \times (\PP^{N_B})^i$, and expanding $(H_P + H_1 + \dots + H_m)^{\dim T}$ in $H^*(\PP^{N_P} \times (\PP^{N_B})^m, \Z)$ gives $\deg_\Seg(\overline{T}_i) \le \deg_\Seg(\overline{T})$ by nonnegativity of multidegrees.
Next, in the Segre embedding of $\PP^{N_P} \times (\PP^{N_B})^i$, the slice $\{z\} \times \PP^{N_B}$ is a linear subspace (on which the Segre hyperplane class restricts to the hyperplane class of $\PP^{N_B}$).
Cutting $\overline{T}_i$ sequentially by hyperplanes defining $\{z\} \times \PP^{N_B}$ and applying Fulton's refined B\'{e}zout inequality~\cite[Example~8.4.6]{Ful98} (each hyperplane either contains a component---leaving its degree unchanged---or cuts it into components whose degrees sum to at most the original degree) shows that the sum of degrees of all irreducible components of $\overline{T}_i \cap (\{z\} \times \PP^{N_B})$ is at most $\deg_\Seg(\overline{T}_i)$.
Because $T_i$ is relatively closed in $R_i$ and $R_i$ is relatively closed in $P \times B_\C^i$, we have $T_i = \overline{T}_i \cap (P \times B_\C^i)$, so $\{z\} \times T_i(z) = \overline{T}_i \cap (\{z\} \times B_\C)$ is Zariski-open in $\overline{T}_i \cap (\{z\} \times \overline{B}_\C) = \overline{T}_i \cap (\{z\} \times \PP^{N_B})$; restricting to this Zariski-open subset can only discard irreducible components, proving~\eqref{eq:slice-deg}.

Now fix an arbitrary finite nonempty subset $\cF \subseteq \cO_e(Y_p)$.
To prove~\eqref{eq:common-section}, it suffices by~\eqref{eq:slice-deg} to show that there exist an index $1 \le i \le m$ and a point $z \in R_{i-1}$ over $p$ such that every $Z \in \cF$ is an irreducible component of $T_i(z)$ for some $T \in \cO_e(R_m)$; summing~\eqref{eq:slice-deg} over $T \in \cO_e(R_m)$ then yields $\sum_{Z \in \cF} \deg(\overline{Z}) \le \Sigma(R_m)$, and taking the supremum over finite $\cF$ gives~\eqref{eq:common-section}.

For each position $1 \le j \le m$ and each $Z \in \cF$, choose a point $x_{j,Z} \in Z(\C)$ such that the full tuple $(x_{j,Z})_{1 \le j \le m,\, Z \in \cF}$ is \emph{jointly very general} in $\prod_{j=1}^m \prod_{Z \in \cF} Z$.
Because for every $1 \le i \le m$ and every sequence $(Z_1, \dots, Z_i) \in \cF^i$ the coordinates $x_{1,Z_1}, \dots, x_{i,Z_i}$ lie in \emph{distinct} factors of the big product (even if some $Z_a = Z_b$ coincide), the condition that
\begin{equation}\label{eq:joint-vg}
  d\bigl(\{z_i\}\bigr) = d(P_i),
  \qquad z_i := (p, x_{1,Z_1}, \dots, x_{i,Z_i}),
  \qquad P_i := \{p\} \times Z_1 \times \cdots \times Z_i,
\end{equation}
excludes only countably many proper closed analytic subsets for each of the finitely many choices of $(i, Z_1, \dots, Z_i)$, and thus holds simultaneously for all of them by Baire's theorem.
Note also that for $i = 0$, $z_0 = p$ and $P_0 = \{p\}$ satisfy $d(\{z_0\}) = d(P_0) = 0$.

Suppose for the sake of contradiction that no pair $(i, z)$ covers all of $\cF$ as components of $T_i(z)$ for $T \in \cO_e(R_m)$.
Starting from $z_0 = p$, we inductively pick for $i = 1, \dots, m$ a member $Z_i \in \cF$ that is not an irreducible component of $T_i(z_{i-1})$ for any $T \in \cO_e(R_m)$, and set $z_i := (z_{i-1}, x_{i,Z_i})$.
Then $P_m = \{p\} \times Z_1 \times \cdots \times Z_m$ is irreducible and relatively closed in $R_m$.
Among all irreducible relatively closed subvarieties $T \subseteq R_m$ containing $P_m$ with $e(T) \le e(P_m)$, choose one of maximal dimension.
By maximality of $\dim T$, every strict enlargement $T \subsetneq T' \subseteq R_m$ satisfies $e(T') > e(P_m) \ge e(T)$, so $T \in \cO_e(R_m)$.

Fix $i \in \{1, \dots, m\}$.
Since $P_m \subseteq T$, we have $P_i \subseteq T_i$ and $z_{i-1} \in P_{i-1} \subseteq T_{i-1}$, so $Z_i \subseteq T_i(z_{i-1})$.
Let $W_i$ be an irreducible component of $T_i(z_{i-1})$ containing $Z_i$; then $W_i$ is irreducible and relatively closed in $Y_p$.
By our choice of $Z_i$ (and $T \in \cO_e(R_m)$), $Z_i$ is not an irreducible component of $T_i(z_{i-1})$, so $Z_i \subsetneq W_i \subseteq Y_p$.
Hence $e$-optimality of $Z_i$ in $Y_p$ gives $d(W_i) - d(Z_i) \ge 1 + \dim W_i - \dim Z_i$.
Moreover, the projection $T_i \to T_{i-1}$ is dominant with fiber $\{z_{i-1}\} \times T_i(z_{i-1})$ over $z_{i-1}$, so the fiber dimension theorem gives $\dim W_i \ge \dim T_i - \dim T_{i-1}$, yielding
\begin{equation}\label{eq:Wi-opt}
  d(W_i) - d(Z_i) \ge 1 + \dim T_i - \dim T_{i-1} - \dim Z_i.
\end{equation}

Set $\Delta_i(T) := d(T_i) - d(T_{i-1})$ and $\Delta_i(P) := d(P_i) - d(P_{i-1})$.
Applying~\eqref{eq:proj-submod} to $\{z_{i-1}\} \times W_i \subseteq T_i$ and the projection forgetting the last coordinate $x_i$ gives
\[
  \Delta_i(T) \ge d(\{z_{i-1}\} \times W_i) - d(\{z_{i-1}\}).
\]
On the other hand, since $z_i \in \{z_{i-1}\} \times Z_i \subseteq P_i$,~\eqref{eq:joint-vg} forces $d(\{z_{i-1}\} \times Z_i) = d(P_i)$ and $d(\{z_{i-1}\}) = d(P_{i-1})$, so $\Delta_i(P) = d(\{z_{i-1}\} \times Z_i) - d(\{z_{i-1}\})$.
Subtracting and applying~\eqref{eq:proj-submod} once more to $\{z_{i-1}\} \times Z_i \subseteq \{z_{i-1}\} \times W_i$ and the projection onto the last coordinate $x_i$ yields
\[
  \Delta_i(T) - \Delta_i(P)
  \ge d(\{z_{i-1}\} \times W_i) - d(\{z_{i-1}\} \times Z_i)
  \ge d(W_i) - d(Z_i).
\]
Combining with~\eqref{eq:Wi-opt} and summing over $i = 1, \dots, m$ (noting $T_m = T$, $d(T_0) = d(P_0) = 0$, $\sum_{i=1}^m \dim Z_i = \dim P_m$, and $\dim T_0 \le \dim P = t = m - 1$) gives
\[
  d(T) - d(P_m)
  = \sum_{i=1}^m \bigl(\Delta_i(T) - \Delta_i(P)\bigr)
  \ge m + \dim T - \dim T_0 - \dim P_m
  \ge 1 + \dim T - \dim P_m,
\]
so $e(T) \ge e(P_m) + 1$, contradicting $e(T) \le e(P_m)$.
\end{proof}

To apply \Cref{prop:common-section} to all complex locally closed subvarieties of $B_\C$ of degree at most $D$, we record the standard projective separation lemma.

\begin{lemma}[Set-theoretic equations in degree $D$]\label{lem:proj-sep}
Let $V \subseteq \PP^N_\C$ be an irreducible closed projective subvariety of degree $d \le D$, and let $h := \binom{N + D}{N}$.
Then $V$ is set-theoretically the common zero locus of $h$ homogeneous polynomials of degree $D$ in $N + 1$ variables.
\end{lemma}

\begin{proof}
Let $I_D(V) \subseteq H^0(\PP^N_\C, \cO(D))$ be the subspace of homogeneous polynomials of degree $D$ vanishing on $V$; since $\dim H^0(\PP^N_\C, \cO(D)) = h$, it suffices to show that for every point $p \in \PP^N_\C \setminus V$ there exists $F \in I_D(V)$ with $F(p) \ne 0$.
Let $r := \dim V$.
If $r = N$, then $V = \PP^N_\C$ and the claim is vacuous; if $r = N - 1$, multiply the degree-$d$ defining equation of the hypersurface $V$ by $L^{D-d}$ for a linear form $L$ with $L(p) \ne 0$.
If $r \le N - 2$, then the cone $\Cone_p(V)$ over $V$ with vertex $p$ has dimension $r + 1$.
A general linear subspace $\Lambda \subset \PP^N_\C$ of dimension $N - r - 2$ satisfies $(N - r - 2) + (r + 1) < N$, hence $\Lambda \cap \Cone_p(V) = \emptyset$.
In particular, $\Lambda \cap V = \emptyset$, $p \notin \Lambda$, and under the linear projection $\pi_\Lambda : \PP^N_\C \setminus \Lambda \to \PP^{r+1}_\C$ we have $\pi_\Lambda(p) \notin \pi_\Lambda(V)$ (for otherwise the line joining $p$ to some $v \in V$ would meet $\Lambda$).
Moreover, $\pi_\Lambda(V) \subset \PP^{r+1}_\C$ is an irreducible hypersurface of degree $d' \le d \le D$.
Pulling back the defining equation of $\pi_\Lambda(V)$ along $\pi_\Lambda$ and multiplying by $L^{D - d'}$ (with $L(p) \ne 0$) yields $F \in I_D(V)$ with $F(p) \ne 0$.
\end{proof}

\begin{corollary}[Uniform complex degree bound on a fixed arithmetic parent family]\label{cor:arith-to-complex}
Let $(B, \HH)$ be a fixed arithmetic mixed period family over $k = \Qbar$ (possibly including a fixed smooth quasi-projective $k$-parameter factor carrying the trivial variation), with a fixed locally closed $k$-embedding $B \hookrightarrow \PP^N_k$.
Then there exists a nondecreasing function $C_{B,\HH} : \N \to \N$ such that every irreducible locally closed complex subvariety $X \subseteq B_\C$ satisfies
\[
  \Sigma(X) \le C_{B,\HH}\bigl(\deg(\overline{X})\bigr).
\]
\end{corollary}

\begin{proof}
First observe that replacing $X$ by its relative closure $\widetilde{X} := \overline{X} \cap B_\C$ in $B_\C$ can only increase $\Sigma$: for every $Z \in \cO_e(X)$, its relative closure $\widetilde{Z} := \overline{Z} \cap \widetilde{X}$ is irreducible, satisfies $\dim \widetilde{Z} = \dim Z$, $d(\widetilde{Z}) = d(Z)$, $\overline{\widetilde{Z}} = \overline{Z}$, and $Z = \widetilde{Z} \cap X$, and lies in $\cO_e(\widetilde{X})$ (since any strict irreducible enlargement $\widetilde{Z} \subsetneq \widetilde{W} \subseteq \widetilde{X}$ intersects the open subset $X \subseteq \widetilde{X}$ in a nonempty irreducible strict enlargement $W := \widetilde{W} \cap X$ of $Z$ with $\dim W = \dim \widetilde{W}$ and $d(W) = d(\widetilde{W})$).
Thus $\Sigma(X) \le \Sigma(\widetilde{X})$.

Now fix $D \ge 1$ and set $h := \binom{N + D}{N}$.
Let $P := \A^{h^2}_k$ be the affine space over $k$ (of dimension $t = h^2$) parametrizing $h$-tuples $(F_1, \dots, F_h)$ of homogeneous polynomials of degree $D$ in $N + 1$ variables, and let
\[
  Y := \bigl\{(p, x) \in P \times B : F_1(x) = \dots = F_h(x) = 0\bigr\} \subseteq P \times B.
\]
For $m = t + 1$, the fiber power $R_m \subseteq P \times B^m$ is a fixed closed subvariety defined over $k$ inside the fixed arithmetic mixed period family $(P \times B^m, \HH^{\boxplus m})$.
By \Cref{thm:arith-poly}(1), $\Sigma(R_m) < \infty$.
For any irreducible locally closed complex $X \subseteq B_\C$ with $\deg(\overline{X}) \le D$, \Cref{lem:proj-sep} yields a complex point $p \in P(\C)$ with $Y_p = \overline{X} \cap B_\C = \widetilde{X}$.
Applying \Cref{prop:common-section} gives
\[
  \Sigma(X) \le \Sigma(\widetilde{X}) = \Sigma(Y_p) \le \Sigma(R_m) =: C'_{B,\HH}(D),
\]
and setting $C_{B,\HH}(D) := \max_{1 \le d \le D} C'_{B,\HH}(d)$ yields a nondecreasing bound. \qedhere
\end{proof}

\subsection{Transfer to Geometric Variations via Stratification and Pointwise Subquotients}\label{subsec:transfer-strat}

We now combine \Cref{thm:finite-stratification} with \Cref{cor:arith-to-complex} to prove the uniform complex degree bound for $(S, \VV)$.

\begin{theorem}[Uniform complex degree bound for geometric $\Z\VMHS$]\label{thm:complex-degree-bound}
Let $S$ be a smooth irreducible complex quasi-projective variety with a fixed locally closed embedding $S \hookrightarrow \PP^{N_S}_\C$, and let $\VV$ be an admissible graded-polarizable integral $\VMHS$ on $S$ (modulo torsion) satisfying $(*)_s$ at every point $s \in S(\C)$ (in particular, any $\VV$ of geometric origin).
Then there exists a function $C_{S,\VV} : \N \to \N$ such that every irreducible locally closed complex subvariety $X \subseteq S$ satisfies
\[
  \sum_{Z \in \cO_e(X)} \deg(\overline{Z}) \le C_{S,\VV}\bigl(\deg(\overline{X})\bigr).
\]
\end{theorem}

\begin{proof}
Apply \Cref{thm:finite-stratification} to obtain a finite partition $S = \bigsqcup_{j=1}^N S_j$ into smooth irreducible locally closed subvarieties, finite \'{e}tale surjections $p_j : S'_j \to S_j$, fixed $\Qbar$-defined arithmetic parent families $(B_j, \HH_j)$, and algebraic morphisms $b_j : S'_j \to B_{j,\C}$ such that for every $x \in S'_j(\C)$, $(p_j^* \VV)_{\Q,x} = \VV_{\Q,p_j(x)}$ is a rational mixed Hodge subquotient of $(b_j^* \HH_j)_{\Q,x} = \HH_{j, b_j(x)}$.

\paragraph{Step 1: Pointwise subquotients transfer $e$-optimality.}
Fix $j \in \{1, \dots, N\}$.
At every point $x \in S'_j(\C)$, since $(p_j^* \VV)_{\Q,x}$ is a subquotient of $(b_j^* \HH_j)_{\Q,x}$ in the neutral Tannakian category $\MHS_\Q$, the Tannakian subcategory generated by $(b_j^* \HH_j)_{\Q,x} \oplus (p_j^* \VV)_{\Q,x}$ coincides with that generated by $(b_j^* \HH_j)_{\Q,x}$.
Consequently, the natural projection of pointwise Mumford--Tate groups
\[
  G_x(b_j^* \HH_j \oplus p_j^* \VV) \xrightarrow{\ \sim\ } G_x(b_j^* \HH_j)
\]
is an isomorphism preserving the Hodge filtration on Lie algebras, so $d_{\{x\}}(b_j^* \HH_j \oplus p_j^* \VV) = d_{\{x\}}(b_j^* \HH_j)$.
For any irreducible locally closed subvariety $W \subseteq S'_j$, choosing $x \in W^\sm(\C)$ simultaneously very general for both $b_j^* \HH_j \oplus p_j^* \VV$ and $b_j^* \HH_j$ gives
\[
  d_W(b_j^* \HH_j \oplus p_j^* \VV) = d_W(b_j^* \HH_j).
\]
Now let $Z' \subseteq W \subseteq S'_j$ be irreducible locally closed subvarieties.
Applying \Cref{thm:oai-flag}(3) to the direct sum $b_j^* \HH_j \oplus p_j^* \VV$ yields
\begin{align*}
  d_{Z'}(b_j^* \HH_j) - d_{Z'}(p_j^* \VV)
  &= d_{Z'}(b_j^* \HH_j \oplus p_j^* \VV) - d_{Z'}(p_j^* \VV) \\
  &\le d_W(b_j^* \HH_j \oplus p_j^* \VV) - d_W(p_j^* \VV)
  = d_W(b_j^* \HH_j) - d_W(p_j^* \VV).
\end{align*}
Rearranging and subtracting $\dim W - \dim Z'$ from both sides gives
\[
  e_{b_j^* \HH_j}(W) - e_{b_j^* \HH_j}(Z') \ge e_{p_j^* \VV}(W) - e_{p_j^* \VV}(Z').
\]
Therefore, for \emph{every} locally closed subset $X' \subseteq S'_j$,
\begin{equation}\label{eq:subquot-opt-inclusion}
  \cO_e(X';\, p_j^* \VV) \subseteq \cO_e(X';\, b_j^* \HH_j).
\end{equation}

\paragraph{Step 2: Uniform bound on the graph ambient space.}
Fix locally closed projective embeddings $S'_j \hookrightarrow \PP^{N'_j}_\C$ and $B_j \hookrightarrow \PP^{N_j}_k$, and consider the triple ambient space $\PP^{N_S}_k \times \PP^{N'_j}_k \times B_j$ embedded via the triple Segre embedding into projective space, carrying the trivial variation on $\PP^{N_S} \times \PP^{N'_j}$ and $\HH_j$ on $B_j$.
Covering $\PP^{N_S} \times \PP^{N'_j}$ by its $(N_S + 1)(N'_j + 1)$ standard affine coordinate charts $U_\alpha \cong \A^{N_S + N'_j}_k$, each product $U_\alpha \times B_j$ is a fixed arithmetic mixed period family over $k$ satisfying the hypotheses of \Cref{cor:arith-to-complex}.
For any irreducible locally closed $X' \subseteq \PP^{N_S}_\C \times \PP^{N'_j}_\C \times B_{j,\C}$ and any $Z' \in \cO_e(X'; \pr_3^* \HH_j)$, the generic point of $Z'$ falls into some $U_\alpha \times B_{j,\C}$, where $Z' \cap (U_\alpha \times B_{j,\C})$ remains $e$-optimal in $X' \cap (U_\alpha \times B_{j,\C})$ with the same projective closure $\overline{Z'}$.
Summing the bounds from \Cref{cor:arith-to-complex} over all charts $U_\alpha$ gives a nondecreasing function $\widetilde{C}_j : \N \to \N$ such that every irreducible locally closed $X' \subseteq \PP^{N_S}_\C \times \PP^{N'_j}_\C \times B_{j,\C}$ satisfies
\begin{equation}\label{eq:graph-ambient-bound}
  \sum_{Z' \in \cO_e(X';\, \pr_3^* \HH_j)} \deg_\Seg(\overline{Z'}) \le \widetilde{C}_j\bigl(\deg_\Seg(\overline{X'})\bigr).
\end{equation}

\paragraph{Step 3: Pulling back $X$ and tracking degrees.}
Identify $S'_j$ with its graph
\[
  \Gamma_j := \bigl\{(p_j(x), x, b_j(x)) : x \in S'_j\bigr\} \subseteq S \times S'_j \times B_{j,\C} \subseteq \PP^{N_S}_\C \times \PP^{N'_j}_\C \times B_{j,\C},
\]
so that $b_j^* \HH_j$ is the restriction of $\pr_3^* \HH_j$ to $\Gamma_j$, and $\pr_1|_{\Gamma_j}$ recovers $p_j$.
Let $X \subseteq S$ be an irreducible locally closed complex subvariety of degree $D := \deg_{\PP^{N_S}}(\overline{X})$.
In the triple Segre embedding of $\PP^{N_S} \times \PP^{N'_j} \times \PP^{N_j}$, expanding $(H_1 + H_2 + H_3)^{\dim X + N'_j + N_j}$ gives
\[
  \deg_\Seg\bigl(\overline{X} \times \PP^{N'_j} \times \PP^{N_j}\bigr)
  = \frac{(\dim X + N'_j + N_j)!}{(\dim X)!\, N'_j!\, N_j!}\, D.
\]
Intersecting the fixed projective closure $\overline{\Gamma}_j$ with $\overline{X} \times \PP^{N'_j} \times \PP^{N_j}$, Fulton's refined B\'{e}zout inequality~\cite[Example~8.4.6]{Ful98} implies that the number of irreducible components of $\overline{\Gamma}_j \cap (\overline{X} \times \PP^{N'_j} \times \PP^{N_j})$ and the Segre degree of each component are bounded by $c_j D$, for a constant $c_j$ depending only on $(S, \VV)$ and the fixed stratification.
Since $\Gamma_j = \overline{\Gamma}_j \cap (\PP^{N_S} \times S'_j \times \PP^{N_j})$ and $X, S'_j, B_{j,\C}$ are Zariski-open in their respective closures, $p_j^{-1}(X \cap S_j) \cong \Gamma_j \cap (X \times S'_j \times B_{j,\C})$ is Zariski-open in $\overline{\Gamma}_j \cap (\overline{X} \times \PP^{N'_j} \times \PP^{N_j})$, so each of its irreducible components $X'$ is open in an irreducible component of that intersection; hence there are at most $c_j D$ such components $X'$, each with $\deg_\Seg(\overline{X'}) \le c_j D$.

Now let $Z \in \cO_e(X; \VV)$.
Let $S_j$ be the unique stratum containing the generic point of $Z$, so $Z_j := Z \cap S_j$ is nonempty Zariski-open in $Z$, hence irreducible, relatively closed in $X_j := X \cap S_j$, with $\dim Z_j = \dim Z$, $d(Z_j) = d(Z)$, and $\overline{Z_j} = \overline{Z}$.
Moreover, $Z_j \in \cO_e(X_j; \VV|_{S_j})$: any strict irreducible enlargement $Z_j \subsetneq W_j \subseteq X_j$ has relative closure $\overline{W_j} \cap X$ strictly enlarging $Z$ in $X$ with the same $\dim$ and $d$.
Choose an irreducible component $Z'$ of $p_j^{-1}(Z_j)$ in $S'_j$.
Since $p_j : S'_j \to S_j$ is finite \'{e}tale and surjective, $p_j|_{Z'} : Z' \to Z_j$ is finite and dominant, so $\dim Z' = \dim Z_j$, $d(Z') = d(Z_j)$, and $Z' \in \cO_e(p_j^{-1}(X_j); p_j^* \VV)$ (as any strict enlargement of $Z'$ in $p_j^{-1}(X_j)$ projects under the finite morphism $p_j$ to a strict relatively closed enlargement of $Z_j$ in $X_j$ with the same $\dim$ and $d$).
Pick an irreducible component $X'$ of $p_j^{-1}(X_j)$ containing $Z'$; then $Z' \in \cO_e(X'; p_j^* \VV)$, and hence by~\eqref{eq:subquot-opt-inclusion},
\[
  Z' \in \cO_e(X';\, b_j^* \HH_j) = \cO_e(X';\, \pr_3^* \HH_j).
\]
Viewing $Z' \subseteq \Gamma_j \subseteq \PP^{N_S} \times \PP^{N'_j} \times B_{j,\C}$, the first projection $\pr_1$ maps $\overline{Z'}$ onto $\overline{Z}$, so $\deg_{\PP^{N_S}}(\overline{Z}) \le \deg_\Seg(\overline{Z'})$ by Segre multidegree monotonicity.
Furthermore, distinct $Z \in \cO_e(X; \VV)$ yield distinct lifts $Z'$ (because $Z = \pr_1(\overline{Z'}) \cap X$).
Summing~\eqref{eq:graph-ambient-bound} over all at most $c_j D$ irreducible components $X'$ of $p_j^{-1}(X_j)$ and all strata $j = 1, \dots, N$ yields
\[
  \sum_{Z \in \cO_e(X;\, \VV)} \deg_{\PP^{N_S}}(\overline{Z})
  \le \sum_{j=1}^N c_j D \cdot \widetilde{C}_j(c_j D)
  =: C_{S,\VV}(D). \qedhere
\]
\end{proof}

\section{Defects, Singular Period Images, Jumping Fibers, and Proof of \texorpdfstring{\Cref{thm:main}}{Theorem 1.1}}\label{sec:strong-zp}

In this section we complete the proof of \Cref{thm:main}.
We begin in \Cref{subsec:defect-compare} by comparing the two defects $\delta$ and $e$ on mixed period images to prove $\cO_\delta(X) \subseteq \cO_e(X)$ (\Cref{prop:delta-to-e}) and finiteness of the numerically atypical Hodge locus (\Cref{cor:num-atyp}).
In \Cref{subsec:closed-max}, we prove the local analytic codimension inequality $\dim U - \dim Z \le d(U) - d(Z)$ (\Cref{lem:codim-bound}) and deduce finiteness of maximal special subvarieties in any proper closed subset of $S$ (\Cref{prop:closed-set-max}), covering singular period images under both the closed-image and actual-image conventions (\Cref{lem:actual-image-sing}).
In \Cref{subsec:jumping-fibers}, we handle the reverse inequality $\delta(Z) > \delta(S)$ for period maps with jumping fiber dimensions via a finite recursion (\Cref{prop:reverse-defect}), and assemble all three parts of \Cref{thm:main}.

\subsection{Comparison of Defects and Numerical Atypicality}\label{subsec:defect-compare}

Recall from \Cref{subsec:period-quotient} that after passing if necessary to a fixed connected finite \'{e}tale cover $\nu : S' \to S$ (for instance, trivializing $\VV_\Z / 4\VV_\Z$), the pulled-back variation admits a neat period map $\Phi : (S')^\an \to \Gamma \backslash D_{G_S}$ with Bakker--Brunebarbe--Tsimerman algebraic factorization~\eqref{eq:bbt-factorization},
\[
  \Phi : (S')^\an \xrightarrow{\ p^\an\ } M^\an \xrightarrow{\ \iota\ } \Gamma \backslash D_{G_S},
\]
where $p : S' \to M$ is a dominant algebraic morphism to a reduced quasi-projective variety $M$ and $\iota$ is a closed analytic immersion.
We adapt Goel's fiber-germ comparison~\cite[Lemma~4.1]{Goe26Pure} to mixed period images.

\begin{proposition}[Two-defect inclusion]\label{prop:delta-to-e}
Let $S$ be a smooth irreducible complex quasi-projective variety and $\VV$ an admissible graded-polarizable integral $\VMHS$ on $S$ (modulo torsion).
For every locally closed algebraic subset $X \subseteq S$,
\[
  \cO_\delta(X) \subseteq \cO_e(X).
\]
\end{proposition}

\begin{proof}
Suppose first that $(S, \VV)$ itself admits a neat period map $\Phi : S^\an \to \Gamma \backslash D_{G_S}$ with algebraic factorization $\Phi = \iota \circ p$ as in~\eqref{eq:bbt-factorization}.
Let $Z \in \cO_\delta(X)$ and let $T \subseteq X$ be any irreducible relatively closed subvariety strictly containing $Z$ ($Z \subsetneq T \subseteq X$).
Set $A := \overline{p(Z)} \subseteq M$, and let $W$ be any irreducible component of $T \cap p^{-1}(A)$ containing $Z$.
Since $Z \subseteq W \subseteq p^{-1}(A)$, we have $p(Z) \subseteq p(W) \subseteq A = \overline{p(Z)}$, so $\overline{p(W)} = A$ and hence $r(W) = \dim A = r(Z)$.

By Chevalley's theorem, the constructible set $p(Z)$ contains a nonempty Zariski-open subset $U_A \subseteq A$.
Because $p|_W : W \to A$ is dominant, $W \cap p^{-1}(U_A)$ is nonempty Zariski-open in $W$, so we may choose a very general point $w \in W \cap p^{-1}(U_A)$ attaining $d(W) = d(\{w\})$.
Since $p(w) \in U_A \subseteq p(Z)$, there exists $z_1 \in Z$ with $p(w) = p(z_1)$, hence $\Phi(w) = \Phi(z_1)$, so $\VV_{\Q,w} \cong \VV_{\Q,z_1}$ as rational mixed Hodge structures.
By~\eqref{eq:d-max}, this yields $d(W) = d(\{w\}) = d(\{z_1\}) \le d(Z)$, while $Z \subseteq W$ gives $d(Z) \le d(W)$.
Thus $d(W) = d(Z)$, so $\delta(W) = d(W) - r(W) = d(Z) - r(Z) = \delta(Z)$.
Since $W \subseteq T \subseteq X$ is irreducible and relatively closed in $X$, $\delta$-optimality of $Z$ in $X$ forces $W = Z$.

Hence $Z$ is an irreducible component of $T \cap p^{-1}(A)$.
Choose a general point $z \in Z$ avoiding all other irreducible components of $T \cap p^{-1}(A)$ such that the fiber $(p|_Z)^{-1}(p(z))$ has the generic dimension $f(Z)$ at $z$.
Because $(p|_T)^{-1}(p(z)) \subseteq T \cap p^{-1}(A)$, the fiber germ of $p|_T$ at $z$ coincides set-theoretically with that of $p|_Z$ at $z$.
By upper semicontinuity of fiber dimension applied to $p|_T : T \to \overline{p(T)}$, the local fiber dimension at $z$ is at least the generic fiber dimension $f(T)$, so $f(Z) \ge f(T)$.
Because $Z \in \cO_\delta(X)$ and $Z \subsetneq T$, we have $\delta(Z) < \delta(T)$, and therefore
\[
  e(Z) = \delta(Z) - f(Z) < \delta(T) - f(T) = e(T).
\]
Thus $Z \in \cO_e(X)$.

Finally, in general, let $\nu : S' \to S$ be a connected finite \'{e}tale cover trivializing $\VV_\Z / 4\VV_\Z$, and set $X' := \nu^{-1}(X)$.
Given $Z \in \cO_\delta(X)$, let $Z'$ be an irreducible component of $\nu^{-1}(Z)$.
Because $\nu$ is finite \'{e}tale and surjective, every strict irreducible relatively closed enlargement $Z' \subsetneq W' \subseteq X'$ maps to a strict irreducible relatively closed enlargement $Z \subsetneq \nu(W') \subseteq X$ with the same dimension, period rank, and generic Mumford--Tate group, so $Z' \in \cO_\delta(X')$.
By the neat case just proved, $Z' \in \cO_e(X')$.
Now let $Z \subsetneq T \subseteq X$ be any strict irreducible relatively closed enlargement; because $\nu : \nu^{-1}(T) \to T$ is finite \'{e}tale and surjective, $Z'$ is contained in some irreducible component $T'$ of $\nu^{-1}(T)$ dominating $T$, giving $Z' \subsetneq T' \subseteq X'$ with $e(T) = e(T') > e(Z') = e(Z)$.
Hence $Z \in \cO_e(X)$.
\end{proof}

\begin{corollary}[Finiteness of numerically atypical special subvarieties]\label{cor:num-atyp}
Under the hypotheses of \Cref{thm:complex-degree-bound}, the union of all strict special subvarieties $Z \subsetneq S$ satisfying $\delta(Z) < \delta(S)$ is a finite union of strict special subvarieties $W \subsetneq S$ satisfying $\delta(W) < \delta(S)$.
\end{corollary}

\begin{proof}
Let $Z \subsetneq S$ be any strict special subvariety with $\delta(Z) < \delta(S)$.
Among all irreducible closed subvarieties $W \subseteq S$ containing $Z$, choose one minimizing $\delta(W)$ and, subject to that, maximizing $\dim W$.
Then $\delta(W) \le \delta(Z) < \delta(S)$, so $W \subsetneq S$ is proper.
Every strict irreducible closed enlargement $W \subsetneq W' \subseteq S$ has $\dim W' > \dim W$, so minimality of $\delta(W)$ and maximality of $\dim W$ force $\delta(W') > \delta(W)$; hence $W \in \cO_\delta(S)$.
Moreover, $W$ is special: any strict enlargement $W \subsetneq W'$ with $G_{W'} = G_W$ has $d(W') = d(W)$ and $r(W') \ge r(W)$, giving $\delta(W') \le \delta(W)$ and contradicting $W \in \cO_\delta(S)$.
By \Cref{prop:delta-to-e} and \Cref{thm:complex-degree-bound}, $\cO_\delta(S) \subseteq \cO_e(S)$ is finite.
Thus all strict special subvarieties with $\delta(Z) < \delta(S)$ are covered by the finite collection of such $W \in \cO_\delta(S)$.
\end{proof}

\subsection{Maximal Special Subvarieties Inside Prescribed Closed Subsets and Singular Images}\label{subsec:closed-max}

We next establish the mixed analogue of~\cite[Lemma~4.2 and Proposition~4.3]{Goe26Pure}, controlling maximal special subvarieties inside an arbitrary proper closed algebraic subset $D_0 \subsetneq S$.

\begin{lemma}[Codimension bound for special subvarieties]\label{lem:codim-bound}
Let $S$ be a smooth irreducible complex quasi-projective variety and $\VV$ an admissible graded-polarizable integral $\VMHS$ on $S$ (modulo torsion).
For any special subvariety $Z \subseteq S$ of $(S, \VV)$ and any irreducible closed subvariety $U \subseteq S$ containing $Z$,
\begin{equation}\label{eq:codim-bound}
  \dim U - \dim Z \le d(U) - d(Z).
\end{equation}
\end{lemma}

\begin{proof}
By \Cref{lem:tate-adjunction}, replacing $\VV$ by $\widetilde{\VV} := \VV \oplus \Q(1)$ changes neither $d(\cdot)$ nor which subvarieties of $S$ are special.
Let $\cE$ be the fixed detecting variation~\eqref{eq:detect-bundle} for $\widetilde{\VV}$ built from the finite list of tensor constructions of \Cref{thm:oai-flag}.
For each integer $H \ge 1$, the marked graph $Z_H \subseteq \cE_\dR$ of \Cref{thm:hodge-graph-deg} is finite over $S$ and has finitely many irreducible components; hence the set of all closed algebraic images $\pi(J) \subseteq S$ as $H$ ranges over $\Z_{\ge 1}$ and $J$ ranges over $\Irr(Z_H)$ is at most countable.

Choose a very general smooth point $z \in Z^\sm(\C)$ avoiding the proper closed intersections $Z \cap \pi(J)$ for all countably many images $\pi(J)$ that do not contain $Z$, and such that $G_z = G_Z$.
Fix a local flat marking on a small simply connected open neighborhood $B_S \subseteq S^\an$ of $z$, and let $v \in W_0 \cE_{\Z,z} \cap F^0 \cE_{\C,z}$ be an integral detecting tuple for $G_z = G_Z$ (so $\Stab(v) = G_Z$).
Let $\cL_v$ denote the reduced complex-analytic germ at $z$ in $S^\an$ where the flat class $v$ remains Hodge ($c(s)v \in F^0 \cE_{\dR,s}$).
We claim that $\cL_v = (Z, z)$ as reduced analytic germs.
Indeed, $(Z, z) \subseteq \cL_v$ because $v$ is a generic Hodge class on $Z$.
Conversely, let $(B_0, z)$ be any irreducible analytic component of $\cL_v$ at $z$.
With $H := \max(1, q(v))$, the flat section $s \mapsto (s, c(s)v)$ lifts $(B_0, z)$ into $Z_H$, hence into some irreducible algebraic component $J \in \Irr(Z_H)$.
Its closed algebraic image $W := \pi(J) \subseteq S$ contains $z$; by our choice of $z$, this forces $Z \subseteq W$.
Passing to a resolution $\widetilde{J} \to J$ with a lift $\tilde{z}$ over $(z, c(z)v)$ exactly as in \Cref{subsec:arith-descent}, the tautological flat Hodge section on $\widetilde{J}$ forces $G_W \subseteq \Stab(v) = G_Z$, while specialization on the smooth connected variety $\widetilde{J}$ gives $G_Z = G_z = G_{\tilde{z}} \subseteq G_{\widetilde{J}} = G_W$ in the same pulled-back marking, so $G_W = G_Z$.
Because $Z$ is special (maximal for $G_Z$), we conclude $W = Z$, hence $(B_0, z) \subseteq (W, z) = (Z, z)$.
Thus $\cL_v = (Z, z)$.

Now choose an irreducible complex-analytic branch $(U_0, z)$ of $(U, z)$ containing the smooth germ $(Z, z)$; since $U$ is irreducible of dimension $\dim U$, we have $\dim(U_0, z) = \dim U$.
Pick a representative $U_0 \subseteq U \cap B_S$ of the germ $(U_0, z)$ such that $U_0^\circ := U_0 \cap U^\sm$ is connected and dense in $U_0$, and take a resolution of singularities $\rho : \widetilde{U} \to U$.
Pulling back the flat trivialization on $B_S$ equips $\rho^* \widetilde{\VV}$ with a global flat marking on $\rho^{-1}(B_S) \subseteq \widetilde{U}^\an$.
Let $\widetilde{U}_0$ be the connected component of $\rho^{-1}(B_S)$ containing the connected open subset $\rho^{-1}(U_0^\circ)$.
Because $\rho : \widetilde{U}^\an \to U^\an$ is proper, $U_0^\circ$ is dense in $U_0$, and $\widetilde{U}_0$ is closed in $\rho^{-1}(B_S)$, every $u \in U_0$ is the limit of a sequence $u_n \in U_0^\circ$ whose lifts $\rho^{-1}(u_n) \in \widetilde{U}_0$ accumulate at some $\tilde{u} \in \widetilde{U}_0$ over $u$; hence $\rho(\widetilde{U}_0) \supseteq U_0$, and in particular $\widetilde{U}_0$ contains a lift $\tilde{z} \in \rho^{-1}(z)$.
Since $\widetilde{U}_0$ is a smooth connected globally marked open subset of $\widetilde{U}$ with generic Mumford--Tate group $G_{\widetilde{U}_0} = G_{\widetilde{U}} = G_U$, specialization at $\tilde{z}$ yields $G_Z = G_z = G_{\tilde{z}} \subseteq G_U$ in the marking on $B_S$, and \Cref{thm:oai-flag} implies that every marked Hodge flag on $\widetilde{U}_0$ lies in the complex orbit $O_U := G_U(\C) \cdot F_{\tilde{z}} = G_U(\C) \cdot F_z \subseteq \Flag(V_\C)$ of dimension $d(U)$.
Consequently, the local marked flag map $F : U_0 \to \Flag(V_\C)$ lands in $O_U$, and $O_Z := G_Z(\C) \cdot F_z \subseteq O_U$.

Inside $O_U$, the suborbit $O_Z$ is a smooth locally closed complex submanifold of dimension $d(Z)$, hence locally cut out inside $O_U$ near $F_z$ by $d(U) - d(Z)$ holomorphic functions $g_1, \dots, g_{d(U)-d(Z)}$.
For $u \in (U_0, z)$, if $F(u) \in O_Z$, then $F(u) = h \cdot F_z$ for some $h \in G_Z(\C)$; because $G_Z$ fixes $v$ and $v \in F^0_z$, we have $v = h \cdot v \in h \cdot F^0_z = F^0_u$ (while $v \in W_0$ holds flatly), so $u \in \cL_v = (Z, z)$.
Conversely, $(Z, z)$ maps into $O_Z$.
Therefore $(Z, z)$ is set-theoretically the common zero locus of the $d(U) - d(Z)$ holomorphic functions $g_1 \circ F, \dots, g_{d(U)-d(Z)} \circ F$ on the irreducible $(\dim U)$-dimensional analytic germ $(U_0, z)$.
The complex-analytic dimension theorem gives $\dim Z \ge \dim U - (d(U) - d(Z))$, which is~\eqref{eq:codim-bound}.
\end{proof}

\begin{proposition}[Finiteness of maximal special subvarieties in a closed subset]\label{prop:closed-set-max}
Under the hypotheses of \Cref{thm:complex-degree-bound}, let $D_0 \subsetneq S$ be any proper closed algebraic subset of $S$.
Then there are only finitely many special subvarieties of $(S, \VV)$ that are maximal among those contained in $D_0$, and every special subvariety of $(S, \VV)$ contained in $D_0$ is contained in one of them.
\end{proposition}

\begin{proof}
Since $D_0$ has finitely many irreducible components, any special subvariety contained in $D_0$ can be enlarged (maximizing dimension inside $D_0$) to a special subvariety maximal among those in $D_0$.
Let $Z \subseteq D_0$ be maximal among special subvarieties of $(S, \VV)$ contained in $D_0$, and let $Y$ be an irreducible component of $D_0$ containing $Z$.
We claim that $Z \in \cO_e(Y)$.
Indeed, let $W \subseteq Y$ be any irreducible closed subvariety with $Z \subsetneq W \subseteq Y$.
By maximality of $Z$ inside $D_0$, $W$ is not special in $S$, so there exists an irreducible closed subvariety $U \subseteq S$ strictly containing $W$ ($W \subsetneq U$) with $G_U = G_W$ (and hence $d(U) = d(W)$).
Applying \Cref{lem:codim-bound} to the special subvariety $Z \subseteq U$ yields
\[
  \dim W - \dim Z < \dim U - \dim Z \le d(U) - d(Z) = d(W) - d(Z),
\]
so $e(Z) < e(W)$.
Thus $Z \in \cO_e(Y)$.
By \Cref{thm:complex-degree-bound}, $\cO_e(Y)$ is finite for every irreducible component $Y$ of $D_0$, proving the proposition.
\end{proof}

We now verify that \Cref{prop:closed-set-max} handles singular period images under both the closed-image convention ($M$) and the actual-image convention ($I = p(S)$) of~\cite[Definition~4.16]{Khe26}.

\begin{lemma}[Singular locus of the closed and actual period images]\label{lem:actual-image-sing}
Assume $(S, \VV)$ admits a neat period map $\Phi = \iota \circ p : S^\an \to M^\an \hookrightarrow \Gamma \backslash D_{G_S}$ as in~\eqref{eq:bbt-factorization}, and set $I := p(S) \subseteq M$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The preimage $D_0^{\mathrm{cl}} := p^{-1}(\Sing M)$ is a proper closed algebraic subset of $S$.
  \item The set of points $y \in I$ at which $\iota(I)$ fails to admit an open neighborhood in $\Gamma \backslash D_{G_S}$ in which $\iota(I)$ is a smooth locally closed complex-analytic submanifold is precisely
  \[
    I \cap \bigl(\Sing M \cup \overline{M \setminus I}\bigr),
  \]
  and $D_0^{\mathrm{act}} := p^{-1}(\Sing M \cup \overline{M \setminus I})$ is a proper closed algebraic subset of $S$.
  (When $I$ is locally closed in $M$, it is Zariski-open in $M$ and $D_0^{\mathrm{act}} = D_0^{\mathrm{cl}}$.)
\end{enumerate}
\end{lemma}

\begin{proof}
Since $S$ is irreducible and $p : S \to M$ is dominant, $M$ is irreducible as well as reduced.
Hence $\Sing M \subsetneq M$ is a proper closed algebraic subset, so $D_0^{\mathrm{cl}} = p^{-1}(\Sing M) \subsetneq S$.
By Chevalley's theorem, $I = p(S)$ is constructible and Zariski-dense in the irreducible variety $M$, hence contains a nonempty Zariski-open subset $U_M \subseteq M$.
Thus $M \setminus I \subseteq M \setminus U_M$, so $\overline{M \setminus I} \subseteq M \setminus U_M \subsetneq M$ is a proper closed algebraic subset of $M$, and $D_0^{\mathrm{act}} \subsetneq S$ is a proper closed algebraic subset of $S$.

For~(2), if $y \in I \setminus (\Sing M \cup \overline{M \setminus I})$, then $M^\sm \setminus \overline{M \setminus I}$ is a Zariski-open (hence Euclidean-open) smooth neighborhood of $y$ in $M^\an$ contained in $I$; because $\iota : M^\an \hookrightarrow \Gamma \backslash D_{G_S}$ is a closed analytic immersion, $\iota(I)$ is locally closed and smooth near $\iota(y)$ in $\Gamma \backslash D_{G_S}$.
Conversely, suppose $\iota(y)$ admits an open neighborhood $W \subseteq \Gamma \backslash D_{G_S}$ such that $\iota(I) \cap W$ is a smooth locally closed complex-analytic submanifold of $W$.
Shrinking $W$, we may assume $\iota(I) \cap W$ is closed in $W$; set $V := \iota^{-1}(W) \subseteq M^\an$, an open neighborhood of $y$ in $M^\an$ in which $I \cap V$ is closed.
Because $M$ is irreducible and $U_M \subseteq I$ is a nonempty Zariski-open subset of $M$, $I \cap V$ is analytically dense in $V$; being both closed and dense in $V$, we must have $I \cap V = V$.
Hence $V \subseteq I$, which gives $y \notin \overline{M \setminus I}^\an = \overline{M \setminus I}$ (as $M \setminus I$ is constructible).
Moreover, since $M$ is reduced and $\iota : V \hookrightarrow W$ is a closed analytic immersion with $\iota(V) = \iota(I) \cap W$ a smooth complex-analytic submanifold of $W$, the reduced local ring $\cO_{M^\an, y}$ (and hence $\cO_{M,y}$) is regular, so $y \notin \Sing M$.
\end{proof}

\subsection{Jumping Fibers and Assembly of \texorpdfstring{\Cref{thm:main}}{Theorem 1.1}}\label{subsec:jumping-fibers}

Under the strict-equality convention of~\cite[p.~2]{KT25}, where a strict special subvariety $Z \subsetneq S$ is typical if $\delta(Z) = \delta(S)$ and atypical whenever $\delta(Z) \ne \delta(S)$, a period map whose fibers jump in dimension can in principle admit strict special subvarieties with the reverse inequality $\delta(Z) > \delta(S)$.
We now prove that these also form a finite union of strict special subvarieties.

\begin{proposition}[Finiteness under the reverse defect inequality]\label{prop:reverse-defect}
Under the hypotheses of \Cref{thm:complex-degree-bound}, the union of all strict special subvarieties $Z \subsetneq S$ satisfying $\delta(Z) > \delta(S)$ is a finite union of strict special subvarieties $W \subsetneq S$ satisfying $\delta(W) > \delta(S)$.
\end{proposition}

\begin{proof}
Suppose first that $(S, \VV)$ admits a neat period map with algebraic factorization $\Phi = \iota \circ p : S^\an \to M^\an \hookrightarrow \Gamma \backslash D_{G_S}$ as in~\eqref{eq:bbt-factorization}.
We prove by induction on $\dim U$ the following claim: \emph{for every special subvariety $U \subseteq S$ (possibly $U = S$) satisfying $\delta(U) \le \delta(S)$, there exists a finite collection $\mathcal{W}(U)$ of strict special subvarieties $W \subsetneq U$ of $(S, \VV)$ with $\delta(W) > \delta(S)$ such that every strict special subvariety $Z \subsetneq U$ of $(S, \VV)$ with $\delta(Z) > \delta(S)$ is contained in some $W \in \mathcal{W}(U)$.}

If $\dim U = 0$, there are no strict subvarieties $Z \subsetneq U$, so $\mathcal{W}(U) = \emptyset$.
Assume $\dim U \ge 1$ and the claim holds for all special subvarieties of dimension strictly less than $\dim U$.
Consider the fiber-jump locus of $p|_U : U \to M$,
\[
  J(U) := \Bigl\{u \in U : \dim_u\bigl((p|_U)^{-1}(p(u))\bigr) > f(U)\Bigr\}.
\]
By Chevalley's upper semicontinuity theorem for fiber dimensions, $J(U)$ is a proper closed algebraic subset of $U$ (hence a proper closed algebraic subset of $S$ with $\dim J(U) < \dim U$).

Let $Z \subsetneq U$ be any strict special subvariety of $(S, \VV)$ with $\delta(Z) > \delta(S)$.
Then $\delta(Z) > \delta(S) \ge \delta(U)$, while \Cref{lem:codim-bound} applied to $Z \subseteq U$ gives $\dim U - \dim Z \le d(U) - d(Z)$, i.e.\ $e(U) - e(Z) \ge 0$.
Since $f = \delta - e$, it follows that
\[
  f(Z) - f(U) = \bigl(\delta(Z) - \delta(U)\bigr) + \bigl(e(U) - e(Z)\bigr) > 0.
\]
At any general point $z \in Z$, we have $(p|_Z)^{-1}(p(z)) \subseteq (p|_U)^{-1}(p(z))$, so
\[
  \dim_z\bigl((p|_U)^{-1}(p(z))\bigr) \ge \dim_z\bigl((p|_Z)^{-1}(p(z))\bigr) = f(Z) > f(U),
\]
whence $z \in J(U)$.
Since $J(U)$ is closed in $U$, we conclude that $Z \subseteq J(U)$.

By \Cref{prop:closed-set-max} applied to the proper closed subset $J(U) \subsetneq S$, there are only finitely many special subvarieties $W_1, \dots, W_k$ of $(S, \VV)$ maximal among those contained in $J(U)$, and every $Z$ as above lies in some $W_i$.
Note that each $W_i$ satisfies $\dim W_i \le \dim J(U) < \dim U$.
Define
\[
  \mathcal{W}(U) := \bigl\{W_i : \delta(W_i) > \delta(S)\bigr\}
  \;\cup\; \bigcup_{\substack{1 \le i \le k \\ \delta(W_i) \le \delta(S)}} \mathcal{W}(W_i),
\]
where each $\mathcal{W}(W_i)$ for $\delta(W_i) \le \delta(S)$ is finite by the induction hypothesis.
Then $\mathcal{W}(U)$ is a finite set of strict special subvarieties of $(S, \VV)$ contained in $U$ with $\delta > \delta(S)$, and every $Z \subsetneq U$ with $\delta(Z) > \delta(S)$ either lies in some $W_i$ with $\delta(W_i) > \delta(S)$ or is strictly contained in some $W_i$ with $\delta(W_i) \le \delta(S)$ (hence lies in some member of $\mathcal{W}(W_i)$).
Taking $U = S$ proves the proposition in the neat case.

In general, pass to a connected finite \'{e}tale cover $\nu : S' \to S$ trivializing $\VV_\Z / 4\VV_\Z$.
Note that $(S', \nu^*\VV)$ still satisfies $(*)_x$ at every $x \in S'(\C)$, so the neat case produces a finite collection $\mathcal{W}'$ of strict special subvarieties $W' \subsetneq S'$ with $\delta(W') > \delta(S')$.
For any strict special $Z \subsetneq S$ with $\delta(Z) > \delta(S)$, an irreducible component $Z'$ of $\nu^{-1}(Z)$ is strict special in $S'$ with $\delta(Z') = \delta(Z) > \delta(S) = \delta(S')$, hence contained in some $W' \in \mathcal{W}'$.
Its image $W := \nu(W') \subsetneq S$ is a strict special subvariety of $(S, \VV)$ (if $W \subsetneq V \subseteq S$ had $G_V = G_W$, lifting $V$ to a component $V'$ of $\nu^{-1}(V)$ containing $W'$ would contradict specialness of $W'$) with $\delta(W) = \delta(W') > \delta(S)$ and $Z = \nu(Z') \subseteq W$.
Thus $\{\nu(W') : W' \in \mathcal{W}'\}$ gives the required finite cover on $S$.
\end{proof}

We can now assemble the full proof of \Cref{thm:main}.

\thmmain*

\begin{proof}[Proof of \Cref{thm:main}]
If $\VV$ is of geometric origin, then every point $s \in S(\C)$ satisfies $(*)_s$ by \Cref{prop:pointwise-realization}.
Hence in either formulation of the hypothesis, \Cref{thm:complex-degree-bound} applies to $(S, \VV)$.

\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Combining \Cref{prop:delta-to-e} with \Cref{thm:complex-degree-bound} immediately yields~\eqref{eq:main-opt-bound}.
  \item By \Cref{cor:num-atyp}, the union of all strict special subvarieties $Z \subsetneq S$ with $\delta(Z) < \delta(S)$ is a finite union of such strict special subvarieties.
  For the singularity clause, fix a neat period quotient for $(S, \VV)$ (directly on $S$ if monodromy already lies in a neat arithmetic subgroup of $G_S(\Q)$ preserving $D_{G_S}$, or on a fixed connected finite \'{e}tale cover $\nu : S' \to S$ trivializing $\VV_\Z / 4\VV_\Z$, in which case we take the finite images under $\nu$ of the upstairs singular-image atypical special subvarieties).
  By \Cref{lem:actual-image-sing}, both $D_0^{\mathrm{cl}} = p^{-1}(\Sing M)$ and $D_0^{\mathrm{act}} = p^{-1}(\Sing M \cup \overline{M \setminus I})$ are proper closed algebraic subsets of the base.
  Applying \Cref{prop:closed-set-max} to $D_0^{\mathrm{cl}}$ (resp.\ $D_0^{\mathrm{act}}$) yields finitely many maximal special subvarieties contained in $D_0^{\mathrm{cl}}$ (resp.\ $D_0^{\mathrm{act}}$), each of which is itself atypical under the corresponding singularity convention.
  Taking the union with the finite collection from \Cref{cor:num-atyp} establishes Part~(2).
  \item Part~(3) follows immediately by combining \Cref{cor:num-atyp} and \Cref{prop:reverse-defect} (and, if desired, the singularity collection from Part~(2)). \qedhere
\end{enumerate}
\end{proof}

\section{Concluding Remarks and Open Problems}\label{sec:concluding}

We close by highlighting the precise methodological boundaries of our proof and stating three concrete open problems suggested by \Cref{thm:main,thm:arith-poly,thm:hodge-graph-deg}.

\paragraph{Scope boundaries.}
First, our proof relies fundamentally on the pointwise affine realization condition $(*)_s$ (deduced from geometric origin via \Cref{prop:pointwise-realization}) so that every fiber of $\VV$ can be stratified into finitely many $\Qbar$-defined arithmetic parent families via \Cref{thm:finite-stratification}.
Arbitrary abstract (non-geometric) admissible graded-polarizable integral variations of mixed Hodge structure do not enter our stratification, and our proof does not reduce them to $(*)_s$.
Second, while Goel~\cite[Corollary~4.6]{Goe26Pure} proves algebraicity of the entire strict Hodge locus for pure geometric variations of level at least $3$, the mixed setting exhibits genuinely new phenomena---for example, non-split unipotent extensions over a constant or high-level pure graded piece as in \Cref{ex:punctured-elliptic}---and we do not prove or claim an analogous mixed level $\ge 3$ algebraicity theorem here.
Third, while \Cref{thm:arith-poly} gives an explicit polynomial dependence $T^C$ on the arithmetic budget $T$ of the input over $\Qbar$, passing to arbitrary complex coefficients in \Cref{cor:arith-to-complex} uses a universal parameter space $P = \A^{h^2}$ whose dimension $h^2 = \binom{N+D}{N}^2$ grows with the input degree $D$, so our complex bound $C_{S,\VV}(D)$ is not shown to be polynomial in $D$, nor do our finite stratification and common-section steps come with an effective listing algorithm.

\begin{openproblem}[Full strict Hodge locus in high mixed level]\label{prob:mixed-level}
Formulate and prove sharp monodromic and level hypotheses on an admissible graded-polarizable geometric $\Z\VMHS$ $(S, \VV)$ (taking into account both the pure graded pieces $\Gr^W_k \VV$ and the unipotent radical of the algebraic monodromy group) guaranteeing that the entire strict Hodge locus $\HL(S, \VV^\otimes)$ is algebraic, including its zero-period-dimensional part (compare~\cite[Corollary~4.6]{Goe26Pure} and~\cite{Khe26}).
\end{openproblem}

\begin{openproblem}[Effective complex degree bounds and algorithms]\label{prob:poly-complex}
For a fixed geometric $\Z\VMHS$ $(S, \VV)$ as in \Cref{thm:main}, determine whether the uniform complex total-degree bound $C_{S,\VV}(D)$ in~\eqref{eq:main-opt-bound} can be taken to be polynomial in $D = \deg(\overline{X})$ (independently of the field of definition of $X$), and whether the $\Qbar$-optimal subvarieties in \Cref{thm:arith-poly} can be listed in deterministic polynomial bit-time in the binary input length of $X$.
\end{openproblem}

\begin{openproblem}[Abstract variations of mixed Hodge structure]\label{prob:abstract-vmhs}
Establish the strong Zilber--Pink conjecture (\cite[Conjecture~4.10]{BU26}) and uniform complex degree bounds for arbitrary abstract admissible graded-polarizable $\Z\VMHS$ without assuming geometric origin or the pointwise affine realization condition $(*)_s$ (compare the contemporaneous moving-adjoint approach of~\cite{Goe26Mixed}).
\end{openproblem}

\section*{Acknowledgments and AI Assistance Disclosure}

The authors gratefully acknowledge the upstream arithmetic and Hodge-theoretic results of OpenAI~\cite{OAI26}, Dave Goel~\cite{Goe26MT,Goe26Pure}, and Christopher D.\ Long and Antoine-Auguste Le Blanc~\cite{LL26}, as well as the foundational works on mixed Hodge modules, o-minimal definability, and mixed Hodge loci cited throughout.
AI-assisted mathematical reasoning tools (including OpenAI Codex and independent fresh-context LLM verification and referee passes) were used during proof development, line-by-line checking of arguments and primary sources, manuscript drafting, and section-by-section and full-manuscript technical reviews under human mathematical supervision and responsibility.
External preprints~\cite{OAI26,Goe26MT,Goe26Pure,LL26} were checked for exact statements, hypotheses, and applicability without independently re-proving their arithmetic comparison or absolute Hodge theorems.
This manuscript has not undergone external journal peer review or formal verification.

\bibliographystyle{alpha}
\bibliography{refs}

\end{document}